\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.42in,textheight=9.07in,headheight=15pt,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,array,enumitem,fancyhdr,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{navy}{RGB}{25,54,82}
\definecolor{teal}{RGB}{12,91,84}
\usepackage[colorlinks,linkcolor=navy,citecolor=teal,urlcolor=navy,bookmarksnumbered]{hyperref}
\hypersetup{
 pdftitle={Fast Equitable Coloring under the Strict Ore Bound and Algorithms at Equality},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Equitable coloring, clique factors and the Ore degree},
 pdfkeywords={equitable coloring, Ore degree, graph algorithms, clique factors, 05C15, 05C85}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\cl}[1]{N[#1]}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\alg}[1]{\texttt{#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\secname}[1]{Section~\ref{#1}}
\newcommand{\program}{\texttt{verify\_kkms\_ore\_polytime.py}}
\setlist{leftmargin=*,itemsep=.32em,parsep=0pt,topsep=.45em}
\allowdisplaybreaks[1]

\title{\bfseries Fast Equitable Coloring under the Strict Ore Bound\\and Algorithms at Equality}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 12, 2026; expanded December 25, 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct an equitable $k$-coloring of an $n$-vertex, $m$-edge
graph in deterministic $O(kn^2)$ time and $O(n+m)$ words if
every edge has degree sum less than $2k$. The bound holds for every integer
$k\ge1$ on a word RAM with adjacency lists. It settles Conjecture~5
of Kierstead, Kostochka, Mydlarz and Szemer\'edi and matches their
time bound for maximum degree less than $k$. We complete one color
class across a cut before recursing on disjoint vertex sets.
Seeding the cut with vertices of largest degree bounds the work
at cuts with one side smaller than a class.

The degree threshold is sharp even for stars. At degree sum at most
$2r$, $r\ge3$, we decide equitable $r$-colorability in $O(n+m)$ time
using the rigidity theorem of Kierstead and Kostochka and the
existence theorem of Wu and Peng. From a given equal coloring we
can create a unit imbalance or certify rigidity in $O(n^2)$ time.
Starting from the graph alone, construction or rejection takes
$O(n^2)$ time for three colors and $O(n^3)$ for four. Under
$\Delta\le r$ it takes $O_r(n^{r-1})$ time for each fixed $r$.
For variable $r$ we give a linear-time algorithm through order
$2r+1$. At larger orders, let $h$ count the vertices of degree at
least $r/16$. If $h<n/16$, the construction takes $O(n+m+rh^2)$
time, or linear time when $h\le r$.
\end{abstract}

\section{Introduction}\label{sec:intro}

An equitable $k$-coloring partitions the vertices of a finite simple
graph into $k$ independent sets whose sizes differ by at most one,
counting empty sets. Hajnal and Szemer\'edi~\cite{HS} proved that
$\Delta(G)<k$ suffices. Kierstead and Kostochka~\cite[Theorem~1]{KKore}
replaced this condition by $\Theta(G)<2k$, where
\[
 \Theta(G)=\max_{uv\in E(G)}\bigl(d_G(u)+d_G(v)\bigr),
 \qquad \Theta(G)=0\quad\text{if }E(G)=\varnothing .
\]
Kierstead, Kostochka, Mydlarz and Szemer\'edi (KKMS) gave an
$O(kn^2)$ algorithm under the maximum-degree hypothesis and asked
whether a polynomial algorithm exists under the degree-sum
hypothesis~\cite[Theorem~4 and Conjecture~5]{KKMS}. The latter
permits a vertex of degree $2k-2$. In particular, choosing just
one vertex for a class may exclude almost twice as many candidates
as under $\Delta<k$.

The obstacle to a time bound is repeated recoloring. An exchange in
the Ore proof~\cite[Lemma~7]{KKore} can call for a fresh coloring
of a large block after one vertex has left it. A smaller palette bounds
the depth of these calls, but successive exchanges can revisit almost
the same set. Our algorithm finishes the exchanges before making
any recursive call.

For instance, at order $ks$, a cut into parts of
orders $sq_0+1$ and $sq_1+s-1$, with $q_0+q_1=k-1$ and $s\ge2$,
leaves one label to share. We must choose one vertex on the first side
and $s-1$ on the second so that both residual graphs satisfy the
strict bounds for their own palettes. A side of order less than $s$
has no palette of its own. This is where the largest degrees help:
the vertices of degree at least $k$ are independent, and starting
the cut with the largest of them limits how often this case can arise.

At equality even the star $K_{1,2r-1}$ need not have an equitable
$r$-coloring, yet two such stars together do. We separate the cost
of deciding whether the components can compensate one another from
the cost of finding the component colorings. Write $[k]=\{1,\ldots,k\}$.

\subsection{Results}

\begin{theorem}[Strict Ore bound]\label{thm:main}
Let $G$ be a simple graph on $n\ge1$ vertices with $m$ edges, and let
$k\ge1$ be an integer. If $\Theta(G)\le2k-1$, a deterministic algorithm
finds in $O(kn^2)$ time a map $c\colon V(G)\to[k]$ satisfying
\[
 c(u)\ne c(v)\quad(uv\in E(G)),\qquad
 |c^{-1}(i)|\in\{\lfloor n/k\rfloor,\lceil n/k\rceil\}\quad(i\in[k]).
\]
The algorithm uses $O(n+m)$ words. For $k\ge n$ it takes $O(n)$
time and space on a promised input.
\end{theorem}

This proves the KKMS conjecture, also recorded in the REGS
list~\cite{REGS}, by Cheng, Li, Sun and Wang~\cite[Conjecture~1.4]{CLSW}
and by Chang, DeBiasio, Kierstead, Wei and Yan~\cite[Conjecture~4.1]{CDKWY}.
Sections~\ref{sec:cut}--\ref{sec:cost} give a self-contained proof.
The next two consequences use complementation and a feedback arc set,
respectively.

\begin{corollary}[Complement $K_s$-factor]\label{cor:factor}
Let $n=ks$ with $1\le k<n$ and $s$ integral. If every pair of distinct
nonadjacent vertices $u,v$ of an $n$-vertex graph $J$ satisfies
$d_J(u)+d_J(v)\ge 2(n-k)-1$, then a $K_s$-factor of $J$ can be found
deterministically in $O(kn^2)$ time and $O(n^2)$ space.
\end{corollary}
\begin{proof}
For $G=\overline J$, each edge $uv$ satisfies
$d_G(u)+d_G(v)=2(n-1)-d_J(u)-d_J(v)\le 2k-1$.
The $k$ classes supplied by Theorem~\ref{thm:main} are disjoint $s$-cliques
covering $V(J)$. No padding is needed. Explicit complementation
takes $O(n^2)$ time and space.
\end{proof}

\begin{corollary}[Directed Ore condition OHS~1]\label{cor:digraph}
Let $D$ be a loopless digraph on $n\ge1$ vertices, with at most one
arc per ordered pair. Opposite arcs are allowed. Let $k\ge2$ and put
$\mu(v)=\min\{d_D^+(v),d_D^-(v)\}$. If $\mu(x)+\mu(y)<2k$ on every
arc $xy$, an equitable partition into $k$ acyclic induced subdigraphs
can be found deterministically in $O(\min\{k,n\}n^2)$ time.
\end{corollary}
\begin{proof}
Use the reduction of Chang et al.~\cite[Lemma~2.2 and Theorem~1.6]{CDKWY}.
For $k\ge n$ take singletons and empty classes. Otherwise put vertices
with $d^-\le d^+$ first, followed by the others. Charge a backward
arc to its head in the first group or, if its head is in the second
group, to its tail there. There are at most $\sum_v\mu(v)<2kn$
such arcs. Indeed $\mu(v)\le 2k-1$ for a nonisolated vertex by
the arc hypothesis, and $\mu(v)=0$ at an isolate.
If more than $\mu(v)$ backward arcs meet $v$, move it to
the better end. Placing it first leaves $d_D^-(v)$ such arcs and
placing it last leaves $d_D^+(v)$, with all other arcs unchanged.
Each move decreases the total and takes $O(n)$ time by updating the
positions and incident counts and scanning for the next violation.
The underlying simple graph of the final backward arcs has degrees
at most $\mu(v)$. Apply Theorem~\ref{thm:main}. Within each class
all arcs go forward.
\end{proof}

\begin{proposition}[Sharpness]\label{prop:sharp}
For every $k\ge1$, the clique $K_{k+1}$ and each $K_{m,2k-m}$
with $1\le m<2k$ odd have Ore degree $2k$ and no equitable
$k$-coloring. Thus the strict bound is sharp even on trees.
\end{proposition}
\begin{proof}
In each graph every edge has degree sum $2k$. The clique needs another color. On the biclique each class
would have to be a pair within a single shore, impossible for odd $m$.
Taking $m=1$ gives the star $K_{1,2k-1}$.
\end{proof}

For equality we use $r$ for the number of colors, with $r\ge3$.
Call a component \emph{exceptional} if it is $K_{r+1}$ or an
\emph{odd-shore biclique} $K_{j,2r-j}$ with $j$ odd and $1\le j<2r$.
All other components are \emph{ordinary}. A graph is \emph{admissible}
if $\Theta\le2r$ and it has no exceptional component. At order divisible
by $r$, call an $r$-colorable graph \emph{rigid} if every proper
$r$-coloring has equal class sizes. The graph of order zero is rigid.
At order $rs$, an \emph{equal} coloring is proper with each class of
size $s$. A \emph{near} coloring is proper with one short class of
size $s-1$, one long class of size $s+1$ and $r-2$ full classes of
size $s$. A single odd-shore biclique admits a near coloring. Its
effect on class sizes can therefore be canceled if the rest of the
graph admits the opposite change.

\begin{theorem}[Linear-time exact decision at equality]\label{thm:decision}
Let $n\ge1$, $r\ge3$ and $\Theta(G)\le2r$. Equitable $r$-colorability
can be decided deterministically in $O(n+m)$ time and words on edge
lists or adjacency lists. For $r\ge n$ the promised case takes $O(n)$
time and words. Reading a full adjacency matrix adds $O(n^2)$ time.
A $K_{r+1}$ component forces a negative answer. Otherwise remove
the $t$ odd-shore biclique components and call the remainder $R$.
The answer is negative exactly when
\[
      t=1,\qquad r\mid |V(R)|,\qquad R\text{ is rigid}.
\]
\end{theorem}

The obstruction is the disconnected criterion of Kierstead and
Kostochka~\cite[Theorems~10 and~22]{KK09} with its connected
hypothesis supplied by Wu and Peng~\cite{WPore}. The algorithmic
point is to recognize rigidity in a single linear-time computation.
Outside our constructive cases we use the existence theorem only
to justify positive answers on ordinary components. The test itself
never requests a coloring.

\begin{theorem}[Quadratic-time compensation from an equal coloring]\label{thm:imbalance}
Let $n\ge1$, $r\ge3$, $r\mid n$ and $\Theta(G)\le2r$. Given any
equal $r$-coloring, a deterministic algorithm certifies rigidity or
constructs a near $r$-coloring in $O(n^2)$ time and $O(n+m)$ words,
uniformly in $r$.
\end{theorem}

\begin{theorem}[Low-degree polynomial construction at equality]\label{thm:construction}
Let $n\ge1$, $r\ge3$ and $\Theta(G)\le2r$. In each of the following
cases a deterministic algorithm constructs an equitable $r$-coloring
or correctly answers no, in $O(n^2)$ words and the indicated time.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $O(n^2)$ for $r=3$.
\item $O(n^3)$ for $r=4$.
\item $O(n^4)$ for $r=5$ and $\Delta(G)\le5$.
\item $O(rn^2)$ for $r<n$ and $O(n)$ on promised inputs with $r\ge n$
if every ordinary component reaches a base case in the deterministic
reduction chain of Section~\ref{sec:reduce}. It suffices that each such
component have order at most $2r$ or Ore degree less than $2r$.
\end{enumerate}
All cases include compensation for arbitrary $t\ge0$. On request the
algorithm can also identify an exceptional component, if present,
by listing its clique or its two shores.
\end{theorem}

A report of a single biclique does not settle the decision. Its
effect depends on the remainder, as in Theorem~\ref{thm:decision}.

\clearpage
\begin{theorem}[Fixed-palette polynomial construction under the maximum-degree bound]\label{thm:fixed}
For every $n\ge1$, $r\ge3$ and $n$-vertex graph with $\Delta(G)\le r$,
a deterministic algorithm constructs an equitable $r$-coloring or
correctly answers no, including on disconnected graphs with odd-shore
$K_{r,r}$ components. For $r<n$ and $M=2n$ it uses
\[
    O\bigl(M^{18}(1+rM)^{r-3}\bigr)
    \quad\text{word operations and}\quad O(n^6)\quad\text{words},
\]
with absolute implicit constants. In particular the time is
$O_r(n^{r+15})$ by this estimate alone. For $r\ge n$ the promised case
takes $O(n)$ time and words. On connected admissible inputs with
$s=\lceil n/r\rceil\ge2$ the time is also $n^{O(1+s\log r)}$.
\end{theorem}

For fixed $r$ we obtain the sharper bound
\[
                         O_r(n^{r-1})
\]
in Proposition~\ref{prop:fixedcost}. At six colors, for instance,
this gives $O(n^5)$ time. The saving comes from counting entire
families of unsuccessful exchanges together. The exponent still
depends on $r$.

The next result starts by allowing one extra color. It requires
neither a fixed clique bound nor an equitable coloring theorem
at equality.

\begin{theorem}[Few vertices of large degree]\label{thm:tail}
Let $r\ge3$, $n\ge1$ and $\Theta(G)\le2r$. Put
$h=|\{v:16d_G(v)\ge r\}|$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $n\le2r+1$, one can construct an equitable $r$-coloring
or correctly answer no in $O(n+m)$ time.
\item If $n>2r$ and $h<n/16$, the only obstruction is a
$K_{r+1}$ component. Construction or rejection takes
$O(n+m+rh^2)$ time, improving to $O(n+m)$ for $h\le r$.
\end{enumerate}
Both algorithms are deterministic and use $O(n+m)$ words.
In particular $m<rn/512$ suffices for an $O(n+m^2/r)$ algorithm.
\end{theorem}

\begin{table}[htbp]
\centering\small
\caption{Deterministic bounds for palettes smaller than $n$. Here
$M=2n$. Construction at equality includes a
correct negative answer.}\label{tab:summary}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Hypothesis & Task & Word time & Words\\
\midrule
$\Theta<2k$ & Coloring & $O(kn^2)$ & $O(n+m)$\\
Corollary~\ref{cor:factor} & Clique factor & $O(kn^2)$ & $O(n^2)$\\
$\Theta\le2r$ & Decision & $O(n+m)$ & $O(n+m)$\\
$\Theta\le2r$, equal input & Compensation & $O(n^2)$ & $O(n+m)$\\
$\Theta\le6$, $r=3$ & Construction & $O(n^2)$ & $O(n^2)$\\
$\Theta\le8$, $r=4$ & Construction & $O(n^3)$ & $O(n^2)$\\
$\Delta\le5$, $r=5$ & Construction & $O(n^4)$ & $O(n^2)$\\
Theorem~\ref{thm:construction}(iv) & Construction & $O(rn^2)$ & $O(n^2)$\\
$\Delta\le r$ & Construction & $O(M^{18}(1+rM)^{r-3})$ & $O(n^6)$\\
$\Delta\le r$, fixed $r$ & Construction & $O_r(n^{r-1})$ & $O(n^6)$\\
$\Theta\le2r$, $n\le2r+1$ & Construction & $O(n+m)$ & $O(n+m)$\\
$\Theta\le2r$, $n>2r$, $h<n/16$ & Construction & $O(n+m+rh^2)$ & $O(n+m)$\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Model and input}\label{sec:model}
Table~\ref{tab:summary} collects the bounds for nontrivial palettes.
Use a word RAM with $O(\log(n+2))$-bit words, arithmetic on indices
and degrees, and a constant number of words for any fixed power of $n$.
An input edge list contains each unordered pair at most once.
We return one label per vertex. Compare the palette with $n$ before
palette arithmetic. At or above $n$, distinct labels suffice and empty
classes remain implicit. For a canonical binary field read a prefix
until its value reaches $n$ or the field ends. This uses $O(\log(n+2))$
bit reads and at most a word of accumulation up to a constant factor.
An encoding requiring full consumption adds its own reading cost.

A graph is supplied by edges or by symmetric adjacency lists.
Build rows by two passes, reject loops and invalid endpoints, and
stamp each neighbor with the current row index to reject repetitions,
including reversed copies of an edge. Symmetry, if needed, can be
checked by comparing the directed incidences with their reversals
after two stable bucket passes on vertex indices. All this, including
checking degree sums, takes $O(n+m)$ time and words. At the strict
bound each edge has an end of degree at most $k-1$, so $m\le(k-1)n$.
At equality $m\le rn$ by the same argument.

We use indexed flags and linked lists for subsets, clearing only
touched positions when many small sets share a scratch array. The
bounds use neither expected hashing time nor unit-cost operations on
unbounded bit masks. Palettes and vertices are integers. All unspecified
ties can be resolved by fixed scan orders.

\subsection{Related work and proof strategy}

Hajnal and Szemer\'edi~\cite{HS} proved their theorem in 1970.
The 2008 short proof of Kierstead and Kostochka~\cite[Theorem~3.2]{KKshort}
gives an $O(n^5)$ algorithm. Mydlarz and Szemer\'edi independently
found a polynomial algorithm~\cite[p.~218]{KKMS}. In 2010,
Kierstead, Kostochka, Mydlarz and Szemer\'edi gave an $O(kn^2)$
algorithm for $\Delta(G)<k$~\cite[Theorem~4]{KKMS}.

Kierstead, Kostochka and Xiang~\cite[before Conjecture~1]{KKX}
explain why the overlapping recursive calls in the proof
of~\cite{KKore} give only an exponential time bound.
For each fixed $c>0$ and sufficiently large $n$, Cheng et
al.~\cite[Theorems~1.5, 1.7 and Section~8.1]{CLSW} give polynomial-time
decision at $\Theta(G)\le 2k$ for $k\ge cn$. Their clique-factor
construction in the complement settles the strict question in that
range. Its exponent can depend on the clique order, which is bounded
in terms of $c$. Dai, Gan, Han and Hu~\cite{DGH} describe a related
parameterized algorithm for $k=\lceil n/r\rceil$ with $r\ge3$ fixed,
large $n$, and an additive parameter in the Ore bound.
The exponent in Theorem~\ref{thm:main} is independent of both $k$
and the clique order.

Companion work of Wu and Peng~\cite[Theorems~1, 2 and~3A]{WPfast}
gives a subcubic algorithm for $\Delta<k$, an $O(n+m^2/k)$
algorithm for the full strict range, and a subcubic bound for
$2k<n\le3k$ under that same strict hypothesis.
Since $m\le(k-1)n$, their edge-sensitive bound implies $O(kn^2)$
and improves on it when $m=o(kn)$ and $k<n$. Their
Theorem~2A revisits the cut algorithm of Theorem~\ref{thm:main}
and bounds its time by $O(n(n+m))$. We give the direct
$O(kn^2)$ proof here. For equality their bounded-clique
algorithm~\cite[Theorems~1.1 and~1.2]{WPbounded} gives a polynomial
bound uniform in $r$ for $\Delta\le r$ at fixed clique number
and an Ore extension under an additional independent-set condition.
For fixed $r$, the degree bound already gives $\omega(G)\le r+1$.
That algorithm uses Theorem~\ref{thm:fixed} at its bounded-palette
leaves. Proposition~\ref{prop:fixedcost} gives the explicit exponent
$r-1$ directly.

Kostochka and Nakprasit~\cite[Theorem~1]{KN} proved existence
under $\Delta\le r$, $m\le rn/5$ and $r,n\ge46$ in the absence
of $K_{r+1}$. Theorem~\ref{thm:tail} allows degrees above $r$ but
requires few vertices above a smaller threshold. It combines their
idea of removing one color~\cite[Corollary~2]{KN} with the
high-degree initialization of~\cite[Theorem~2B]{WPfast}.
The point is that a rough upper bound on each initial class size
suffices. Once direct placement fails, a fixed supply of vertices
in full classes pays for all remaining placements.

The strict construction starts with DeBiasio's cut proof of the
maximum-degree theorem~\cite[Lemma~2.1 and Proposition~A.1]{DB}. It finishes
all exchanges before descending to disjoint children. A cut may leave
a remainder on each side. We select a single class meeting both quotas,
reserving vertices to lower internal degree sums. A part smaller than
one class requires a different argument, since the remaining graph must
then satisfy the strict bound for one fewer color.
An independent initial set of largest degrees controls the number of
visits to such cuts. Peeling certain cliques before the search lets us
sum this cost over the tree. We also use DeBiasio's observation that
an edge separated at a final full cut pays at only one node.

At equality the known existence results include three colors under the
Ore bound~\cite[Theorem~12]{KKore} and four under the maximum-degree
bound~\cite[Theorem~37]{KK12}. In the Chen--Lih--Wu
problem~\cite{CLW}, $\Delta\le r$ forces both shores
of an exceptional biclique to have size $r$, so the parity exception
occurs only for odd $r$. For ordinary proper coloring in this range
Brooks' theorem~\cite{B} leaves just $K_{r+1}$.
Peng and Wu~\cite[Theorem~A]{PWclw} prove the equitable existence
result under $\Delta\le r$ with the stated exceptions.
Independently and contemporaneously, Choi and
Sieniawski~\cite[Theorem~1.6]{CS} proved the connected assertion.
Section~\ref{sec:fixed} gives a construction with an explicit time
bound for each fixed palette.

At equality we first separate the obstruction to coloring a component
from the question of balancing its colors against the rest of the graph.
Section~\ref{sec:test} charges successful neighborhood tests to
the cliques they remove. Section~\ref{sec:compensate} carries a given
coloring through a single sequence of deletions. Starting without a
coloring, however, each edge insertion can require a fresh repair.
Sections~\ref{sec:reduce} and~\ref{sec:fixed} turn the exchanges
in~\cite{PWfive,PWclw,WPore} into searches. A trial records how to
lift a coloring of a smaller graph. Only a successful trial calls the
coloring algorithm on that graph. Under $\Delta\le r$ an integer
descent and a separate argument for two inaccessible colors bound the
work at each palette. Section~\ref{sec:fixedcost} counts the
exchanges shared by all trials at a single state.

The accompanying Lean~4 development verifies the coloring and
decision specifications and bounds on abstract traces.
Section~\ref{sec:verification} describes the correspondence with the
algorithms here. The word-RAM analysis, including
Proposition~\ref{prop:fixedcost}, is analytic.

\section{Strict Ore coloring by recursive cuts}\label{sec:cut}

\subsection{Reduction and order of the steps}\label{sec:reduction}

Say that a graph satisfies the \emph{$j$-bound} if its edge degree sums
are at most $2j-1$, where $j$ is a positive integer. This property passes
to induced subgraphs, with degrees recomputed in the subgraph.

\begin{lemma}\label{lem:greedy}
In a graph satisfying the $j$-bound, the vertices of degree at least $j$
are independent. Every nonempty induced subgraph has a vertex of degree
at most $j-1$. From any set of more than $j(t-1)$ vertices one can
greedily select $t$ independent vertices, for every $t\ge1$.
\end{lemma}
\begin{proof}
Two adjacent vertices of degree at least $j$ violate the bound. This also
rules out an induced subgraph of minimum degree at least $j$, since such
a subgraph would contain an edge. Repeatedly select a vertex of minimum
degree in the current induced subgraph and delete its closed neighborhood.
Each deletion costs at most $j$ vertices, so a vertex remains for the
$t$th choice.
\end{proof}

\begin{lemma}\label{lem:padding}
It suffices to solve instances of order $ks$ with all classes of size $s$.
The reduction gives order $N<2n$.
\end{lemma}
\begin{proof}
If $k\ge n$, give distinct labels to the vertices and put $N=n$.
Otherwise put $s=\lceil n/k\rceil$ and $N=ks$. Add a disjoint clique on
$N-n$ vertices, omitting it if $N=n$. Since $0\le N-n<k<n$, the
$k$-bound persists and $N<2n$. On restriction each class loses at most
one vertex. If any vertices were added then the two allowed sizes are
$s-1$ and $s$, as required.
\end{proof}

At a recursive node write $G$ for the current induced graph, $V$ for
its vertex set and $p=ks$ for its order. Both $k$ and $s$ are local.
Put $d(x)=d_G(x)$, $d_U(x)=|N(x)\cap U|$, and
$\cl{U}=U\cup\bigcup_{x\in U}N(x)$. For independent $U$ put
$N(U)=\cl{U}\setminus U$. A vertex is \emph{low} if $d(x)<k$ and
\emph{high} otherwise. This distinction stays fixed within the node.
Each scan takes the first eligible choice in its own deterministic list.
The initial list follows the vertex labels with padding vertices last.
Filtering preserves order, charges are listed in insertion order and
centers within an incidence component are listed in discovery order.
The proofs allow any such tie breaking.

Write $K$ for the initial palette and $s_0=\lceil n/K\rceil$ on
the padded branch, so $N=Ks_0$. In Sections~\ref{sec:cut}--\ref{sec:cost}
$p$ denotes the local order and $N-n$ denotes the padding size.
Every node receives an interval of
$k$ labels. At $s=1$ use them once each. At $k=1$ the graph has no
edges. For $k,s\ge2$ the first step is always the following test.

\begin{lemma}[Peeling before the cut]\label{lem:peel}
In $O(p+|E(G)|)$ time one can find a \emph{pendant} $K_k$, one
with exactly one edge to the rest, if one exists. Deleting it gives a
single child with parameters $(k,s-1)$ whose coloring always extends.
\end{lemma}
\begin{proof}
Partition vertices of degree $k-1$ by identical closed neighborhoods.
Initially they form one block. For each $x\in V$ refine by membership
in $\cl{x}$. Since membership is symmetric, the final partition is
the required one. During the scan of $\cl{x}$ collect eligible
vertices in temporary lists indexed by their current block, recording
the blocks touched. For each touched block split off its list if it
is a proper subset. Keep block sizes and a block index per vertex.
Only the entries scanned need new indices or clearing. The total
cost is proportional to $\sum_x(1+d(x))$.

For each block of size $k-1$ the common closed neighborhood consists
of the block and one other vertex $z$. Test $d(z)=k$. The block
index identifies $z$ in one row scan, so all tests together take
$O(p)$ time. The test is sufficient, since the block is a clique
with no further neighbors, and necessary, since the $k-1$ members
away from the attachment in a pendant clique form exactly such a
block. This includes singleton blocks for $k=2$.

The child inherits the $k$-bound. On return use every label once on
the clique, choosing for $z$ a label different from its external
neighbor's label. There are at least two choices before this exclusion.
\end{proof}

If no clique is peeled and $\Delta\le k-2$, take an independent
$s$-set by Lemma~\ref{lem:greedy} and recurse on the rest with
$(k-1,s)$. The remaining degree sums are at most $2k-4$.
At a node where neither reduction applies, run the search below.
On a short stop we take one class
and again recurse with $(k-1,s)$. On a full stop we split the palette
between two children, possibly first setting aside one class. Such
a class always takes the first available label. Child intervals at a
split are disjoint. We specify all selections before coloring a child.

\subsection{The potential and its initial value}

For nonempty sides $V_0,V_1$, put $p_i=|V_i|=sq_i+r_i$, $0\le r_i<s$.
A side is \emph{full} if $p_i\ge s$ and \emph{short} otherwise.
When both sides are full, $q_i$ labels on each side leave $r_i$
vertices to place. If $r_0+r_1=s$, these must share one label.
Two examples illustrate the choices involved. Neither cut is assumed
to be terminal.

\paragraph{Choices on opposite sides interact.}
For $k=3$ and $s=2$, take independent parts $\{x,a,b\}$ and $\{u,v,w\}$
with edges $xu,xv,xw,au,bv$. The largest degree sum is five and each
part is already colorable with one color. The quotas are one and one.
Choosing $x$ first leaves no partner, whereas $\{a,v\}$ works.
The selection must account for the distribution of the exclusions as
well as their total.

\paragraph{A short side may need a replacement.}
For $k=2$ take three disjoint copies of $K_{1,2}$ and an isolated vertex.
Here $s=5$ and every edge has degree sum three. The three centers form
an independent part shorter than one class. Only the isolate can be
added while retaining all three centers. Replacing one center by its two
leaves and adding the isolate gives a class of five, with the other five
vertices independent as well. In this cut rule~3 of
\secname{sec:stopping} can already exchange a center for its leaves.

We modify the cut potential of DeBiasio~\cite{DB} by a penalty on a
short side. Write $e(U,W)$ for the number of edges between disjoint
sets and $e(U)$ for the number within $U$. Put $z_+=\max(z,0)$ and
define
\begin{equation}\label{eq:potential}
 \begin{aligned}
 \Phi&=s\,e(V_0,V_1)-p_0p_1-\sum_{i=0}^1(s-p_i)_+^2,\\
 h(x)&=2d_{V_i}(x)-d(x)+k-2q_i\qquad(x\in V_i).
 \end{aligned}
\end{equation}
A round inspects the current cut and either changes it or stops.
After every change the next round uses the updated sides and scores.
If $A$ is either side and $1\le |A|\le s$, then
\begin{equation}\label{eq:seed}
 \Phi=s\left(\sum_{x\in A}(d(x)-k+2)-2e(A)\right)-s^2 .
\end{equation}
Indeed the other side is full, and the penalty cancels the quadratic
term in $-|A|(ks-|A|)$.

Initialize $V_1$ with the $s$ highest-degree high vertices, taking all
high vertices if fewer exist. If there are none, take a maximum-degree
singleton, of degree $k-1$ by the greedy test. This seed is independent.
Its potential $\Phi_0$ satisfies
\begin{equation}\label{eq:cap}
 \Phi_0\ge s-s^2,\qquad
 \Phi-\Phi_0\le s^2 \quad\text{whenever }\min(p_0,p_1)\le s .
\end{equation}
For the second inequality, the high vertices in $A$ contribute at most
the initial sum in \eqref{eq:seed}, and each low vertex adds at most
one. This comparison still holds if the short side changes identity.

\begin{lemma}\label{lem:score}
Moving an independent set $U\subsetneq V_i$ of size $u$ to the opposite
side changes the first two terms of $\Phi$ by
\begin{equation}\label{eq:gain}
             s\sum_{x\in U} h(x)-2r_i u+u^2 .
\end{equation}
Every edge $xy$ internal to $V_i$ satisfies
\begin{equation}\label{eq:edge}
 h(x)+h(y)\ge 2\bigl(d_{V_i}(x)+d_{V_i}(y)-2q_i\bigr)+1 .
\end{equation}
\end{lemma}
\begin{proof}
Since $U$ is independent, each $x\in U$ adds
$2d_{V_i}(x)-d(x)$ to the crossing count, with no edge counted twice.
The product of the part sizes increases by
$u(2p_i-ks)-u^2$. Substitution gives \eqref{eq:gain}.
Adding the two scores and using $d(x)+d(y)\le2k-1$ gives \eqref{eq:edge}.
\end{proof}

\subsection{Two full parts}\label{sec:full}

Test for a strictly improving singleton move. For $x\in V_i$
the gain is
\begin{equation}\label{eq:single}
                  s h(x)-2r_i+1-\ind_{\{p_i=s\}},
\end{equation}
since moving out of a part of size $s$ creates a penalty of one.
Every singleton move is feasible because $s\ge2$. If a positive
gain exists, take such a move and start a new round immediately. Only if the
test fails do we continue with the same cut. Integrality then gives
\begin{equation}\label{eq:hbound}
 h(x)\le
 \begin{cases}
  0 & \text{if }2r_i\le s,\\
  1 & \text{if }2r_i>s .
 \end{cases}
\end{equation}
Indeed, in the first case $h(x)\ge1$ would give positive gain even
when $2r_i=s$, since then $p_i>s$. For $p_i=s$ we have $r_i=0$.
In the second case $2r_i\le2s-2$ rules out $h(x)\ge2$.

By \eqref{eq:edge}, a side with $2r_i\le s$ already satisfies the
$q_i$-bound. A low vertex there has internal degree at most $q_i-1$,
since for every low vertex
\begin{equation}\label{eq:low}
                h(x)\ge 2(d_{V_i}(x)-q_i)+1.
\end{equation}
Since $s$ divides $p_0+p_1$, the sum $r_0+r_1$ is zero or $s$. Thus at most one side has
$2r_i>s$. If neither does, stop with $T=\varnothing$.

On the exceptional side put $q=q_i$, $r=r_i$ and $b=q_{1-i}$.
Then $k=q+b+1$. Equations~\eqref{eq:edge} and \eqref{eq:hbound}
bound every internal edge sum by $2q$. Call an edge \emph{tight} if
its internal degree sum is exactly $2q$. Deleting an internal neighbor of either
end reduces the sum, even if both ends remain.

Set $u=2r-s+1\le r$. Greedily mark independent low vertices of score
one, then mark high vertices of score one having no marked low neighbor.
High vertices are independent. \emph{Stop as soon as $u$ marks have
been made.} If this happens, move the marked vertices and restart.
Both sides stay full and \eqref{eq:gain} gives gain
$u(s-2r+u)=u$. This successful step never scans the tight edges.

Only if there are fewer than $u$ marks do we scan the tight edges.
The low marks then form a maximal independent set $M$ among low
vertices of score one. Keep these marks for the reservation.

\begin{lemma}[Reservations and charges]\label{lem:reserve}
On the exceptional side one can construct independent sets $T,U$ of
equal size, with $T$ low and $h=1$ throughout $U$, such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G[V_i\setminus T]$ satisfies the $q$-bound and every low vertex
remaining there has internal degree at most $q-1$,
\item each $x\in T$ has at most $q$ neighbors in $V_i$ and at most $b$
in $V_{1-i}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Initialize $T=U=M$. Scan the tight edges once. Whenever both
ends of a tight edge lie outside $\cl{T}$, add its low end to $T$ and
its high end to $U$.

To justify the rule, \eqref{eq:edge} forces one end to have score one.
By maximality of $M$ any such end outside $\cl{T}$ is high. Its neighbor
is low by the $k$-bound, and has score zero by \eqref{eq:edge},
\eqref{eq:hbound} and maximality. Each new low end lies outside
$\cl{T}$. Each new high end lies outside $\cl{M}$ and is distinct from
all previously charged high ends, since each of those already has a
neighbor in $T$. High vertices are independent. Thus $T$ and $U$ are
each independent. Every charged high vertex was marked in the failed
batch, since it misses $M$. In particular
\[
 T\cap U=M,\qquad |T|=|U|\le 2r-s<r .
\]

The set $\cl{T}$ only grows. At the end, every tight edge either has
lost an endpoint or has an endpoint that loses a neighbor on deletion
of $T$. A low vertex with initial internal degree at least $q$ had
degree exactly $q$ there and score one by \eqref{eq:low} and
\eqref{eq:hbound}. It belongs to $\cl{M}$ and hence disappears or loses
a neighbor. This proves (a).

For $x\in M$ we have $d_{V_i}(x)\le q$ and
\[
              d_{V_{1-i}}(x)=d_{V_i}(x)+k-2q-1\le b .
\]
For a later choice $x$, the high end $z$ charged to it has $h(z)=1$
and $d(z)\ge k$, so $2d_{V_i}(z)\ge 2q+1$. Tightness gives
$d_{V_i}(x)\le q-1$. Since $h(x)=0$,
$d_{V_{1-i}}(x)=d_{V_i}(x)+k-2q\le b$.
\end{proof}

Stop with this reservation.

\begin{proposition}\label{prop:full}
At a stop with two full parts, $T$ is an independent set of low vertices. Each
$G[V_i\setminus T]$ satisfies the $q_i$-bound, and each low vertex
remaining on side $i$ has degree at most $q_i-1$ there. If $T\ne\varnothing$,
it is contained in a single side $V_i$, has size at most $2r_i-s<r_i$
and each of its vertices has at most $q_j$ neighbors in $V_j$ for
$j=0,1$.
\end{proposition}
\begin{proof}
Combine the estimates for $2r_i\le s$ with Lemma~\ref{lem:reserve}
and the stopping test $|T|=|U|\le2r_i-s$ on the exceptional side.
\end{proof}

\subsection{One short part}\label{sec:stopping}

Write $A$ for the short side, $B$ for the other side and $a=|A|$.
The choice of penalty in \eqref{eq:potential} cancels the quadratic
term in $-a(ks-a)$. For $1\le a\le s$ we obtain
\begin{equation}\label{eq:shortphi}
          \Phi=s\bigl(e(A,B)-(k-2)a\bigr)-s^2 .
\end{equation}
The inclusion of $a=s$ allows a move to end exactly at a full part.
While $a<s$, the quotients on $A,B$ are $0,k-1$, respectively.

Apply the following rules in order. Restart the cut search after the
first applicable change.
\begin{enumerate}
\item If $a>1$ and some $x\in A$ has $h(x)\ge2$, move $x$ to $B$.
\item If some $y\in B$ has $h(y)>0$, move $y$ to $A$.
\item For $x\in A$ with $d(x)=k$, look for two nonadjacent vertices
$y,z\in B$ of degree $k-1$ with $N(y)\cap A=N(z)\cap A=\{x\}$.
If found, exchange $x$ for $y,z$.
\end{enumerate}

\begin{proposition}\label{prop:shortstop}
The respective gains of these moves are $s(h(x)-2)$, $s h(y)$ and
zero. If no rule applies, then
\begin{equation}\label{eq:shortstop}
 \begin{gathered}
  A\text{ is independent},\qquad d(x)\ge k-1\quad(x\in A),\\
              d(y)-2d_A(y)\le k-2\quad(y\in B).
 \end{gathered}
\end{equation}
For each $x\in A$ of degree $k$, the degree-$(k-1)$ vertices in $B$
whose only neighbor in $A$ is $x$ form a clique.
\end{proposition}
\begin{proof}
In the first move the crossing count changes by $2d_A(x)-d(x)$ and
$a$ decreases by one. In the second it changes by $d(y)-2d_A(y)$ and
$a$ increases by one. Substitution in \eqref{eq:shortphi} gives the
claimed gains, since $h(y)=d(y)-2d_A(y)-k+2$ on $B$.

We justify the third rule by induction on rounds. Assume that all
earlier moves had nonnegative gain and the first two rules have failed.
If $a>1$, failure of the first rule gives $h(x)\le1$ throughout $A$.
If $A=\{x\}$, its potential is at least the initial potential.
By \eqref{eq:seed} and \eqref{eq:cap} this implies
$s(d(x)-k+2)-s^2\ge s-s^2$, hence $d(x)\ge k-1$ and
$h(x)=k-d(x)\le1$ here too.
An edge in $A$ would have score sum at least five by
\eqref{eq:edge} with $q_i=0$, which is impossible. Thus $A$ is
independent and $d(x)=k-h(x)\ge k-1$ for each $x\in A$.

The third rule preserves independence of $A$. The crossing count
equals the sum of degrees on this side both before and after the exchange,
so it changes by $2(k-1)-k=k-2$. The size increases by one, giving
zero gain by \eqref{eq:shortphi}. This closes the induction on the nonnegativity of all moves, including
those that first produce a singleton. Failure of the second rule gives the
bound on $B$, and failure of the third gives the clique property.
\end{proof}

\subsection{Counting rounds through a short interval}

Counting ties separately between successive improvements loses a
factor of $p$. Instead we track vertices of degree $k-1$ for as long
as the same side stays short. Each exchange puts two such vertices on
that side, and no tied move can remove them.

\begin{lemma}\label{lem:rounds}
A cut search at a node of order $p=ks$ takes at most $16p^2$ rounds,
including its terminal inspection. At most $12s^2$ rounds start with a
short side.
\end{lemma}
\begin{proof}
Fix any finite prefix of the search and let $\Gamma$ be the total
positive gain. Every nonisolated vertex has degree at most $2k-2$,
so $s|E(G)|\le sp(k-1)<p^2$. Also $p_0p_1\le p^2/4$ and the only
possible nonzero penalty has magnitude at most $s^2\le p^2/4$.
Thus $-p^2\le\Phi\le p^2$. Since no move decreases $\Phi$, we have
$\Gamma\le2p^2$.

A \emph{short interval} is a maximal block of consecutive moves each
of which starts with a short side. Follow that side through the last move,
even if its final size is $s$. Its identity cannot change within the
interval, since the opposite side stays full. A batch from two full
sides leaves both full. The only way to start another short interval
is a singleton leaving a side of size $s$, with positive gain
$s h(x)\ge s$ by \eqref{eq:single}. There are at most $1+\Gamma/s$
intervals. By \eqref{eq:shortphi} each positive move within one also
gains at least $s$.

In one interval let $I,R,E$ count single additions, single removals
and exchanges, respectively, and let $P$ count positive moves among
them. Every exchange removes a center of degree $k$ and adds two
vertices of degree $k-1$. A tied removal has $h(x)=2$, so
$d(x)=2d_A(x)+k-2$ has the parity of $k$. Only a positive removal
can therefore take out a vertex of degree $k-1$. At most $s$ such
vertices remain at the end. Comparing their initial and final counts,
and then comparing the sizes of the side, gives
\[
       2E\le s+P,\qquad R\le s+I+E .
\]
Every single addition improves the cut, so $I\le P$ and
$R+I+E\le s+2I+2E\le 2s+3P$. This also holds for a partial interval.

Moves starting with two full sides have positive integral gain, so
there are at most $\Gamma$ of them. Summing the interval bounds, using
$\sum P\le\Gamma/s$ and allowing one final inspection, gives at most
\begin{equation}\label{eq:roundbound}
  1+\Gamma+2s(1+\Gamma/s)+3\Gamma/s
  \le 1+p+9p^2\le16p^2
\end{equation}
rounds, since $2\le s\le p/2$. The bound on every prefix proves
termination as well.

For the stronger estimate consider the start of the \emph{last short
round}, if one occurs. By \eqref{eq:cap} the entire gain up to that
instant is at most $s^2$. Thus at most $1+s$ short intervals have
started. At most $s+1$ positive short moves occur, allowing one for
the round itself. The interval estimate, including a possible final
inspection, bounds the number of short rounds by
\[
                 2s(1+s)+3(s+1)+1\le12s^2 .
\]
Gains after this visit need not satisfy the short-side bound.
\end{proof}

\section{Completing the two quotas}\label{sec:quota}

Suppose the cut stops with two full parts. If $r_0=r_1=0$, then
$T=\varnothing$, $q_0+q_1=k$ and Proposition~\ref{prop:full} permits
immediate recursion. For the rest of this section $r_0+r_1=s$,
$q_0+q_1+1=k$ and $q_0,q_1\ge1$. We need an independent $s$-set $S$
containing $T$ with $|S\cap V_i|=r_i$. All vertices selected so far
are excluded from further consideration together with their neighbors.

There are two kinds of choices. A low vertex can be charged to
the total number of candidates, since its closed neighborhood costs
at most $k$. If one side has only high candidates, all of them are
mutually compatible. We can then postpone that side, provided we
bound how many of its candidates each choice on the other side destroys.

\subsection{How much slack to keep}

Initially put $X_i=V_i\setminus\cl{T}$ and
$f_i=r_i-|T\cap V_i|$. Throughout the procedure $X_i$ denotes the
remaining candidates on side $i$, $f_i$ its remaining demand and
$m=f_0+f_1$. The $q_i$-bound on $G[X_i]$ and the upper bound $q_i-1$
on the degree there of every low vertex hold throughout by
Proposition~\ref{prop:full} and heredity.

\begin{lemma}\label{lem:slack}
The initial capacities satisfy
\begin{equation}\label{eq:initial}
 |X_0|+|X_1|\ge km,\qquad |X_i|\ge q_i m+f_i\quad(i=0,1).
\end{equation}
Maintain the total bound in \eqref{eq:initial} and the weaker side bounds
\begin{equation}\label{eq:need}
                |X_i|\ge L_i:=m+q_i(f_i-1)\qquad(f_i>0).
\end{equation}
Whenever both demands are positive, some $j$ satisfies
$|X_j|\ge L_j+k-2$. If $X_{1-j}$ contains a low vertex, selecting
any such vertex, deleting its closed neighborhood and reducing the
corresponding demand by one preserves the maintained bounds.
\end{lemma}
\begin{proof}
Initially $m=s-|T|$. Each reservation costs at most $k$ vertices in total
since it is low. On side $i$ it excludes at most $q_i$ neighbors plus
itself if it lies there. Thus $|X_i|\ge s q_i+r_i-q_i|T|-|T\cap V_i|$,
giving \eqref{eq:initial}. By Proposition~\ref{prop:full}, $f_i\ge0$.
The initial bounds imply \eqref{eq:need} since
\[
                q_i m+f_i-L_i=(q_i-1)f_{1-i}+q_i\ge0.
\]

For two positive demands the identity
\begin{equation}\label{eq:slack}
 km-L_0-L_1-2(k-2)
       =(q_1-1)(f_0-1)+(q_0-1)(f_1-1)\ge0
\end{equation}
gives the asserted side $j$ by summing the two slacks.
Set $i=1-j$. A low vertex in $X_i$ costs at most $k$ in total,
at most $q_i$ in $X_i$ and at most $k-1$ in $X_j$. The total
requirement drops by $k$. On side $j$ the requirement drops by one,
so the slack $k-2$ suffices. On side $i$ it drops by $q_i+1$ if a
positive demand remains.
\end{proof}

If $m=0$, the class is complete. If just one demand $f_i$ is positive,
\eqref{eq:need} gives $|X_i|>q_i(f_i-1)$ and Lemma~\ref{lem:greedy}
finishes the selection. Otherwise take the first side $j$ with the slack
of Lemma~\ref{lem:slack} and try the low-vertex step on $i=1-j$.
When it fails, $X_i$ consists entirely of high vertices. We will choose
from $X_j$ first, leaving enough vertices in $X_i$ for its whole demand.

\subsection{Counting crossing edges}\label{sec:independent}

The stopping test gives more information than the two internal Ore
bounds. For an edge $xy$ with $x\in V_i$, $y\in V_j$ and $i\ne j$,
use $q_i+q_j=k-1$ in the score definition. At most one side can have
a positive score by \eqref{eq:hbound}, so
\begin{equation}\label{eq:cross}
 2\bigl(d_{V_i}(x)+d_{V_j}(y)\bigr)
 =h(x)+h(y)+d(x)+d(y)-2
 \le 1+(2k-1)-2=2k-2 .
\end{equation}
If $x$ has no crossing edge, then $h(x)=d(x)+k-2q_i\le1$, so
$d(x)\le2q_i-k+1\le k-3$. Thus every internal degree is at most
$k-1$, and deletion preserves this upper bound.

Now let $X=X_i$ consist entirely of high vertices, and set $Y=X_j$.
The set $X$ is independent. A vertex of $Y$ adjacent to $X$ is low
in the node by the $k$-bound. A vertex of $Y$ with no such neighbor
has only internal neighbors in $X\cup Y$. Consequently
\begin{equation}\label{eq:residual}
                 d_{X\cup Y}(y)\le k-1\qquad(y\in Y).
\end{equation}
We use the residual bound to control the total cost of every choice from $Y$.
The remaining issue is how much of that cost can fall on $X$.

\begin{lemma}[Independent side]\label{lem:independent}
Let $X,Y$ be disjoint sets in a graph satisfying the $k$-bound.
Suppose $X$ is independent, $G[Y]$ satisfies the $b$-bound for
$1\le b<k$, and \eqref{eq:residual} holds. For positive demands $r,t$,
write $m=r+t$ and $w=|X|$. If
\begin{equation}\label{eq:capacity}
             w\ge m,\qquad w+|Y|\ge km,\qquad |Y|>b(t-1),
\end{equation}
one can select an independent set of $r$ vertices of $X$ and $t$ of $Y$.
\end{lemma}
\begin{proof}
Select one $y\in Y$, delete its closed neighborhood from both sets
and decrease $t$ by one. By \eqref{eq:residual} this costs at most
$k$ vertices in total. All degree hypotheses persist. We show how
to leave at least $m-1$ vertices in $X$ and more than $b(t-2)$ in $Y$.

\smallskip
\noindent\emph{Case 1. $w\ge m+k-2$.}
Choose a vertex of minimum degree in $G[Y]$. By Lemma~\ref{lem:greedy}
this degree is at most $b-1$. We lose at most $b$ vertices from $Y$
and at most $k-1$ from $X$, where $w-(k-1)\ge m-1$.

\smallskip
\noindent\emph{Case 2. $m\le w<m+k-2$.}
Here $|Y|\ge km-w\ge(k-1)(m-1)+2$, so even a loss of $k$ leaves at
least $(k-1)(m-2)+1>b(t-2)$ vertices in $Y$, since $m\ge t+1$.
It suffices to find $y\in Y$ with
\begin{equation}\label{eq:seek}
                         d_X(y)\le w-m+1 .
\end{equation}
Otherwise each $y\in Y$ has at least $a=w-m+2$ neighbors in $X$,
where $2\le a\le k-1$. On any crossing edge the $k$-bound then gives
$d_Y(x)\le 2k-1-a$ at its end $x\in X$. The same bound holds when
$d_Y(x)=0$. Counting the edges between the sets from both ends yields
\[
        a(km-w)\le a|Y|\le e(X,Y)\le w(2k-1-a).
\]
Hence $akm\le w(2k-1)<2wk$, contradicting
$am-2w=(m-2)(w-m)\ge0$. Thus a scan for \eqref{eq:seek} succeeds.

Repeat with the reduced sets and demands while $t>0$. At $t=0$,
at least $r$ vertices of $X$ remain. Any $r$ of them complete the
selection, since the earlier choices excluded their closed neighborhoods.
\end{proof}

\begin{proposition}\label{prop:quota}
At a stop with two full parts one can find an independent set $S\supseteq T$
of size $r_0+r_1$ with $|S\cap V_i|=r_i$. Each $G[V_i\setminus S]$ has
order $s q_i$ and satisfies the $q_i$-bound.
\end{proposition}
\begin{proof}
Use $S=\varnothing$ if both remainders vanish. Otherwise start with
$T$ and follow Lemma~\ref{lem:slack} until a demand vanishes or the
chosen side $X_i$ has no low vertex. In the former case finish with
Lemma~\ref{lem:greedy} if any demand remains. In the latter case set
$(X,Y,r,t,b)=(X_i,X_j,f_i,f_j,q_j)$. Equations~\eqref{eq:initial}
(the maintained total bound) and~\eqref{eq:need} imply
\eqref{eq:capacity}. Independence follows from the high degrees in
$X_i$, and \eqref{eq:cross} gives \eqref{eq:residual} as above.
Lemma~\ref{lem:independent} now applies. Each ordinary step reduces $m$,
and each completion meets the outstanding demands. The final graph
on side $i$ is induced in $G[V_i\setminus T]$, so the degree bound
follows from Proposition~\ref{prop:full}.
\end{proof}

\section{When a part is shorter than a class}\label{sec:short}

Suppose the search stops with $A$ short and $B=V\setminus A$.
The quotient on $A$ is zero, so the split assigns it no local palette.
We must recurse on the entire remainder. After deleting a class we need
the $(k-1)$-bound on every surviving edge, including those within $B$.
For example, let $k=4$, $s=2$,
$A=\{x\}$, and give $x$ four neighbors $a,b,u,v$. Add a vertex $w$,
make $u,v,w$ a triangle, and add a disjoint edge. These are all the
edges. The cut satisfies Proposition~\ref{prop:shortstop}, and $a,b$
are independent leaves. Deleting them would leave $uv$ with degree
sum six, one too large. The two neighbors $u,v$ of degree three
explain the need to preserve coverage when replacing a center.

Partition $A$ according to its degrees, using \eqref{eq:shortstop}, as
\[
 L=\{x\in A:d(x)=k-1\},\quad C=\{x\in A:d(x)=k\},\quad
 H=\{x\in A:d(x)>k\}.
\]
Call the vertices of $C$ \emph{centers}. We say that $Z$ covers a vertex
if it belongs to $\cl{Z}$.

\begin{lemma}[Coverage criterion]\label{lem:criterion}
An independent $s$-set $S$ leaves the $(k-1)$-bound on $G[V\setminus S]$
if it satisfies both of the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L\subseteq S$ and every degree-$(k-1)$ vertex of $B$ is covered
by $S$.
\item Each vertex of $C\setminus S$ has a neighbor in $S$ and each
vertex of $H\setminus S$ has at least two neighbors in $S$.
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{eq:shortstop}, each $y\in B$ with $d(y)\ge k-1$ has a
neighbor in $A$. As every such neighbor has degree at least $k-1$, the
$k$-bound implies $d(y)\le k$. If $d(y)=k$, all its neighbors in $A$
belong to $L$. If $d(y)=k-1$, none belongs to $H$.

An edge meeting a surviving vertex of $H$ loses at least two in its
degree sum, as required. Among the other surviving vertices every low
vertex has residual degree at most $k-2$ by (a), and every high vertex
has residual degree at most $k-1$ by (b) and the observation about $L$.
Each edge has a low end, so its remaining degree sum is at most
$(k-2)+(k-1)=2k-3$.
\end{proof}

First we meet (a), postponing choices from $H$ because they can exclude
many candidates. Once the class is full, exchanges enforce (b) while
preserving (a). The preliminary peel will rule out one obstruction to making a replacement.

\subsection{Incidence components and the selection count}\label{sec:incidence}

The selection will change, but we keep the following invariant at each
pass. \emph{Every degree-$(k-1)$ vertex of $B$ is covered by $L$, a
fixed choice, a retained center or a represented group.} A group is a
set of neighbors of a removed center. It is represented when at least
one member is selected. We will choose the groups so that any member
provides the required coverage.

Form a bipartite graph with left side $C$, right side $N(C)\subseteq B$
and all edges between them. Determine its components once, before
making any replacements. Identify each component by its nonempty left
side $D$ and denote its right side by $N(D)$. Distinct components have
disjoint right sides. Throughout this section a \emph{private} neighbor
of $x\in C$ has $x$ as its only neighbor in the original $C$. This
allows neighbors in $L$ or $H$ until we rule them out where needed.

\begin{lemma}\label{lem:tree}
Every component satisfies
\begin{equation}\label{eq:tree}
             |N(D)|\le(k-1)|D|+1,\qquad |\cl{D}|\le k|D|+1 .
\end{equation}
Equality holds exactly for a tree. In a tree some $x\in D$ has at
least $k-1$ private neighbors.
\end{lemma}
\begin{proof}
All $k|D|$ edges incident with $D$ occur in the component. A connected
graph has at least its order minus one edges, with equality exactly
for a tree. This gives \eqref{eq:tree}. In a tree the sum of the
incidence degrees on the right minus one per right vertex is
$k|D|-|N(D)|=|D|-1$. A right vertex of incidence degree $j\ge2$
accounts for $j\le2(j-1)$ nonprivate incidences. Thus at most
$2(|D|-1)<2|D|$ incidences are nonprivate, so some center has at most
one of them. This also covers $|D|=1$.
\end{proof}

During the selection loop, before any final fill from the pool $P$,
write the independent selection as
\[
       Z=F\mathbin{\dot\cup}R\mathbin{\dot\cup}W,\qquad
       (F,R,W)=(L,C,\varnothing)\quad\text{initially}.
\]
Vertices in $F$ are fixed and have degree $k-1$. The set $R$ consists
of the centers still selected, and $W$ consists of vertices of $B$
of degree at most $k-2$. Keep a separate pool $P\subseteq A$,
initially $H$. A component is \emph{used} once we remove one center
with at least $k-1$ private neighbors, insert two of its private
neighbors and put at least one of them in $W$. We never use that
component again. Until the final repair, $F$ and $W$ can only grow.

If $|Z|=s$, go to \secname{sec:pool}. Otherwise apply the first
available step.
\begin{enumerate}
\item If a vertex in $B\setminus\cl{Z}$ has degree at most $k-2$,
add one such vertex to $W$ and repeat.
\item Put $E=P\setminus\cl{Z}$. If $|Z|+|E|\ge s$, add $s-|Z|$
members of $E$ to $Z$ and go to \secname{sec:pool}. This is an
independent completion since $P\subseteq A$.
\item Find an unused tree component $D$ satisfying
\begin{equation}\label{eq:untouched}
                     N(D)\cap\cl{F\cup W}=\varnothing .
\end{equation}
Apply \secname{sec:opening} to it. Increase $|Z|$ by one and repeat.
\end{enumerate}

A conditional consequence of the invariant is
\begin{equation}\label{eq:coverage}
   V\setminus\cl{Z}\subseteq P\setminus\cl{Z}=E
       \qquad\text{whenever step 1 is unavailable}.
\end{equation}
Initially $A\setminus Z=H=P$. Each degree-$k$ vertex in $B$ has a
neighbor in $L$, and each degree-$(k-1)$ vertex there has a neighbor
in $L\cup C$ by Lemma~\ref{lem:criterion}. Thus only vertices of degree
at most $k-2$ in $B$ could be uncovered outside $P$. Their presence
would enable step~1. Adding one such vertex only increases coverage.
A replacement in step~3 may free new candidates for step~1. In
\secname{sec:opening} we show that the invariant survives and that
\eqref{eq:coverage} again holds whenever step~1 fails.

\begin{lemma}\label{lem:count}
Assume \eqref{eq:coverage} and the stated rules for using components.
If steps 1 and 2 fail, a component satisfying step 3 exists.
\end{lemma}
\begin{proof}
Suppose no such component exists. Beyond $\cl{F\cup W}$ an unused
component covers at most $k|D|$ vertices. Indeed, in the equality case
of \eqref{eq:tree} it is a tree and at least one right vertex is already
covered. In a used component, let $x$ be the removed center. Its at
least $k-1$ private neighbors have no incidence with the remaining
centers. Thus even if those centers are now disconnected,
\begin{align*}
 |\cl{D\setminus\{x\}}|
   &\le |D|-1+|N(D)|-(k-1)\\
   &\le k(|D|-1)+1 .
\end{align*}
Thus each used component contributes at most one more than $k$ times
the number of retained centers.

Let $u$ be the number of used components. We have $|W|\ge u$.
Each member of $F$ covers at most $k$ vertices, and each member of
$W$ covers at most $k-1$. Summing the bounds gives
\[
 |\cl{Z}|\le k|F|+(k-1)|W|+k|R|+u\le k|Z|.
\]
By \eqref{eq:coverage} and failure of step 2,
$ks\le k|Z|+|E|\le k(|Z|+|E|)<ks$, a contradiction.
\end{proof}

\subsection{Opening an incidence tree}\label{sec:opening}

In a tree $D$ satisfying \eqref{eq:untouched}, choose $x$ as in
Lemma~\ref{lem:tree}. Write $Q$ for its private neighbors and
$Q^*=\{y\in Q:d(y)=k-1\}$ for the \emph{critical} ones.
Only the incidences with $C$ determined the tree. The edges within
$Q$ now determine which choices are safe.

\begin{lemma}\label{lem:private}
Every $y\in Q$ is low and has exactly one neighbor in $Z$, namely $x$.
The set $Q^*$ is a clique.
\end{lemma}
\begin{proof}
The edge $xy$ and $d(x)=k$ give $d(y)\le k-1$.
By \eqref{eq:untouched}, $y$ neither belongs to nor has a neighbor in
$F\cup W$. Privacy leaves only $x$ among the selected centers.
Each $y\in Q^*$ has no neighbor in $L\subseteq F$ and cannot have
a neighbor in $H$ by the $k$-bound. Hence $x$ is its only neighbor
in $A$. Proposition~\ref{prop:shortstop} gives the clique assertion.
\end{proof}

If $Q$ were a clique, every $y\in Q$ would have
$k-1\le|Q|\le d(y)\le k-1$. Thus $Q\cup\{x\}$ would be a $K_k$
with just one external edge, incident with $x$. Lemma~\ref{lem:peel}
would have found a pendant clique before the search began.
Consequently $Q$ contains a nonedge. Remove $x$ from $R$, mark $D$
used and make one of the following replacements.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{A nonadjacent pair in $Q$ meets $Q^*$.}
Choose such a pair $y,w$ with $y\in Q^*$. Add $y$ to $F$ and $w$ to
$W$. By Lemma~\ref{lem:private}, $w\notin Q^*$, and $y$ covers all
of $Q^*$ and $x$.
\item \emph{No nonadjacent pair in $Q$ meets $Q^*$.}
Choose any nonadjacent pair in $Q$ and add both vertices to $W$.
Both have degree at most $k-2$. If $Q^*=\varnothing$, add $x$ to $P$.
If $Q^*\ne\varnothing$, record $Q$ as a \emph{group} required to
retain a representative in the final class. Designate any $y\in Q^*$
as its \emph{backup}. Every member of $Q^*$ is adjacent to every other
member of $Q$, and is adjacent to $x$. Since $|Q|\ge k-1$ and
$d(y)=k-1$, we have
\begin{equation}\label{eq:backup}
             |Q|=k-1,\qquad N(y)=\{x\}\cup(Q\setminus\{y\}).
\end{equation}
Thus any representative covers $x$ and all of $Q^*$.
\end{enumerate}

\begin{proposition}\label{prop:opening}
Each replacement preserves independence, increases $|Z|$ by one,
adds at least one member to $W$ and preserves the coverage invariant.
The groups are disjoint. The first phase returns a set $Z$ of size $s$.
\end{proposition}
\begin{proof}
Both new vertices had only $x$ as a neighbor in $Z$ by
Lemma~\ref{lem:private}, and they are nonadjacent. The size and
degree assertions follow from the two cases. Groups from different
openings lie in disjoint original right sides.

Consider a vertex of $B$ of degree $k-1$ that was covered by $x$.
If it is private, it lies in $Q^*$ and is now covered by the fixed
choice in (i) or by a representative in (ii). Otherwise it has another
center in $D$, and that center stays in $R$ permanently because $D$
is used only once. Degree-$k$ vertices in $B$ remain covered by $L$.
This proves the invariant. Each removed center is either covered by
a fixed vertex or a group,
or belongs to $P$. Thus any uncovered vertex outside $P$ would have to
be in $B$ with degree at most $k-2$, in which case step 1 is available.
This proves \eqref{eq:coverage}. Lemma~\ref{lem:count} now ensures
that the procedure continues whenever needed. Each continuing pass
increases $|Z|$, so it must finish.
\end{proof}

\subsection{Repairing the pool and restoring a group}\label{sec:pool}

Suppose we have obtained $|Z|=s$, possibly by adding some vertices of
$P$ in step 2. Keep $F\cup R$ fixed. For each recorded group require
at least one representative in $Z$. The importance of recording the
whole group is that the two vertices inserted at its creation may both
be displaced. Equation~\eqref{eq:backup} gives an insertion that is
safe exactly when needed, even after a final fill
from $P$. For instance, at $k=5$ let $Q=\{u,v,w,y\}$ with $y$ adjacent
to $u,v,w$ and $x$. If the first two representatives $u,v$ are both
lost and the group is empty, none of the four neighbors of $y$ is
present.

\begin{lemma}\label{lem:spare}
If $\mathcal Q$ denotes the family of groups, the following count
holds even though $F$ can now contain vertices outside $A$.
\begin{equation}\label{eq:account}
                |F|+|R|+|P|+|\mathcal Q|=|A|<s .
\end{equation}
The pool $P$ is independent and has no neighbors in $F\cup R$.
In a selection of size $s$, protecting $F\cup R$, all selected members
of $P$ and one representative of each nonempty group leaves at least
one unprotected vertex.
\end{lemma}
\begin{proof}
Initially the first three sets partition $A$. For every center removed
from $R$, exactly one fixed vertex, one pool member or one group enters
the count. All other additions to the selection leave this count
unchanged. The pool lies in $A$, which is independent. A vertex of
$H$ cannot be adjacent to any vertex of $F\cap B$, since each has
degree $k-1$. A center added to $P$ cannot be adjacent to such a fixed
vertex either, since that vertex is private to another center. The
remaining fixed vertices and $R$ lie in $A$. The last claim follows by
bounding the number protected by the left side of \eqref{eq:account}.
In particular, filling a place from $P$ cannot use up the last spare:
we have already counted every member of $P$, selected or not.
\end{proof}

Call an unprotected vertex a \emph{spare}. Choose the representatives
afresh when requesting a spare. While some $x\in P\setminus Z$ has at most
one neighbor in $Z$, perform the following operation.
\begin{enumerate}
\item If $x$ has one neighbor in $Z$, replace that neighbor by $x$.
If it has none, replace a spare by $x$.
\item If a group has become empty, replace a spare by its backup.
\end{enumerate}

\begin{lemma}\label{lem:pool}
Each operation preserves independence and size, keeps $F\cup R$,
restores representation of all groups and strictly increases $|P\cap Z|$.
At termination $S=Z$ satisfies Lemma~\ref{lem:criterion}.
\end{lemma}
\begin{proof}
A unique neighbor of $x$ in $Z$ cannot lie in $F\cup R\cup P$
by Lemma~\ref{lem:spare}. Removing it leaves $x$ free to enter.
When $x$ has no neighbor, the same lemma supplies a spare. This first
replacement inserts a pool member and removes none.

Since groups are disjoint, at most one group $Q$ can be empty after
this replacement. Its original center was removed from $R$ and never
entered $P$. It has not returned to $Z$, since subsequent insertions
come from $B$ or $P$. By \eqref{eq:backup} the backup has no neighbor
in $Z$. Protecting the other groups still leaves a spare by
\eqref{eq:account}. Replacing it by the backup restores the missing
group and preserves all selected pool members. Hence at most $|P|$
operations are possible.

At termination every member of $P\setminus S$ has at least two neighbors
in $S$, in particular every omitted vertex of $H$. Each removed center
outside $P$ has a fixed neighbor or a representative of its group.
Every vertex of $L$ remains selected. The coverage of degree-$(k-1)$
vertices in $B$ proved in Proposition~\ref{prop:opening} used only $L$,
fixed vertices, retained centers and representatives. All these
guarantees hold at termination, proving the two requirements.
\end{proof}

\begin{proposition}\label{prop:short}
At a short stop the procedure returns an independent $s$-set whose
deletion leaves the $(k-1)$-bound.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:opening}, Lemma~\ref{lem:pool} and the
coverage criterion of Lemma~\ref{lem:criterion}.
\end{proof}

\section{Correctness and the cost of the strict construction}\label{sec:cost}

\begin{proposition}\label{prop:correct}
Each strict node of order $ks$ returns $k$ independent classes of size $s$.
\end{proposition}
\begin{proof}
Induct on the order. The base cases, peel and greedy step were
justified in Section~\ref{sec:reduction}. The cut search terminates
by Lemma~\ref{lem:rounds}. At a full stop Proposition~\ref{prop:quota}
leaves two smaller instances with parameters $(q_0,s),(q_1,s)$ and the
corresponding strict bounds. Their disjoint palettes use $k$ labels
when the remainders vanish and $k-1$ when one label is set aside.
At a short stop Proposition~\ref{prop:short} leaves a smaller instance
with parameters $(k-1,s)$ and the required strict bound. In each case
a class set aside is independent and uses a fresh label.

For an implementation with one global array of labels, consider a
clique awaiting restoration. Any previously colored vertex outside
the current node belongs to a palette separated from this one by an
ancestor split or by an ancestor's reserved color. Every ancestor
clique that kept the same palette is still uncolored. Hence the only
already assigned labels in the current palette occur in its child.
The unique external neighbor in that child forbids one label at the
center. If it forbids the first label, swapping the first two labels
of the clique suffices, even through a chain of restorations.
\end{proof}

\subsection{Summing the searches}

Write $K$ for the initial palette as in Section~\ref{sec:reduction}.
A \emph{shift} moves one vertex across the cut. A batch of size $u$
makes $u$ shifts and a short exchange makes three. We count separately
the rounds beginning with a short side, since the search for the third
rule there can cost more than a singleton test.

Write $\mathcal I$ for the internal nodes that do not peel a clique,
including those using the greedy shortcut. Sums over these nodes use
their local values of $k,s,p$.

\begin{lemma}\label{lem:sum}
There are at most $2N$ nodes. Moreover,
\[
 \sum_{\mathcal I}s\le2N,\qquad
 \sum_{\mathcal I}s^2\le2N^2/K .
\]
The sum of the potential gains in all searches is at most $3N^2$.
\end{lemma}
\begin{proof}
Charge a unary node to a deleted vertex and a leaf to one of its
vertices. The charges are distinct, and the number of binary nodes is
one less than the number of leaves. For the weighted count put
$W(k,s)=(2k-1)s$. Subtract the sum of the child weights from the
parent weight. A peel gives $2k-1$, a unary palette reduction gives
$2s$, and a split gives $s$ or $3s$ according as $q_0+q_1=k$ or $k-1$.
Thus each node in $\mathcal I$ contributes at least $s$. Telescoping
and dropping leaf weights gives $\sum_{\mathcal I}s\le W(K,s_0)\le2N$.
Since $s\le s_0=N/K$, multiplying the first bound by $s_0$
gives the second. This is why a peel
precedes any work charged to the class size.

By \eqref{eq:cap} a short stop has gain at most $s^2$.
A full stop has gain at most $s\,e(V_0,V_1)+s^2$. Each edge crossing
a final full cut either meets the reserved class or goes to different
children at that split. Hence it cannot cross another final full cut,
and $s$ never increases on descent. Writing $G_0$ for the padded graph,
\begin{equation}\label{eq:finaledges}
 \sum_{\text{full stops}}s\,e(V_0,V_1)
 \le s_0|E(G_0)|\le s_0 N(K-1)\le N^2 .
\end{equation}
The middle inequality uses $\Delta(G_0)\le2K-2$.
Adding the $s^2$ terms proves the gain bound.
\end{proof}

A successful full round pays for every shifted vertex from its gain.
Thus there are at most $3N^2$ full shifts and at most that many
successful full rounds. Lemmas~\ref{lem:rounds} and~\ref{lem:sum}
give at most $12\sum_{\mathcal I}s^2\le24N^2/K$ short rounds. Adding
at most $2N$ terminal full inspections gives at most $32N^2$ rounds.
Each short move shifts at most three vertices, so the total number of
shifts is at most $80N^2$. At a node of $\mathcal I$ a greedy or
quota selection uses at most $s$ steps. Here a step is a single choice. A short selection uses at most
$s+1$ passes plus $2|P|$ insertions, with $|P|<s$. Even allowing $6s$
steps per node gives at most $12N$ in all.

\subsection{Maintaining the cut}

For $n=K+1$ the padding clique has $K-1$ vertices, so writing out
its edges could take quadratic space even on an edgeless input.
Filter the input rows once per node and list the $t$ surviving
padding vertices once in label order. The node is induced, so these
vertices still form a disjoint clique. For $t\ge2$ the local bound
gives $2(t-1)\le2k-1$, hence $t\le k$, also true for $t=0,1$.
A padding vertex $x$ has degree $t-1$, available in constant time.
Skipping $x$ in the shared list scans its row in the same order and
in the same $O(1+d(x))$ time as an explicit row.

Degrees, the initial high set in decreasing degree order by buckets, and the initial counts
$d_{V_1}(x)$ take $O(KN)$ time. Store the two sizes, side bits,
these counts and the number of crossing edges. On a flip out of side
$i$ increase the last count by $2d_{V_i}(x)-d(x)$ before moving $x$,
and update the neighbor counts only in its row.

For each side and each of the two degree types keep doubly linked
buckets with keys
\[
               2d_{V_i}(x)-d(x)\in[-2k,2k].
\]
The offset $k-2q_i$ is common to the side and is stored separately.
Only the flipped vertex and its neighbors require removal and
reinsertion, in $O(k)$ time per flip. A scan of $O(k)$ heads finds
the maximum on each side and so decides the singleton tests.
For a batch repeatedly take a head of score one, finishing the low
bucket first. Temporarily unlink the chosen vertex and its neighbors,
and restore the touched entries before making the flips. A successful
batch thus costs $O(ku)$ including its updates. A failed batch and
the ensuing single tight-edge scan cost $O(KN)$, marking closed
neighborhoods as the reservation grows. This happens at most once per
node. By Lemma~\ref{lem:sum} and the shift count, the singleton,
batch and flip costs sum to $O(KN^2)$.

\subsection{Finding short exchanges}

Call a pair \emph{live} if it meets the conditions on $y,z$ in
rule~3 of Section~\ref{sec:stopping} for some center $x$.
On entry to a short interval push all vertices on a stack, with
one membership bit per vertex. After each flip within the interval
push the flipped vertex and its neighbors if absent. Implement a
simultaneous exchange by three flips and resume testing only when
all three are complete. Discard the stack on leaving the interval.

When rule~3 is reached, pop an end $y$ and clear its bit. Check its
degree, side and number of contacts with the short side. If eligible,
find its unique contact $x$ in its row, check $d(x)=k$, mark $N(y)$
and scan $N(x)$ for another eligible end $z\ne y$ not marked. Clear
the marks by the same row. Stop at success or an empty stack. Each
pop costs $O(k)$.

\begin{lemma}\label{lem:queue}
At the start of every short inspection and after every unsuccessful
pop, at least one end of every live pair is on the stack.
\end{lemma}
\begin{proof}
Initially both ends are present. An unsuccessful pop certifies that
the popped end belongs to no live pair. A successful pop starts an
exchange immediately and that end is touched again. A newly live
pair requires a change in the side or the short-neighbor set of at
least one end, since adjacencies and center degrees are fixed. Every
such end was pushed or already present. These arguments apply also
when a higher-priority rule intervenes before the next pop.
\end{proof}

There are at most $s+1$ interval entries per search by the proof of
Lemma~\ref{lem:rounds}. Initializations therefore contribute at most
$N\sum_{\mathcal I}(s+1)\le4N^2$ entries. Every short shift adds at
most $2K$ entries. A stack initialization and its eventual pops thus cost $O(KN^2)$
in total. Since a short round has at most three shifts, the
additional push and pop work is bounded by
\[
                 O\left(K^2\sum_{\mathcal I}s^2\right)=O(KN^2).
\]
Here the factor $1/K$ in the second tree bound is essential.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:correct} and Lemma~\ref{lem:padding} give the
coloring. Besides the searches, allow $O(KN)$ per node for filtering,
peeling, checking the output sets and forming child lists. Allow
another $O(KN)$ per selection step, including fresh scans for minimum
degrees and crossing counts in the quota procedure.

For the short side, traverse the incidence graph once to form
components and store their right sides and private lists. In one
selection pass mark the covered vertices and inspect these disjoint
lists. Testing all pairs in one private set costs $O(k^2)$ by marking
one row at a time, within $O(KN)$. Representatives and spares take
linear scans since groups are disjoint. The node and step counts
therefore give total time $O(KN^2)=O(Kn^2)$.

In depth-first order the vertex lists of pending siblings and peeled
cliques are disjoint from each other and from the active list.
Store each attachment by an index and reuse all search storage.
The cut stores crossing counts and peeling refines one row at a time.
The incidence graph in Section~\ref{sec:short} uses only input edges.
Indeed, its centers have degree $k$, whereas a padding vertex has
degree at most $k-1$ and no original neighbor. Thus the rows, shared
list, vertex records, buckets, output and scratch space together use
$O(n+m)$ words since $N<2n$. Visits to padding edges still count
toward the time bound.
For $K\ge n$ assign distinct labels in $O(n)$ time and space.
\end{proof}

\section{Linear-time exact decision at equality}\label{sec:test}

The decision algorithm separates two questions. Can the ordinary
components be colored equitably? If their totals are equal, can one
make a prescribed pair of totals differ by two? We state explicitly
the external theorems used to answer them.

\begin{lemma}[Saturation]\label{lem:saturation}
Admissibility is hereditary under both vertex and edge deletion.
\end{lemma}
\begin{proof}
In either exceptional graph each edge already has degree sum $2r$
and every vertex is incident with an edge. An extra incidence anywhere
would violate the bound, even on the one-vertex shore of a star.
Consequently any copy as a subgraph is already a whole component.
Deletions cannot create such a copy, and degrees only decrease.
\end{proof}

Traverse connected components by a queue. At order $r+1$ all degrees
equal $r$ exactly for the forbidden clique. At order $2r$ mark the
neighbors of a single vertex as the opposite shore. Test odd size,
that all edges cross and that each degree equals the opposite shore
size. The last two conditions give completeness, and every biclique
passes with its actual shores. The tests and, if requested, listing
the exceptional vertices or shores take $O(n+m)$ time and words.
Reject a clique and otherwise set aside the $t$ odd-shore components.

\subsection{Structural inputs}

\paragraph{Proper colorability.}
In any $K_{r+1}$-free graph with $\Theta\le2r$, repeatedly delete
a vertex of current degree at most $r-1$. In a nonempty core every
degree is at least $r$, so the Ore bound forces every component to be
$r$-regular. Since $r\ge3$, Brooks' theorem~\cite{B} colors each
component with $r$ colors. Greedy reinsertion in reverse order
finishes. This proves proper $r$-colorability of $R$ independently
of any equitable existence theorem. Alternatively, the hole
argument of Lemma~\ref{lem:hole} proves this directly by inserting
vertices one at a time, starting from the empty graph.

\paragraph{Equitable colorability.}
The main theorem of Wu and Peng~\cite[Section~1]{WPore} gives
equitable $r$-colorings of ordinary components. We use this input
only for positive decisions outside our constructive cases. For $\Delta\le r$ either~\cite[Theorem~A]{PWclw}
or~\cite[Theorem~1.6]{CS} would suffice. The
construction in Section~\ref{sec:fixed} starts with an empty edge set
and needs neither assertion. The negative decisions use neither. The reference in~\cite{WPore}
to the running time of this test concerns the algorithmic consequence
only. Its existence proof is independent of this test.

\paragraph{Rigidity.}
For an $r$-colorable graph of order divisible by $r$ with
$\Theta\le2r$, Kierstead and Kostochka~\cite[Theorem~22]{KK09}
give the equivalence of the following statements.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The graph is rigid.
\item It has an equal coloring and no near coloring.
\item Its vertices partition into sets inducing $r$-basic graphs.
\end{enumerate}
Here (iii) is their $r$-decomposability. Edges between parts are
allowed. On the same degree-sum and divisibility hypotheses,
an equal coloring and $\Delta>r$ imply a near coloring
by~\cite[Lemma~23]{KK09}, also proved by Lemma~\ref{lem:local}
below. Thus rigidity forces $\Delta\le r$. For graphs with
$\chi,\Delta\le r$ and order divisible by $r$, the equivalence is
\cite[Theorem~4]{KK10}. Its proof uses the core graphs of
\cite[Lemma~1]{KK10} and the derived graphs of
\cite[Proposition~1]{KK10}. Together these give $K_r$ and the
nonclique templates below for the respective palettes.

\paragraph{Disconnected graphs.}
Kierstead and Kostochka~\cite[Theorem~10]{KK09} assume their
Conjecture~8 for connected graphs of order at most $n$ with
$\Theta\le2r$. For an $r$-colorable graph of order $n$ under this
bound, they characterize failure by $r\mid n$ and the presence
of an odd-shore biclique whose deletion leaves an $r$-decomposable
graph. Wu and Peng~\cite[Section~1]{WPore} prove the connected
hypothesis and state the resulting disconnected characterization.
We give the transfer argument below so that only the ordinary
components of the given input need equitable colorings.

\subsection{The ten templates and the recognition procedure}

The graphs $F_1,\ldots,F_{10}$ in Table~\ref{tab:templates} agree up to
relabeling with Figures~1--3 of~\cite{KK10}. Figure~1 gives
$F_1,F_2$, Figure~2 gives $F_3,F_4$, and Figure~3 gives
$F_5,\ldots,F_{10}$. Here are their complete edge lists.
Vertices of an order-$h$ template are $0,\ldots,h-1$.
Write $ij$ for the unordered pair $\{i,j\}$ when both indices are
single digits, and use $(i,j)$ for clarity otherwise. Put
\[
 C_i^p=\binom{\{i,\ldots,i+p-1\}}{2},\qquad
 D_i=C_i^4\setminus\{(i,i+3)\}.
\]
Thus $D_i$ is a diamond with tips $i,i+3$. In the following table
addition of edge sets means union. Use the abbreviations
\begin{align*}
 A&=C_0^4+\{04,14,25,35\},\\
 T&=C_0^3+C_3^3,\qquad B=T+\{03,16,46,27,57\},\\
 U&=\{46,47,56,57,68,69,(7,10),(7,11)\},\\
 Z&=\{(6+i,6+((i+1)\bmod 6)):0\le i<6\},\\
 P&=\{(i,6+2i),(i+3,7+2i):0\le i<3\}.
\end{align*}
For $F_1$ let $I_j=\{2j,2j+1\}$, with $j$ modulo five, and let
$J_j$ be all four edges joining $I_j$ to $I_{j+1}$.

\begin{table}[htbp]
\centering\small
\caption{Nonclique basic graphs in the numbering of~\cite{KK10}.
The order column specifies the vertex set and the last column all edges.}
\label{tab:templates}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrl@{}}
\toprule
Graph & $r$ & Order & Edge set\\
\midrule
$F_1$ &5&10& $\displaystyle\bigcup_{j=0}^4\left(\binom{I_j}{2}\cup J_j\right)$\\[3pt]
$F_2$ &4&8 & $D_0+D_4+\{04,05,14,27,36,37\}$\\
$F_3$ &4&8 & $A+(C_4^4\setminus\{45\})$\\
$F_4$ &4&12& $A+U+C_8^4$\\
$F_5$ &3&6 & $D_0+\{04,45,35\}$\\
$F_6$ &3&9 & $D_0+D_4+\{04,38,78\}$\\
$F_7$ &3&12& $D_0+D_4+D_8+\{04,38,(7,11)\}$\\
$F_8$ &3&9 & $B+\{68,78\}$\\
$F_9$ &3&12& $B+D_8+\{68,(7,11)\}$\\
$F_{10}$ &3&12& $T+Z+P$\\
\bottomrule
\end{tabular*}
\end{table}

For example $F_1$ replaces each vertex of a pentagon by an edge
and joins consecutive pairs completely. In $F_{10}$ two triangles
attach to alternate vertices of a hexagon. All the nonclique
templates are connected and have at most twelve vertices.

\begin{lemma}\label{lem:rigid}
On the colorable inputs of the rigidity theorem, the following
procedure decides rigidity. Reject a degree above $r$. Exhaust the
induced nonclique templates of the given palette, in table order,
removing one occurrence at a time. Next remove $r$-cliques as long
as possible. Accept exactly when nothing remains.
\end{lemma}
\begin{proof}
We implement the recognition procedure of \cite[Corollary~3]{KK10}.
By \cite[Lemma~8 and the following remark]{KK10}, any basic copy in
a graph with a basic decomposition lies in one part, and only $K_3$
and $K_4$ can be properly contained in a different basic graph of
the same palette. Thus a nonclique choice is a whole part of
every decomposition. Once none remains, a decomposable residue
consists of clique parts and the same containment assertion makes
every $K_r$ a whole part. Restrictions after deleting parts retain
the decomposition. An induced occurrence on surviving vertices
cannot be created by deleting other vertices, so completed template
searches need not be repeated. Conversely successful exhaustion
explicitly partitions the input into induced basic graphs. Apply
the structural equivalence.
\end{proof}

\paragraph{One pass per fixed template.}
Store the restricted neighbor lists in increasing order and mark
the surviving vertices in an indexed array. Order the template vertices by repeatedly maximizing the number of
earlier neighbors, breaking ties by higher template degree and then
smaller index. Try each surviving vertex once as the first image,
in index order. For each later vertex, connectedness supplies an
earlier neighbor. Try the surviving neighbors of that neighbor's
image, checking injectivity and all prescribed edges and nonedges
to earlier images. On success unmark the copy. A failed root stays
unsuccessful after deletions, and a successful root is gone.
Thus one pass exhausts the template. Since $r\le5$ in this phase,
each image check costs constant time using the short rows. Even
$10n\sum_{i=0}^{11}5^i<2^{30}n$ bounds the total number of attempts.

\paragraph{Cover the next live vertex.}
Before testing cliques, reject rigidity if any surviving vertex has
live degree below $r-1$. Now scan the vertex order once, skipping
deleted vertices. At the next live pivot $v$ find one $K_r$ through
$v$ or reject immediately. Indeed, after the nonclique phase, a
decomposition must cover this very vertex by a clique part, and
Lemma~\ref{lem:rigid} permits deleting any such choice.

Write $U$ for its live neighborhood. For $|U|<r-1$ fail, and for
$|U|=r-1$ require $U$ to be complete. At $|U|=r$ form
\[
            I_v=\bigcap_{\substack{\{x,y\}\subseteq U\\xy\notin E}}\{x,y\}.
\]
At least one pair is missing by proper colorability. Initialize with
that pair and intersect with each later missing pair in turn. An
omission $z$ works precisely when it meets every missing pair, that
is, $z\in I_v$. Take the first such $z$ if one exists.

\begin{lemma}\label{lem:pivot}
The rigidity test takes $O(n+m)$ time and words on its stated domain.
\end{lemma}
\begin{proof}
After the initial degree check every original row in the tested
graph has length at most $r$. For each $x\in U$, mark its row in
a shared array, scan $U$ and clear the marks using the same row.
This implements the $O(r^2)$ neighborhood test of
\cite[proof of Corollary~3]{KK10} without an adjacency matrix.
Every successful pivot removes $\binom r2$ distinct clique edges.
These disjoint sets pay for all successes. There is at most one
failure. If the live minimum-degree pretest passed on a nonempty
residue, that residue then had at least $r$ vertices and $\binom r2$
edges. Charge that stock once more for the failure, even if much of
it has since been removed. The pretest itself and the vertex scan
are linear. The template bound and the shared storage give the result.
\end{proof}

\subsection{Transfers and the exact criterion}

\begin{proposition}\label{prop:test}
Subject to the stated existence and structural theorems, the criterion
of Theorem~\ref{thm:decision} is necessary and sufficient.
\end{proposition}
\begin{proof}
A component $K_{r+1}$ precludes even proper coloring. Suppose instead
that $t=1$, $r\mid |V(R)|$ and $R$ is rigid. An equitable coloring
of the union would be equal, and its restriction to $R$ would be
equal too. Each label would then occur twice on the biclique.
Pairing within its odd shores is impossible. This proves both
obstructions. For the converse we only need the existence of an
equitable coloring on each ordinary component. The following argument
also shows how to combine supplied equitable component colorings,
using a near coloring when a single biclique requires it.

Color each ordinary component equitably.
Align its largest classes
with the smallest current totals. Adding a common number everywhere
and then one unit to an initial segment of the smallest totals
preserves a spread of at most one. This gives an equitable coloring
of $R$, including when $R$ is empty.

Write $\mathbf e_i$ for a unit vector and $\mathbf 1$ for the
all-ones vector. For any two distinct labels $i,j$ an odd-shore
biclique can contribute
\begin{equation}\label{eq:transfer}
                  2\mathbf 1-\mathbf e_i+\mathbf e_j .
\end{equation}
Take a singleton of color $i$ on the smaller shore and a triple of
color $j$ on the larger, which has size at least three. Both remainders
are even. Pair each within its shore and use the other labels once
each. Either shore may be chosen first in a tie.

For $t=0$ we are done. For $t\ge2$ choose the ordered pairs of
\eqref{eq:transfer} along a closed walk of length $t$ on three labels,
with consecutive labels distinct. Alternate two labels for even $t$.
For odd $t$ alternate on the first $t-1$ positions and put the third
label last, then return to the start. The deviations telescope.
If $t=1$ and $r\nmid |V(R)|$, take $i$ at a larger total and $j$
at a smaller one. Their relative sizes interchange.

Finally suppose $t=1$ and $r\mid |V(R)|$. Now $R$ is nonrigid
and we have an equal coloring of it. The equivalence above gives
a near coloring. Choose $i$ at the surplus and $j$ at the vacancy.
Equation~\eqref{eq:transfer} cancels both.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
Use Proposition~\ref{prop:test}. Only $t=1$ and $r\mid |V(R)|$
require a rigidity call. The proper-colorability argument establishes
its hypothesis, and Lemma~\ref{lem:pivot} gives the bound. The empty
remainder passes the rigidity test. The direct case and input
conversion were described in Section~\ref{sec:intro}.
\end{proof}

For example, adding $K_r$ to a single odd-shore biclique preserves the
obstruction, whereas adding $r$ isolated vertices permits compensation.
The latter vertices can supply the missing unit by a single recoloring.

\section{Quadratic-time compensation from an equal coloring}\label{sec:compensate}

We now construct the transfer used in the last case of
Proposition~\ref{prop:test}. Starting with an arbitrary equal coloring
$f$, test rigidity. On failure maintain an equal coloring on a nonrigid
graph until a near coloring is found. Each descent has one successor
and restores one vertex of each color on the way back. In particular
the argument permits disconnected graphs throughout. The local
structure follows Kierstead and Kostochka~\cite[Lemma~23]{KK09}
and~\cite[Lemma~1, pp.~205--209]{KK10}. The cost depends on how we
choose clique attachments and how far we search for switches.

\subsection{Unique contacts}

On the vertices, draw $x\to v$ along an edge if $v$ is the only
neighbor of $x$ colored $f(v)$. Denote this digraph by $D_f$. It
differs from the digraph on classes in Section~\ref{sec:edits}.

\begin{lemma}\label{lem:local}
The following two moves from an equal coloring give near colorings.
If neither is possible, $\Delta\le r$ and the in-neighbors of each
vertex in $D_f$ form a clique.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Move one vertex to a different color missing in its neighborhood.
\item For nonadjacent $x,y$ pointing to $v$, move both to $f(v)$ and
move $v$ to a color of $x$ or $y$ all of whose occurrences in $N(v)$
are among $x,y$.
\end{enumerate}
\end{lemma}
\begin{proof}
Uniqueness and the exhaustion of the receiving color give propriety
in (b). The old color of $v$ gains one, and exactly one other loses
one, also when $x,y$ have the same color. Failure of (a) gives
$\delta\ge r-1$, hence $\Delta\le r+1$ by the Ore bound.
If $d(v)=r+1$, all its neighbors have degree $r-1$ and point to it.
A color occurring twice there gives (b). In the remaining distribution
one color occurs three times and every other color except $f(v)$
occurs once. Choose a neighbor in one of the singleton colors.
It misses some other neighbor of $v$ since its degree is $r-1$
including $v$. This gives (b) again. Thus $\Delta\le r$.
At a vertex of degree at most $r$ there is at most one doubled color
and none occurs three times. Two nonadjacent in-neighbors of different
colors include one of unique color there, and two of the same color
exhaust it. Either pair permits (b).
\end{proof}

\subsection{Lists and clique deletion}\label{sec:lists}

We use the following elementary form of Hall's condition. For a family
of lists, distinct representatives exist if every subfamily has at
least as many available elements in its union as it has lists.
Indeed, add one list at a time. Search from the new list along
permitted incidences and back from used elements to their matched
lists. A free element gives an augmenting path. If the search fails
the reached lists include the new list and exactly one matched list
per reached element, violating the condition. A direct lift of $r$ vertices gives them distinct
colors from $[r]$, excluding the colors at their respective external
neighbors. Such a lift preserves every difference of class sizes.
Call an outside neighbor imposing such a prohibition a \emph{port}.

\begin{lemma}[Dense lists]\label{lem:dense}
Suppose $r$ lists on $[r]$ satisfy Hall's condition and all but
possibly the first omit at most one color. A system of distinct
representatives can be found in $O(r^2)$ time and words.
\end{lemma}
\begin{proof}
Match greedily through the penultimate list. The first list is
nonempty and each subsequent list at these steps has size at least
$r-1$. If the last list forbids the unused color, some previous
list permits it by full union. Give that list the unused color and
give its former color to the last list, whose only prohibition was
the unused color. Row scans suffice.
\end{proof}

\begin{lemma}[Preserving nonrigidity]\label{lem:keep}
Suppose $G$ is nonrigid with a given equal $r$-coloring $f$,
$\Delta\le r$ and an $r$-clique $Q$. In one descent we
can obtain a near coloring or pass to an equal coloring of a smaller
nonrigid graph with a direct lift. At most two port trials suffice
for $r\ge6$, and at most $\binom r2$ for $3\le r\le5$.
\end{lemma}
\begin{proof}
Put $H=G-Q$ and restrict $f$. A clique is rainbow in every proper
$r$-coloring, so this restriction is equal and the restriction of
any unequal coloring remains unequal. In particular $H$ is nonrigid.
Each clique vertex has $r-1$ neighbors in $Q$ and hence at most
one port. This uses only the degree bound, so the clique step may
precede the two local moves.
A missing port gives one full list and all others have size at
least $r-1$, so every coloring of $H$ lifts by Lemma~\ref{lem:dense}.
Otherwise the lists have size $r-1$ and have full union whenever
the ports are not monochromatic. This verifies Hall's condition,
since any proper subfamily has at most $r-1$ members. In any proper coloring of $G$ they
cannot all have one color, since $Q$ uses that color. In particular
an unequal coloring witnesses two distinct ports $x,y$ for which
$H+xy$ is properly colorable and nonrigid. Retain an edge already
present. The degree bound persists because each endpoint has lost
an incidence.

For $3\le r\le5$ try all distinct pairs until a trial succeeds.
Exclude $K_{r+1}$ components first, so Brooks' theorem establishes
the hypothesis of the rigidity test. For $r\ge6$, first choose a
pair of different colors under $f$. If $H+xy$ is rigid, it partitions
into $r$-cliques by Table~\ref{tab:templates}. Some part $A$ uses
the new edge, or $H$ would be rigid. A third distinct port $z$ must
exist by the unequal-coloring witness. Pair it with an endpoint of
different current color, say $x$. If $z\in A$, the edge $xz$ was
already present. Otherwise $z$ has at most one neighbor in $A$
because $z$ already has $r-1$ neighbors in its own clique part.
Also $x$ has at most one neighbor outside $A$ in $H+xy$.
Thus $x,z$ have at most two common neighbors in $H$, fewer than
$r-2$. No new $r$-clique can use $xz$. In either case $H+xz$ is
nonrigid and retains the supplied coloring. Rename a successful pair
$x,y$.

If $f(x)\ne f(y)$ the restriction is ready. Otherwise let their
common color be $a$. If either can change to another color in $H$,
do so. This gives a near coloring respecting the edge. If neither
can, each has exactly one neighbor of each other color in $H$,
because each has degree at most $r-1$ there. Some other port has
color $c\ne a$ under $f$. Fix $b\notin\{a,c\}$.

Follow the two-color path from $x$ in $H[a,b]$, stopping at an end
or immediately before a first vertex $w$ of two-color degree at least
three. The start has degree one, so no return is possible through
degree-two vertices. In the branching case recolor $w$ with a missing
color outside $\{a,b\}$. Such a color exists because at least three
of its at most $r$ neighbors share one color. Interchange $a,b$ on
the traversed path, excluding $w$. Every former boundary edge in
these colors was incident with $w$, so the result is proper.

An even number of switched vertices leaves counts unchanged, and
an odd number changes them by $-\mathbf e_a+\mathbf e_b$. If there
is a branching vertex its change alone is a unit transfer in the
even case. In the odd case its old color is $b$, canceling the gain
in $b$. The result is equal or near. If $y$ was traversed it was
the other end and the path has odd order. Use the resulting near
coloring of $H$ without the extra edge. A port of color $c$ is still
present and the switched ends have color $b$, so the lists still
lift. Otherwise $x,y$ now differ, and in the equal case we continue
on the selected nonrigid graph $H+xy$.
\end{proof}

\subsection{Finding a move or a clique for large palettes}\label{sec:blocks}

For $r\ge6$ the cost of testing every neighborhood for completeness
at every descent would be excessive. Instead build incoming lists
and the lists of neighbors not pointed to, using one histogram of
neighbor colors per vertex. This costs $O(nr)$ by the Ore bound.
Use a missing color immediately. Next deal with a vertex of degree
$r+1$ by Lemma~\ref{lem:local}. At any vertex of indegree at least
$r-1$ test its incoming set for completeness. A missing pair gives
a move, and a complete set gives an $r$-clique with its recipient.
Each such terminal test takes $O(n+r^2)$ by row marking. In the
degree-$(r+1)$ case, take the repeated pair or scan the row of
one singleton-colored neighbor as in Lemma~\ref{lem:local}. Otherwise
all indegrees and outdegrees equal $r-2$, since each outdegree is at
least $r-2$ and their sums agree. Every degree is $r$, with two
neighbors of the same color accounting for the two absent outgoing
arcs.

Start a block at an unprocessed $v$ with
$A=\{v\}\cup N^-_{D_f}(v)$. Test this $(r-1)$-set for completeness,
taking a local move on failure. Scan its rows to count outside
contacts. An outsider complete to $A$ gives an $r$-clique. If $z$
has at least three contacts, it points to at least two, since the
two neighbors not pointed to have the same color. A member of $A$
missed by $z$ points to at least one of these two, giving a
nonadjacent incoming pair. We may therefore assume every outsider
has at most two contacts. If an arc enters $A$ from outside, its
recipient has at least $r-4$ incoming neighbors inside. The source
cannot see all of them in addition to the recipient, so again a
local move works.

Otherwise every pair in $A$ points both ways and all arcs at $A$
are internal. Mark it processed and continue. These blocks are
disjoint since processed vertices have no external arcs. Clearing
only touched entries gives $O(r^2)$ per block, with at most one
unfinished block, hence $O(nr)$ in total.

If blocks cover the graph, let $x,y$ be the two outside neighbors
of $v$. Their common color puts them in distinct blocks. Switch
$x$ with a block mate $z$ whose color differs from $f(v)$. This is
a mutual pair, so the switch preserves counts and propriety. Vertex
$z$ misses $v$ and $y$, since the only external neighbors of $v$
were $x,y$ and the two external neighbors of $y$ had color $f(v)$.
Now $v\to y$. Within the block of $y$, only the at most two vertices
seeing $z$ can lose an arc into $y$ by gaining a second neighbor of
its color. At least $r-4$ remain and $v$ sees at most one of them.
Use a missing color if one appeared, or this nonadjacent incoming
pair at $y$. Thus each stage gives a move or a clique within the
claimed cost.

\subsection{Localizing the switch search for small palettes}\label{sec:regular}

For $3\le r\le5$, handle $\Delta>r$ by Lemma~\ref{lem:local}.
Otherwise search for a clique by the single-omission test at every
vertex, in $O(n)$ time at these palettes. If one is found descend
by Lemma~\ref{lem:keep}.

Assume the local moves fail and $G$ has no $K_r$. Each vertex has
outdegree at least $r-2$ in $D_f$, since it sees all other colors
and has degree at most $r$. Its indegree is at most $r-2$ by the
incoming clique property. Summing forces equality at every vertex.
Thus $G$ is $r$-regular, with one duplicated neighbor color and all
other colors except the vertex's own occurring once. The two neighbors
of duplicated color are exactly those to which the vertex does not
point.

A mutual pair $x\to y\to x$ can exchange colors, preserving
propriety and counts. Use at most $d=2$ successive mutual switches
for three or five colors, and $d=3$ for four. After each sequence,
including the empty one, test for a local move. Failure throughout
allows the preceding regularity conclusions at every such state.

\begin{lemma}\label{lem:radius}
For a final move at $v$ it suffices to try switches with both ends
in the ball of radius $2d+1$ about $v$. The whole search takes $O(n)$
time for the stated palettes and depths.
\end{lemma}
\begin{proof}
The move uses colors at distance at most two from $v$. Starting with
these needed vertices, read a successful sequence backwards. Retain
a switch exactly when an endpoint is currently needed, and then add
both closed endpoint neighborhoods to the needed set. The retained
subsequence replays correctly by induction, since each mutuality
test sees the same colors and an omitted switch changes no entry
needed after it. The nearer endpoint of the $j$th retained switch
read backwards is at distance at most $2j$ and the farther at most
$2j+1$. This proves the radius bound. The degree is at most five.
For each center enumerate edges in this fixed ball, checking
mutuality in the current coloring using full rows and undoing each
trial in place. All local work per center is bounded by an absolute
constant.
\end{proof}

\subsubsection{Three colors}

Here indegrees and outdegrees are one, so $D_f$ partitions the
vertices into directed cycles.

\begin{lemma}\label{lem:mutual}
In the three-color regular case a two-cycle permits a local move
after at most two mutual switches.
\end{lemma}
\begin{proof}
Let $x,y$ be mutual with colors $1,2$. Their other neighbors have
color 3. Choose a neighbor $w\ne y$ of $x$ and let $z,z'$ be the
predecessor and successor of $w$. Since $y$ already points to $x$,
$w$ cannot point to $x$. Thus $w$ has two neighbors of color 1
including $x$, and $f(z')=2$.

If $z=z'$, then $z$ has two other neighbors of color 1. Neither
is $x$, since the only neighbor of $x$ of color 2 is $y$ and
$w$ cannot be adjacent to both $x,y$ in a triangle-free graph.
Those two neighbors do not meet $x$ or $y$, by the colors around
the mutual pair. After switching $x,y$ they still do not point
to $z$, and $w$ no longer points to $z$ either. This violates
indegree one unless a local move is possible.

If $z\ne z'$, then $z$ is the other neighbor of $w$ of color 1.
After switching $x,y$, the pair remains mutual and $w$ now points
to $z$. The outgoing arc of $z$ is unchanged, since $z$ sees neither
$x$ nor $y$. Unless a local move already works, the predecessor
and successor of $w$ now coincide. Apply the first case to the
mutual pair with the colors interchanged. Its switch is the inverse
of the one just made, so it would force a local move in the original
coloring, contradicting our assumption.
\end{proof}

\begin{lemma}\label{lem:threecycle}
With three colors a cycle rotation and a two-cycle shift suffice if the mutual search fails.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:mutual} no cycle has length two. Consecutive
triples on a cycle have three distinct colors by uniqueness of the
outgoing contact. Thus colors have period three. A chord from $v_i$
to $v_j$ would force $v_j$ to have the predecessor's color at $v_i$,
so $v_{j+1}$ would have color $f(v_i)$, contradicting uniqueness
at $v_j$. Each vertex has exactly one external neighbor, whose
color is that of its predecessor.

Take a shortest cycle $C$ and a cycle $C'$ containing an external
neighbor. Rotate $C$ alone, giving each vertex its successor's old
color. Counts and propriety persist, including on external edges.
Try local moves and two mutual switches by Lemma~\ref{lem:radius},
then undo the rotation on failure. If only part of $C'$ meets $C$,
take an arc $u\to w$ of $C'$ entering that part. Rotating $C$
changes the external contact of $w$ from the predecessor's color
to the successor's color at $w$. Indeed at the other end the
predecessor has color $f(w)$, so the successor has the third color.
Thus $w$ points back to $u$ while the outgoing arc of $u$ is
unchanged. Lemma~\ref{lem:mutual} finishes. Otherwise every vertex
of $C'$ meets $C$, and minimality of $C$ and the unique external
contacts give equal lengths and a perfect matching between the cycles.

Index them in directed order as $v_1,\ldots,v_k$ and $w_1,\ldots,w_k$
with $v_1w_1$ matched. Use colors modulo three with residues $1,2,3$.
Then $f(v_i)=i$ and $f(w_i)=4-i$ modulo three, since each matching
neighbor has the predecessor's color. If $v_2w_j$ is matched,
$j\equiv0\pmod3$. Interchange the colors of $v_1,v_2$, change
$w_1$ to color 1 and give $w_j,\ldots,w_k$ their successors' old
colors, using the old $w_1$ at the end. The suffix loses a 1 and
gains a 3, exactly offsetting the change at $w_1$.

For clarity, the new colors of $w_{j-1},w_j$ are $2,3$, and those
of $w_k,w_1,w_2$ are $3,1,2$. The two neighbors outside the
interchanged pair on the first cycle both had color 3. The two
changed matching pairs at $v_1,v_2$ now have colors $(2,1),(1,3)$.
Each other shifted $w$ changes from one less than its mate's color
to two less. Thus the coloring is proper. The vertex $w_{j-1}$
has lost its unique neighbor of color 1 unless $j=3$, when
$w_{j-2}=w_1$. Its mate did not change. A missing color gives the
local move.

Try each starting pair and both roles of the cycles.
Consequently failure forces each matched $v_iw_j$ to imply both
$v_{i+1}w_{j+2}$ and $v_{i+2}w_{j+1}$, with cyclic indices.
Starting at $v_1w_1$ gives $v_2w_3$, then $v_3w_5$, but also
$v_3w_2$. A matching then forces $k$ to divide three, giving a
forbidden triangle.
\end{proof}

\subsubsection{Cliques of order one below the palette}

Let $r\ge4$. The sets $Q_v=\{v\}\cup N^-_{D_f}(v)$ are
$(r-1)$-cliques. Work within one component.

\begin{lemma}\label{lem:overlap}
If all distinct $(r-1)$-cliques are disjoint, a mutual switch
permits a local move. Otherwise two distinct intersecting such
cliques have intersection size $j$ with $r-3\le j\le2$.
For any $(r-1)$-clique, a vertex outside it has at most one
out-neighbor and at most two neighbors in it.
\end{lemma}
\begin{proof}
In the disjoint case an arc $x\to v$ gives $Q_x=Q_v$ since
both contain $x$. It follows that these cliques are mutual in
both directions on every pair. Take the two neighbors $x,y$ of
duplicated color at $v$. Both are outside $Q_v$. In $Q_x$ choose
another vertex $x'$ with color different from $f(v)$, possible
since $r-1\ge3$. It misses $v$, since the only neighbors outside
$Q_v$ are $x,y$, and $y$ cannot belong to $Q_x$. Switch $x,x'$.
Now $y$ is unique in its color at $v$. Failure of local moves would
again force every arc to be within one of the same disjoint cliques,
contradicting $v\to y$.

For intersecting cliques their union is in the closed neighborhood
of any common vertex, so $2r-2-j\le r+1$. If a vertex $x$ outside a
clique points to two of its members, each other member of the clique
points to at least one of those two. Indeed its two non-outgoing
neighbors have the same color. The incoming clique property then
makes $x$ adjacent to the entire clique, giving a forbidden $K_r$.
At most one non-outgoing neighbor of $x$ lies in the clique since
the two have the same color. This gives the two bounds, and applying
them to a vertex in the difference gives $j\le2$.
\end{proof}

\subsubsection{Five colors}

\begin{lemma}\label{lem:five}
For $r=5$, a component with intersecting four-cliques is $F_1$
or admits a local move after at most two mutual switches.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:overlap} the two cliques consist of pairs $A,B,C$
with $A\cup B$ and $B\cup C$ complete and no edge between $A,C$.
Each vertex of $B$ has its five neighbors here. Hence $A,C$ have
exactly one color in common, the duplicated color at either member
of $B$. The vertex of $A$ with that color has no incoming arc from
$B$. Its three in-neighbors must be its partner and both outside
neighbors. They form a clique. The outside pair is therefore joined
completely to $A$, and the same reasoning applies at either end.

To see that this continuation has no ambiguity, the two vertices
of each middle pair have identical closed neighborhoods. The four
other vertices there induce two disjoint edges, so none of them
can have this same closed neighborhood. The pair is thus an entire
equivalence class for equality of closed neighborhoods. Continuing
one step in either direction makes the adjacent pair a middle pair
as well. These disjoint pairs have precisely two adjacent pairs
each, and all degrees are used. The component is a cyclic sequence
of pairs with complete joins between consecutive pairs.

Index the pairs cyclically and write $c_i$ for the unique color shared
by pairs $i,i+2$. If the two overlaps at pair $i$ were equal,
the vertex of that color in pair $i$ would have no incoming arc
from either neighboring pair, contradicting indegree three.
Thus pair $i$ has colors $\{c_{i-2},c_i\}$. Three consecutive pairs
use exactly five colors, so $c_{i-2},\ldots,c_{i+2}$ are distinct.
It follows that $c_{i+5}=c_i$ and the length is a multiple of five.
Length five gives $F_1$.

For length at least ten, interchange the occurrence of $c_{i-1}$
in pair $i-1$ with $c_{i-4}$ in pair $i-2$. Also interchange the
occurrence of $c_{i-1}$ in pair $i+1$ with $c_{i+2}$ in pair $i+2$.
In the first switch the two other neighboring pairs are $i$ and
$i-3$, which respectively lack $c_{i-4}$ and $c_{i-1}$. In the
second they are $i$ and $i+3$, which respectively lack $c_{i+2}$
and $c_{i-1}$. The displayed pair colors verify uniqueness in each
direction, and the switches do not interfere. Pair $i$ now misses
$c_{i-1}$ in its neighborhood, giving a local move.
\end{proof}

If the search failed throughout a five-color graph, every component
would be $F_1$, contrary to nonrigidity by Table~\ref{tab:templates}.

\subsubsection{Four colors}

A path square on $t$ vertices is a sequence of distinct vertices
with all edges at distances one and two along the sequence. Other
edges are allowed. A bow tie consists of two triangles sharing just
one vertex, with no further edges on their union.

\begin{lemma}\label{lem:bow}
For $r=4$, failure of the mutual search implies the presence of a
path square on six vertices.
\end{lemma}
\begin{proof}
Assume there is no such square. Lemma~\ref{lem:overlap} gives
intersecting triangles. If no diamond occurs, two intersecting
triangles induce a bow tie, since an extra edge between their
noncommon vertices would give a diamond. Otherwise choose a longest
path square $w_1,\ldots,w_t$, with $t=4$ or $5$. Its first four
vertices induce a diamond since $K_4$ is absent. By
Lemma~\ref{lem:overlap}, $w_1$ points to at most one of $w_2,w_3$,
and it points to at least one since they have different colors.
Its other outgoing arc goes to a vertex $u$ outside the diamond.
The other in-neighbor $v$ of $u$ sees $w_1$.

If $t=5$ then $w_1w_5$ is absent. Indeed, otherwise the four
neighbors of $w_3$ induce the cycle $w_1,w_2,w_4,w_5,w_1$, with
no diagonal by $K_4$-freeness. Some two opposite vertices have
the same color since only three colors occur on this rim. The other
two rim vertices each see that color twice, so each points to $w_3$.
They are nonadjacent, contradicting the incoming clique property.

Consequently $u$ is outside the whole path square. It misses $w_2$
since otherwise it could be prepended, contradicting maximality.
It also misses $w_3$, since for $t=4$ one may interchange the two
middle vertices, and for $t=5$ all neighbors of $w_3$ are on the
path. Since $w_2,w_3$ miss $u$ and $w_4$ and, if present, $w_5$
miss $w_1$, the common neighbor $v$ of $u,w_1$ is outside as well.
The same argument shows that $v$ misses $w_2,w_3$. Thus
$w_1,w_2,w_3,u,v$ induce a bow tie.

Label an induced bow tie $1,2,3,4,5$ with center 3 and side edges
$12,45$. Its incoming pair at 3 is adjacent, say $1,2$. The duplicated
color there occurs once on each side. Relabel within each side and
rename colors so the five colors in order are $1,2,3,4,1$.
Vertices 2 and 3 are mutual. Vertex 4 does not point to 3, so color
3 is duplicated there and $4\to5$. The other in-neighbor 6 of 5
sees 4 and is outside the bow tie, since 3 does not point to 5.
Its color is 2 or 3. If it is 2, switch vertices 2 and 3 and rename
the two colors so that vertices 3 and 6 now both have color 3.
The pair $2,3$ remains mutual. At either end the former color of
that end did not occur among its other neighbors.

Unless a local move already works, vertices 4 and 5 each see color
3 twice, and their remaining neighbors $u_4,u_5$ outside the six
displayed vertices have color 2. In particular $4\to u_4$ and
$5\to u_5$. Neither 4 nor 5 points to 6, so its two incoming
neighbors are its other neighbors and they are adjacent. One has
color 2, since 6 sees all three other colors. It is unique there,
giving a mutual pair $6,u_6$. Here $u_6\ne2$ since $2\to3$, and
$u_4,u_5\ne2$ by the induced bow tie. At least one of $u_4,u_5$
differs from $u_6$, since otherwise $u_6$ has three incoming arcs.
Switch $6,u_6$ and then $3,2$. The latter pair stays mutual since
3 has its full bow tie neighborhood, 2 misses 6 by uniqueness at
2, and 2 misses $u_6$ by color. The corresponding vertex 4 or 5
now misses color 3. This is a local move within three switches,
a contradiction.
\end{proof}

\begin{lemma}\label{lem:square}
In the four-color regular case, any path square on six vertices gives
a near coloring or a descent by four vertices with a direct lift.
\end{lemma}
\begin{proof}
Write the square as $a,b,c,d,e,z$. We first ensure $f(a)\ne f(z)$.
If these colors agree, $b,c,d$ have distinct colors, each different
from that common color, and $f(b)=f(e)$. The neighborhoods of $c,d$
are full within the square. In particular $c\to a$ and $d\to c$.
Vertex $a$ points to one of $b,c$ by the distinct colors and
Lemma~\ref{lem:overlap} applied to the triangle $b,c,d$. It cannot
point to $c$, since $d$ already does and $ad$ would complete a $K_4$.
Thus $a\to b$. Vertex $b$ points to at least one of $c,d$.
Rotate the triangle $a,b,c$ or the cycle $a,b,d,c$, following
outgoing arcs. On the chosen cycle all old colors are distinct,
and each new color had its unique neighbor at the successor.
Thus the rotation preserves propriety and counts and separates
the colors of $a,z$. Try both rotations and accept the first proper one.

Delete $W=\{b,c,d,e\}$ and ensure the edge $az$ is present, obtaining
$H$. Degrees do not increase, and both endpoints have degree at most
three in $H$. The restriction is proper and equal or near, since
$W$ contains a diamond and its four colors have multiplicities
$1,1,1,1$ or $2,1,1,0$ in some order.

For any coloring of $H$ write $\alpha,\beta$ for the distinct colors
of $a,z$ and $\gamma,\delta$ for the two others. Give $b$ a color
from $\{\beta,\gamma\}$ and $e$ one from $\{\alpha,\delta\}$.
Each has at most one further outside neighbor besides its specified
endpoint, so these choices are possible and distinct. The remaining
colors go to $c,d$, which have only $a,z$, respectively, outside
$W$. Their distinct prohibitions admit an assignment of the last two
colors. Thus the direct lists always lift.

Suppose the restriction is equal but $H$ is rigid. Consider all parts of a
basic decomposition of $H$ lying in the original component of the
square. Each such part is one of
$K_4,F_2,F_3,F_4$. A regular $F_2$ has no room for an outside edge
and cannot contain $a,z$ of degree at most three. It could not have
lost any incidence to $W$ either, since the original degree bound
was four. It would have been a separate component originally.
Each of the other parts contains a $K_4$, which must use the newly
added edge $az$ since $G$ was $K_4$-free. Hence at most one such
part exists. In $F_3$ the clique on $0,1,2,3$ uses vertices of
degree four. The two vertices of degree three, $6$ and $7$ in
Table~\ref{tab:templates}, have nonadjacent neighbors $4,5$ and
therefore lie in no $K_4$.
Also $F_4$ is regular. Neither template can have its required
clique through $a,z$. Thus only a single $K_4$ remains and the
original affected component had order eight.

Rigidity of $H$ forces each unaffected component to be rigid, since
its basic parts are connected. The original equal coloring therefore
has equal counts on the affected component as well. That component
is nonrigid, since otherwise their union would be rigid. The
structural equivalence of Section~\ref{sec:test} gives a near coloring
on it. Try its $4^8$ color words, keeping all other components fixed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:imbalance}]
Use the initial test of Section~\ref{sec:test}. At a nonrigid stage
apply Section~\ref{sec:blocks} for $r\ge6$ and the small-palette
procedure otherwise. For four colors look for a path square before
the switches, by extending distinct prefixes in bounded-degree rows.
If found, use Lemma~\ref{lem:square}. If absent, Lemma~\ref{lem:bow}
guarantees the switch search succeeds. For five colors use
Lemmas~\ref{lem:overlap} and~\ref{lem:five}, and for three use
Lemmas~\ref{lem:mutual} and~\ref{lem:threecycle}.

Each descent removes $r$ vertices. With the original $n$ indices,
each of at most $\lfloor n/r\rfloor+1$ stages costs $O(nr)$ for
rows, histograms, a bounded number of rigidity tests and the
indicated searches. The terminal two-cycle calculation, even
rescanning both cycles for every starting pair, costs $O(n^2)$
once. Save removed identifiers, boundary incidences and the lift
type. Keep only a current graph and one trial graph. All restorations
cost $O(nr)$ by Lemma~\ref{lem:dense}. This gives $O(n^2)$ time.
For space, first validate $f$ and use a single row and an array of
$r$ marks to take move (a) if any vertex has degree below $r-1$.
Otherwise $nr\le 2m+n$ already on the input. Store rows and color
histograms in $O(nr)$ words, reusing them from stage to stage.
A lift records $O(r)$ incidences, and the $O(r^2)$ matching
workspace is reusable. Thus $O(n+m)$ words suffice throughout.
\end{proof}

\section[Reductions, edge insertion and low-degree constructions at equality]{Reductions, edge insertion and\\low-degree constructions at equality}\label{sec:reduce}

We construct the colorings of the ordinary components required by
Proposition~\ref{prop:test}. Each reduction removes exactly one
occurrence of every color. When no reduction applies, we build the
graph edge by edge. The main issue is how to repair a near coloring
after a conflict. In this section we give the searches for three and
four colors under the Ore bound and for five colors under the
maximum-degree bound. We use the exchanges of~\cite{WPore,PWclw}
and specify when an exchange actually calls a smaller construction.

\subsection{The reduction chain}

Order original vertices by label, using consecutive local indices
within each component and putting padding vertices last. For order at
most $r$ use distinct labels. Otherwise pad the component to a multiple
of $r$ by a disjoint clique of order less than $r$, as in
Lemma~\ref{lem:padding}. The new graph is admissible. In order, try
the following steps on this graph and on each smaller graph obtained.
\begin{enumerate}
\item At order $r$ use singleton classes, at order $2r$ use
Lemma~\ref{lem:pair}, and at a strict bound use Theorem~\ref{thm:main}.
These are the base cases.
\item Reduce at a vertex of degree $2r-2$ if possible.
Otherwise reduce at an $r$-clique if one exists.
\item If neither applies, stop the chain. In the stated residual cases use edge insertion in Section~\ref{sec:insert}.
\end{enumerate}
Each reduction records a lift and makes only one smaller problem, of
order $r(s-1)$. Restore in reverse order and then discard the padding.
For definiteness choose the first eligible vertex, edge or list in
the scans below. The reduction domain in Theorem~\ref{thm:construction}
uses this procedure, with no search over histories.

\subsection{Pairs and singletons}

\begin{lemma}\label{lem:pair}
On an admissible graph with $r<n\le2r$ one can find an equitable
$r$-coloring in $O(n+m)$ time and words. The matching in the
complement uses $n-r$ augmentations of length at most five.
\end{lemma}
\begin{proof}
We need $n-r$ disjoint pairs in $J=\overline G$. Use the greedy
scan and length-three augmentations of the strict case
\cite[Proposition~P]{WPfast}. We give the details because at
equality the last augmentation may need two matched edges.

Take the first vertex of a list of unprocessed vertices and pair it
with its first available nonneighbor in $G$. Remove the pair or put
the first vertex aside unmatched if the scan fails. Stop on reaching
the target size or exhausting the list. In the latter case the set
$P$ of unmatched vertices is independent in $J$ and will only shrink.

With $j<n-r$ pairs take any $x,y\in P$, $x\ne y$.
Look for a matched edge whose orientation $uv$ permits replacement
by $xu,vy$ in $J$. If none exists, every matched edge receives
at most two incidences from $x,y$ together. Thus
\[
       2(n-r)-2\le d_J(x)+d_J(y)\le2j\le 2(n-r)-2 .
\]
Only one augmentation remains and each pair receives exactly two
incidences. The ends of each matched edge either both see only $x$,
both see only $y$, or one sees both and the other neither.

Suppose $|P|\ge3$. Try $x,z$ and $y,z$ for each other $z\in P$.
If all fail, on each matched edge the contact counts of any such
triple sum to two in each pair of rows. Thus each of the three
vertices sees just one end, necessarily the same end to avoid
augmentation. Let $D$ consist of the unseen ends. An edge $uv$ of
$J[D]$ gives the augmentation $x,u',u,v,v',y$, where primes denote
mates. Otherwise $D\cup P$ is independent in $J$ and has size
$n-j=r+1$, contradicting admissibility.

It remains that $P=\{x,y\}$, so $n=2r$. Partition the matched vertices
into $A,B,C,D$ according as they see only $x$, only $y$, both or
neither. The matching pairs $A$ internally, $B$ internally and $C$
with $D$. An edge $uv$ from $A\cup D$ to $B\cup D$ joins distinct
pairs and gives the same augmentation of length five.
If no such edge exists and $z\in D$, then $d_J(z)\le |C|$.
Applying the nonedge inequality to $xz$ gives
$|A|+2|C|\ge2r-2=|A|+|B|+2|C|$, so $B$ is empty. Likewise $A$ is
empty. Now $D\cup\{x,y\}$ gives a forbidden clique in $G$.
If $D$ is empty so is $C$, and
$A\cup\{x\},B\cup\{y\}$ have odd orders and no edges between them
in $J$. In $G$ they give an exceptional biclique by saturation.

Work with the rows of $G$. Greedy skips cost distinct incidences.
Mark the rows of two unmatched vertices separately and scan the
matched edges in both orientations. Each failed edge costs an
incidence at one of the two vertices, which leave $P$ on success.
For the final triple tests mark $x,y$ once. If a third vertex is
needed, test the first triple directly. After its failure each of
$x,y$ sees just one end per pair in $J$, so a pair failing with
a later $z$ costs an incidence of $G$ at $z$. Each such row pays
at most twice. For the one length-five search mark each candidate
row in turn and scan the opposite set until an edge of $J$ is
found. Each skip costs a row entry or a diagonal position.
Clear marks using the same rows. These charges give the linear bound.
\end{proof}

\subsection{High degrees and cliques}

\begin{lemma}[High degree]\label{lem:fold}
An admissible graph has maximum degree at most $2r-2$. A vertex of
degree $2r-2$ permits a reduction by $r$ vertices preserving
admissibility, with a lift of every equal coloring.
\end{lemma}
\begin{proof}
Degree $2r-1$ forces a star with all neighbors of degree one, and
higher degree is impossible. At $d(x)=2r-2$ all neighbors have degree
at most two. If two are adjacent, delete $x$ and $r-1$ neighbors
including the first such pair and then the least remaining indices. Give $x$ a color absent among its $r-1$ remaining
neighbors. In the remaining $r-1$ colors each deleted neighbor
excludes at most one, and the adjacent pair excludes none. Hall's
condition follows. The simultaneous lists satisfy Lemma~\ref{lem:dense} with $x$ first.

Otherwise pair the independent neighborhood in vertex order. Delete
$x$, identify each pair at its lesser index and suppress parallel edges. There are
$r-1$ representatives, each of degree at most two, independent of
one another. Other degrees do not increase. Edge sums at representatives
are at most $2+(2r-2)$ and all other sums retain the bound.
A forbidden graph of minimum degree at least three cannot use a
representative, and the maximum degree excludes the forbidden star.
All remaining odd-shore exceptions have minimum degree at least three.
A copy avoiding the representatives would have existed before.

In the lift retain the assigned color of each representative on one
member of its pair. Make one list for an extra occurrence on the other
member of each pair, and one for $x$. The center avoids the at most
$r-1$ assigned colors. A pair excludes a color only if both members
have an external neighbor of that color. Thus each pair excludes at
most one color and cannot exclude its assigned color. Any proper
subfamily containing a pair has union of size at least $r-1$.
The center list is nonempty. If all pairs exclude the same color,
that color is absent from the assigned colors and available at $x$.
Otherwise the pair lists alone cover all colors. Hall's condition
holds. Orient each pair to realize its extra occurrence on a member
where it is allowed. The assigned color is safe on either member,
and the color chosen for $x$ differs from every extra and assigned
color. This adds one occurrence of each color.
\end{proof}

\begin{lemma}[Clique and ports]\label{lem:ports}
An $r$-clique $Q$ can be found if present by testing neighborhoods
with at most two omissions. It permits a reduction by $r$ vertices
preserving admissibility, with a direct lift.
\end{lemma}
\begin{proof}
Each vertex of $Q$ has degree at least $r-1$, so each has degree at
most $r+1$. Try roots in order in this degree range. With zero or
one omission use the neighborhood test of Section~\ref{sec:test}.
For two omissions branch on deleting either end of the first missing
pair, then solve a one-omission problem on the rest. Each valid pair
of omissions hits the first missing pair, so the two branches suffice.
For a complete row fill any spare omissions with the least indices.
Take the least sorted feasible omission tuple lexicographically.
Sorting the short row and the at most three pair scans cost $O(r^2)$
per root.

If some member has two neighbors outside $Q$, every other
member has none by the Ore bound. After deleting $Q$ one can color
that member first and assign the other colors freely. If some member
has no outside neighbor and all have at most one, the lists have
size at least $r-1$ with one full list. Deletion alone again suffices.

Otherwise each member has one outside neighbor, its \emph{port}.
Ports have degree at most $r$. There are at least two distinct ports
since $K_{r+1}$ is excluded. In $H=G-Q$ take the two least distinct ports
$x,y$ and require $xy$, retaining an existing edge. Neither endpoint exceeds its old degree or $r$,
so even the new edge respects the bound.

Suppose adding $xy$ creates an exception. It must contain $xy$.
Both ends then have degree $r$ and each has lost exactly one
incidence to $Q$. If these were the only two ports, they would account
for just two of the $r\ge3$ incidences leaving $Q$.
No other port can lie in that exceptional component
because it lost degree and every incident old edge there would have
to be saturated. Thus the next distinct port $z$ lies outside the component.
Start again from $H$ and add $xz$ instead. This is a bridge.
No exceptional clique or biclique with both shores of size at least
two has a bridge, and a star is excluded by the maximum degree
bound of Lemma~\ref{lem:fold}. Thus at most two trials are needed.

The chosen edge forces two different port colors. Each list on $Q$
has size $r-1$ and there is no common excluded color, so a direct
lift exists.
\end{proof}

At padded order $N$, keep inactive rows empty. Each of at most $N/r$
passes costs $O(Nr^2)$ for degrees, roots, updating rows and the
component tests for the port trials. During identification, duplicates
can be suppressed at the representative of degree at most two. A
record of $O(r)$ entries suffices for the inverse step, including
both sets of external contacts for each folded pair. With the possibly
short list first, Lemma~\ref{lem:dense} gives $O(r^2)$ per lift.
For the pair base case compress active indices once.
Pairing or one strict leaf fits $O(rN^2)$ time. The entire chain
therefore takes $O(rN^2)$ time and $O(N^2)$ words.

\subsection{Inserting an edge and moving a hole}\label{sec:insert}

At a residual instance $K_r$ is absent. For $r=3,4$ the reductions
exclude degree $2r-2$, giving maximum degree at most three and five,
respectively. For $r=5$ an initial maximum degree of five persists
since only clique reductions can occur. These bounds and clique
exclusion pass to edge prefixes.
Start with an equal partition of the edgeless residual graph, taking
consecutive sets of $s$ vertices. Insert its edges in lexicographic
order. After each completed insertion maintain a proper equal coloring.
All prefixes are admissible by Lemma~\ref{lem:saturation}.
We use the vacancy exchanges of~\cite{WPore,PWclw}. Two different
defects arise. A \emph{hole} is a temporarily uncolored vertex.
After it is filled, a \emph{vacancy} is a missing occurrence in a
short class of a proper coloring.

\begin{lemma}\label{lem:circuit}
In an $r$-regular connected component other than $K_{r+1}$, with $r\ge3$,
one can find in polynomial time an even simple cycle with a designated
vertex incident with no chord of the cycle.
\end{lemma}
\begin{proof}
Minimize $|J|$ over vertices $v$
of the component and components $J$ left on its deletion. Put
$B=G[J\cup\{v\}]$. Every vertex of $J$ retains its $r$ neighbors.
The graph $B$ has no cut vertex. Deleting $v$ leaves $J$ connected,
and for any other cut vertex a branch away from $v$ would be a
smaller choice of $J$ in the original component. In particular $B$
has minimum degree at least two.

If a triangle exists, start with an edge in one and greedily extend
it to a maximal clique $C$ in $B$. It has at least three vertices and
cannot be all of $B$, since then the degrees in $J$ give $K_{r+1}$.
If an outside vertex $u$ sees two members $x,y$ of $C$, it misses
a third $z$ by maximality. Use $u,x,z,y,u$ with $u$ designated.

If there is no triangle, take a shortest cycle $C$ in $B$. It can be
found by deleting a vertex and finding shortest paths between pairs
of its neighbors, minimizing over the choices.
The cycle is induced. If even, it suffices. If odd, it cannot span
$B$ since vertices of $J$ have degree at least three. For a shortest
cycle of odd length $g\ge5$, two contacts of an outside vertex would
give a cycle of length at most $\lfloor g/2\rfloor+2<g$ along the
shorter arc. Thus each exterior vertex has at most one contact.

In either remaining case every outside vertex has at most one contact
in the base $C$. Each component outside $C$ attaches to at least two
base vertices since $B$ has no cut vertex. Choose a shortest path with
distinct ends in $C$ and nonempty interior outside it, by searching
between outside vertices with different contacts. The interior has
no chord. No interior vertex other than the first and last can meet
$C$, since at least one of the two subpaths to a different contact
would be shorter. Close by a base edge or a two-edge route in the
clique, or by one of the two arcs on the odd cycle, choosing even
total length. The first interior vertex has no incident chord.
\end{proof}

\begin{lemma}[One additional occurrence]\label{lem:hole}
Suppose $r\ge3$, $\Theta(G)\le2r$ and $G$ contains no $K_{r+1}$.
Given any proper $r$-coloring of $G-v$, one can color $G$ so that
one count increases by one and all others stay fixed. In particular,
a conflicting insertion into an equal coloring can be made proper
with equal or near sizes.
\end{lemma}
\begin{proof}
At the hole $v$, use a missing color if possible. If $d(v)>r$,
some color occurs just once in its neighborhood since $d(v)\le2r-1$.
Copy that color into the hole and uncolor its unique neighbor of
that color. This neighbor has degree below $r$ and can be colored
immediately. Copying preserves the incomplete color counts.

We may therefore start with a hole of degree at most $r$.
At any such hole either a color is free or the $r$ neighbors have
distinct colors. In the latter case we can move the hole to any one
of them by copying as above.

If the component contains a vertex of degree below $r$, follow a
shortest path to such a vertex, testing for a free color at every
step. The hole cannot reach a vertex of degree above $r$. By the
Ore bound its predecessor would have degree below $r$, so the walk
would already have ended. If no vertex has degree below $r$, the
same bound makes the component $r$-regular.
Route the hole to the designated vertex of Lemma~\ref{lem:circuit}
and traverse the cycle repeatedly in one direction.

For a cycle of length $\ell$, one circuit rotates the word of colors
on the other $\ell-1$ positions by one place. Outside neighbors at
the designated vertex do not change during the circuits. If the hole
were blocked at each return, the first and last letters would always
be the same unordered pair of distinct colors. Over $\ell-1$ rotations
this requires every consecutive cyclic pair of letters to consist of
these two colors. Alternation on an odd number of positions is
impossible. A free color is therefore found. Only this final placement changes
the incomplete counts. For a conflicting edge uncolor one endpoint
and apply the assertion in the graph including that edge.
\end{proof}

For $\Delta\le r$ this is the extension theorem of Kostochka
and Nakprasit~\cite[Theorem~2]{KN}. The initial move at degree
above $r$ allows us to prescribe the missing vertex also under
the Ore bound. We will use this freedom in Section~\ref{sec:tail}.

\begin{lemma}\label{lem:support}
At the three stated residual palettes, all insertions before the
near-coloring repairs together take $O(N^2)$ time and words.
\end{lemma}
\begin{proof}
There are at most $5N/2$ edges. Component search and ordinary routing
cost $O(N)$ per insertion. In a regular component of order $h$, finding
the smallest branch after one deletion, finding a shortest cycle and
finding a shortest exterior path take $O(h)$ breadth-first searches
at bounded degree. For the last task search outside the base from
each exterior contact for a vertex with a different contact. Allow
$O(N)$ per search even for scratch initialization, and $O(h^2)$
for repeated traversals. Every edge of this regular component is
saturated, so no later edge can meet any of its vertices. Thus
$\sum h\le N$ over these calls and $\sum (Nh+h^2)\le2N^2$.
The walk can be generated as it is used.
\end{proof}

\subsection{Access and two-color operations}\label{sec:edits}

Write $S$ and $L$ for the short and long classes of a near coloring.
Draw an arc $U\to V$ between distinct classes if
some vertex of $U$ has no neighbor in $V$. Record one such witness.
A reverse breadth-first search from $S$ finds all \emph{accessible}
classes, those reaching $S$, including $S$. Write $a$ for their number.
If $L$ is accessible, move one witness along each arc of a simple
path from $L$ to $S$. In forward order each destination still has its
original membership on arrival, and the next witness is an original
member. This restores equality. The same operation starting at a full
accessible class shifts the vacancy there. One can also
move the original witnesses in reverse order, with
each receiving class a subset of its old self. In either ordering
the moved witnesses give reverse arcs, since the new entrant in
each old class missed that entire class.

Suppose $L$ does not reach $S$. Every vertex in an inaccessible
class meets every accessible class. Write $b=r-a$ and let $D$ consist
of the vertices of the $b$ inaccessible classes. We call them
\emph{payers} because we shall distribute one unit from each of them
to its contacts in one accessible class. The graph on them, also
denoted by $D$, satisfies
\begin{equation}\label{eq:payers}
 |D|=bs+1,\qquad \Theta(D)\le2b,\qquad
 \Delta(D)\le b\quad\text{if }\Delta(G)\le r .
\end{equation}
Indeed each payer has at least $a$ external neighbors. Write $N_U(v)=N(v)\cap U$ and say that $v$ meets $U$ if
$N_U(v)\ne\varnothing$, and misses it otherwise. A payer is
\emph{solo at $c$} in a target class if $c$ is its sole neighbor
there. We write $D-v$ and $D+v$ for deletion and adjunction of a
vertex, using the induced edges of the current graph. To \emph{export} a member of a full target, move it to a
class it misses and pass the vacancy along a route from there to
$S$ avoiding the target, using original witnesses. We may first
shift the vacancy and then move the exported vertex.

A successful repair gives equality or a proper near coloring in
which all old accessible names still reach the short class and at
least one more does. In the latter case recompute access and continue.
A payer class with a vertex missing a retained accessible class
already gives this increase. Only this strict increase starts a new
case. Internal changes of the short class will preserve the required
routes directly.

\paragraph{Orienting components.}
Determine both shores in each bipartite component by breadth-first
search, allowing an empty shore at an isolate. When all absolute
differences are at most two, process differences $2,1,0$ in this
order, putting the larger shore on the smaller total. The twos leave
difference zero or two, the minimum possible for their parity of
count. The ones then attain the minimum possible absolute difference,
since each changes it by one until zero and subsequent pairs cancel.
This decides and constructs balance in linear time. It covers paths,
even cycles, three-leaf stars and a path or even cycle with one added
leaf. In general one may store the attainable first-class sizes after
each component, starting with zero and adding either shore size,
with a predecessor for each entry. This gives an exact quadratic
table when needed in Section~\ref{sec:fixed}.

We use the two-solo argument of~\cite[Lemma~2.2]{PWfive}.
The following form isolates the degree condition needed when a third
neighbor remains after the deletion.

\begin{lemma}[Two or three solos]\label{lem:solos}
Suppose $G[D]$ is bipartite of maximum degree two, $|D|=2q+1$,
and $c\notin D$ has at most three neighbors there. Suppose two or
three of its neighbors are designated solos, pairwise nonadjacent.
If there are just two, assume any third neighbor has degree at most
one in $G[D]$. Some two solos $v,w$ make
$(D\setminus\{v,w\})\cup\{c\}$ equally two-colorable.
\end{lemma}
\begin{proof}
For two solos, adding $c$ after the deletion appends a leaf at most
to a path end, or gives an isolate. The resulting paths and even
cycles balance.

For three solos delete all three temporarily. The remaining graph
has even order. We seek a balanced orientation in which all remaining
neighbors of some deleted vertex $u$ are on one side. We can then
put $u$ on the opposite side and $c$ on the first side. With at most
one remaining neighbor, or with two in the same component, the desired
property is automatic by the original bipartition. With two in
different components, each contact is a path end, and an even-order
path can be reversed freely. On odd-order paths the ends belong to
the larger shores. When there are at least four odd paths we can
orient the two specified larger shores alike and still balance.
Failure for all three choices therefore requires exactly two odd
paths, each receiving three incidences from the deleted vertices.
A path has room for only two such incidences, including a singleton
with two free incidences. This is impossible.
\end{proof}
Try all at most three pairs by the linear routine. The third contact
left in place can give one additional leaf.

\begin{lemma}[Paths from a long end]\label{lem:largepath}
Let $T$ be a full class with at least one exportable member.
Every $L$ vertex meets $T$. Follow the bipartite graph on $T,L$
from each degree-one $L$ vertex, stopping at an exportable vertex
or an end. Call exportable members movable in this test. Suppose
no branch occurs before such a stop. Then
in linear time at bounded degree we find equality or certify that
each started component is a balanced path with its other end in
$T$ and no exportable member.
\end{lemma}
\begin{proof}
Start at such an $L$ end. Until a movable vertex is reached there
is no branch and no return, since traversed internal vertices already
use both incidences. On reaching a movable vertex, export it. The
segment strictly before it is now a component with one more vertex
of $L$ than of $T$. Switching the two colors there balances the
remainder. If the walk stops at a second $L$ end without reaching
a movable vertex, export a movable member elsewhere and switch the
whole path. The only remaining possibility is the stated one.
Mark traversed vertices. Failed paths are disjoint components and
there is at most one successful traversal. This gives the time bound.
\end{proof}

When every payer hits a full class $T$ once or twice, a failed test
leaves a component with more vertices in $L$ than in $T$. All its
$L$ vertices have two contacts. Consequently the double-contact
vertices cannot be matched to distinct neighbors in $T$. We will
use this obstruction in both directions.

\subsection{Three colors under the Ore bound}\label{sec:three}

\begin{proposition}\label{prop:three}
On an admissible triangle-free graph of maximum degree three,
every near three-coloring can be repaired in linear time.
\end{proposition}
\begin{proof}
Write $X$ for the full class and suppose the move path fails.

\paragraph{Only the short class is accessible.}
Every vertex of $D=X\cup L$ meets $S$, so $G[D]$ is bipartite of
maximum degree two. Divide one unit from each vertex of $D$ equally
among its neighbors in $S$. Some $c\in S$ receives more than two
units since $2s+1>2(s-1)$. It has at least two solos, since otherwise
it receives at most $1+1/2+1/2$. They are independent by absence of
triangles. Any nonsolo neighbor meets $S$ twice and has degree at most
one in $G[D]$. Lemma~\ref{lem:solos} supplies two solos to put in
$S\setminus\{c\}$ and balances the modified payer side.

\paragraph{The full class is accessible.}
Now $X$ has a vertex missing $S$, and each vertex of $L$ sees both
other classes. We use the following argument for any current full
class $T$ pointing to the short class. First test for a direct move
from $L$ to the short class or via $T$. Then apply
Lemma~\ref{lem:largepath} with the members missing the short class
as exports. No branch precedes a stop, since every $L$ vertex and
every immovable $T$ vertex sees the short class.

Some component on $T\cup L$ has more vertices of $L$ than of $T$.
Every long-class vertex there has degree two within it, by the path
conclusion. Suppress these vertices to edges of a loopless multigraph
on the full vertices. Use a queue to prune vertices of degree at most
one. The excess of edges over vertices stays positive. The remaining
multigraph $M$ has minimum degree two, maximum degree three and at
least two degree-three vertices, by summing degrees. Each of these
sees only $L$ in the original graph.

First apply this argument with $T=X$. On failure fix two
degree-three vertices $x,x'$ of $M$. Move $x$ to $S$. The new full
class $S\cup\{x\}$ points back to the new short class $X\setminus\{x\}$
via $x$. Repeat the tests. On failure, the same
excess argument supplies at least two members of $S\cup\{x\}$ with
three neighbors in $L$. Choose one $z\ne x$, so $z\in S$ originally.

Return to the original coloring and interchange $z$ and $u$ for
$u=x,x'$ in turn. This is proper since each sees only $L$. The new
full class points to the short one by $z$. Repeat the tests.
Assume both trials fail.

Consider the subdivision of the original $M$ by its long-class vertices.
If $z$ misses a subdividing neighbor of $u$, that neighbor becomes
an $L$ end after the interchange. In the subdivision minus $u$, keeping
all subdividing vertices, every surviving old full vertex still has
degree at least two. The balanced path required by
Lemma~\ref{lem:largepath} cannot end at any such vertex or leave
through it without branching. Each subdividing vertex had both full
neighbors in the subdivision, so the only possible new exit there
is to $z$, which has degree three. This too is impossible.
Thus $z$ sees all three subdividing neighbors of each of $x,x'$.
The three vertices have the same three neighbors, a saturated
$K_{3,3}$, contrary to admissibility.
There are at most four passes, each using only linear scans, path
tests and pruning.
\end{proof}

Together with the reductions, insertion and the transfer construction
of Sections~\ref{sec:test}--\ref{sec:compensate}, this already gives
the quadratic three-color algorithm. We can therefore invoke it on
smaller instances without any assumption about larger palettes.

\subsection{What a single rebalancing can require}\label{sec:limitexample}

\begin{proposition}\label{prop:example}
There is a connected $K_4$-free graph on twelve vertices with
$\Delta=4$ and $\Theta=8$ that admits an equal four-coloring
and a near four-coloring with the following property. Neither
full class of the near coloring occurs in any equal four-coloring.
\end{proposition}
\begin{proof}
Take the classes
\[
 S=\{0,1\},\quad L=\{2,3,4,5\},\quad
 X=\{6,7,8\},\quad Y=\{9,10,11\}.
\]
Join $\{2,3,4\}$ completely to $\{0,7,9,10\}$, add the edge $07$,
put triangles on $\{1,5,8\}$ and $\{1,5,11\}$, and add the edges
$\{6,9\},\{6,11\}$. These are all the edges. Vertex 6 connects the
two pieces. The first piece has only one edge within its larger
shore, the two triangles share an edge and lack $8\,11$, and 6 has
degree two. Thus there is no $K_4$. The displayed classes are
independent and inspection gives maximum degree four, attained at
both ends of $07$.

In $S\cup L\cup X$ the edge $07$ forces $2,3,4$ to receive the same
one of three colors. The triangle on $1,5,8$ needs that color again.
In $S\cup L\cup Y$ the triangle on $1,5,11$ needs all three colors,
leaving a $K_{3,3}$ to be split into three independent pairs.
Neither triple balances. After moving $6$ to $S$, however, one can
use
\[
       \{0,1,6\},\quad\{2,3,4\},\quad\{7,8,11\},\quad\{5,9,10\}.
\]
\end{proof}

The obstruction concerns the final equal coloring. An intermediate
near coloring need only increase access. The next repairs allow the
vacancy to move and postpone coloring the payer side until a trial
succeeds.

\subsection{Cleaning the payer graph before coloring it}\label{sec:clean}

We need the triples
\[
             (r,a,b)=(4,1,3),\ (4,2,2),\ (5,2,3).
\]
In every five-color case below $\Delta\le5$. At four colors call
a vertex of total degree five \emph{large}. Take $X=S$ when $a=1$.
Otherwise $X$ is the full accessible class. Mark its members missing
$S$, at least one of which exists. With $a=1$ there are no marks.
Retain the independent accessible classes, the set $D$ of order
$bs+1$, and its contacts with every accessible class. The classes
within $D$ can be discarded. Our search needs to know that certain
deletions allow balance. Computing those colorings at every trial
would multiply the running time.

\paragraph{Which departures are allowed.}
Call $v\in D$ deletable if $D-v$ admits an equal $b$-coloring.
For $b=2$ a vertex of internal degree three forces a component
$K_{1,3}$ by \eqref{eq:payers}. All other components are paths or
cycles. At $b=3$ a star $K_{1,5}$ is impossible, since a payer at
four colors already meets $S$, and at five colors has internal degree
at most three. Use the following names within this search.
\[
\begin{array}{c|cc}
 b & \text{bad component} & \text{hard component}\\ \hline
 2 & K_{1,3} & \text{odd cycle}\\
 3 & K_{3,3} & K_4
\end{array}
\]
Each of these components saturates every internal edge in
\eqref{eq:payers}. Thus every vertex in it has just one contact in
each accessible class. There is initially no hard component by
propriety. A hard clique can occur only at five colors, since the
four-color residual graph is $K_4$-free.

\begin{lemma}\label{lem:depart}
With neither kind of component every vertex is deletable. With bad
but no hard components every vertex of a bad component is deletable.
If a deletable vertex is removed and inserting $p$ creates a hard
component, every vertex of that component is deletable.
\end{lemma}
\begin{proof}
The first assertion follows by orienting paths and even cycles or
by the three-color algorithm and saturation. For the second, the
graph outside the chosen bad component has order $b(s-2)+1$. At
three colors it admits an equitable coloring by the three-color
result and Proposition~\ref{prop:test}, since there is no clique
obstruction and its order is nondivisible. At two colors orient
stars in opposite pairs. An unpaired star can be offset by an odd
path, which exists since the order is odd. Orient the remaining
paths to leave difference one. In either case give the largest
class one vertex from the odd shore left after the deletion and
give all other classes same-shore pairs. Finally any hard component
must contain $p$, since its deletion leaves a balanced proper
coloring. A cycle or clique is vertex transitive and has no outside
edges in $D$, so any deletion there works as well.
\end{proof}

\paragraph{A trial at a solo.}
Take a deletable $v$ solo at $c$ in $X$. If $c$ is marked, export
it to $S$, replace it by $v$ and balance $D-v$. Otherwise look for a
second solo $w$ at $c$ nonadjacent to $v$. If found, put $v$ in
place of $c$ and balance $D-v$. Only these two exits request a coloring. For the second, the
following cases show why the choice can be made before $D-v$ is
colored.
\begin{enumerate}
\item If $c$ misses a balanced class, place it there. This gives a
near coloring. The class of $w$ reaches $X$, since $w$ misses the
new target. The old marks are intact.
\item Otherwise some balanced class has a unique neighbor $u$ of
$c$. Indeed $c$ had at most $2b$ payer contacts before losing $v$,
using its contact in $S$ when full. Choose $u=w$ if possible.
Replace $u$ by $c$. If $u$ misses the new target, put it there,
exporting a mark first if the target is full. This gives equality.
\item In the remaining case $u\ne w$. The class containing $w$
had a repeated contact, so counting $v$, the $a-1$ other accessible
contacts and the balanced classes gives $d(c)\ge a-1+b+2=r+1$.
Hence $r=4$, $c$ is large and $d(u)\le3$. The vertex $u$ sees
the new target and the other accessible classes, so it misses a
payer class. Insert it there. The extra move of $w$ still exists.
\end{enumerate}
When neither exit test applies, simply interchange $v,c$ between
$D,X$. Every payer losing its only contact in $X$ sees $v$ instead.
The inserted $c$ meets $v$ and every other accessible class. A
surviving member of $X$ keeps its payer degree because $X$ was
independent and $v$ was solo. No mark is removed.

\begin{lemma}[One search from a bad component]\label{lem:epoch}
Starting with a bad component and no hard component, in $O(N)$
work apart from a single possible construction at an exit, we can
finish the case or obtain new sets with no hard component and
strictly smaller integer
\begin{equation}\label{eq:clean}
          2(N-\#\{\text{large payers}\})+\#\{\text{bad components}\}.
\end{equation}
At five colors no payer is classified as large.
\end{lemma}
\begin{proof}
Call one such search an epoch. Label the components of $D$ at its
start, calling them original pieces for this proof. Use depth-first
search with rollback of exchanges on a failed branch. At the root
try the three vertices of the larger shore of the chosen bad component
(either shore in a tie). After each trial that does not finish the
case, let $p$ be the vertex inserted into $D$.
\begin{enumerate}
\item Keep the branch and end the epoch if $p$ is large, or if its
component is neither bad nor hard.
\item For a hard component propose all its neighbors of $p$ as next
departures. For a bad component propose the two other vertices of
the shore of $p$. Expand these choices only on first reaching the
corresponding original piece, marking the root piece reached at the
start. Otherwise backtrack.
\end{enumerate}
Departures are nonlarge. At two colors they are star leaves or
odd-cycle vertices of total degree three or four, and at three
colors their total degree is $r$. A large insertion cannot be on a
hard component. A nonlarge star insertion is a leaf. Every proposed
departure is solo and is legal by Lemma~\ref{lem:depart}. Other
obstructions are intact old bad components.

We justify the use of original piece labels. Along a branch of fresh
expansions each insertion is a fresh original member of $X$, and
each obstruction with its insertion removed is a connected untouched
original piece. To prove this inductively, first note that a saturated
component meeting a previously damaged piece must contain its whole
connected remnant. In a damaged hard component the previous insertion
has lost one edge from its required internal degree $d(p)-a$. No
later insertion from the independent original $X$ can restore that
edge. A damaged biclique at three colors has five vertices, too many
for a hard clique. In a damaged star the center requires internal
degree three for saturation, ruling out a hard cycle. Thus meeting a
damaged biclique can only restore it by joining its deficient opposite
shore. This is a repeated arrival and the branch stops. An intact
bad component has no capacity for a new edge.

Otherwise the new obstruction minus the insertion is connected and
contains only untouched original payers. No earlier departure could
have met it, since that departure was in a different saturated
component at its removal. Thus it was a whole original piece.
The next proposed departures have their unique current $X$ contact
among unused original members, by the same observation. This proves
the induction, starting with the original root.

To count arrivals, a nonroot piece is a triangle, an even-order
path, $K_{3,2}$ or $K_{1,2}$. The insertion must see, respectively,
the triangle, both path ends, the three-vertex shore or the
one-vertex shore. Each required vertex had exactly two original
target contacts, the insertion and its surviving contact. Hence
there are at most two possible insertions for that piece, including
restorations. At the root a vertex of the opposite shore had only
one contact, allowing at most one return. The insertion and the
destination determine the incoming departure. Indeed, the insertion's
original payer neighbors are precisely the required contacts and
that departure. Earlier departures missed it by their solo property
while it was still in $X$, and earlier insertions were independent
of it. A restoration uses the same opposite shore. Each departure
is proposed only at its own piece and tried there once. With $j$
expanded pieces, exhausting the search would thus require at least
$3+2(j-1)$ trials but allow at most $1+2(j-1)$ obstructed arrivals.

On a kept branch the root and each subsequent fresh obstruction
have been damaged and none restored, except possibly at the last
large insertion. Such an insertion increases the large count by one
and creates at most one bad component. Otherwise the bad count drops
by at least one. This proves strict progress in \eqref{eq:clean}.

For the linear implementation compute original component indices
and pair the ends of each even-order path once. Bicliques and hard
cliques are detected by bounded row scans at $p$. A new odd cycle
requires precisely two contacts paired in the path table, by the
remnant argument. A used path has already lost one end, so the test
has no false positive. New insertions have no entry in the table.
A stack stores a constant number of candidates and one undo record
per expansion or trial. All trials use constant local work until a
coloring is requested at an exit.
\end{proof}

\paragraph{Only the short class accessible.}
At four colors run epochs until there is no bad component. Scan all
solos, taking a coloring exit whenever possible and otherwise making
an exchange only at a large recipient. In that event the departure
is nonlarge by the Ore bound, and \eqref{eq:clean} decreases again.
If the scan failed, splitting a unit from each payer among its
neighbors in $S$ would give some recipient more than three. A large
one without solos receives at most $5/2$, and a nonlarge one would
need three solos. They cannot form a triangle since $K_4$ is absent.
Thus this case terminates, with at most one three-color construction.

At five colors and $a=1$, $D$ has maximum degree four and no $K_5$.
An odd-shore biclique at palette four requires degree at least five.
Thus any deletion balances by the four-color result proved below,
whose proof uses only the three-color case. A recipient of more than
four units needs at least four solos. They have a nonadjacent pair
by $K_5$ exclusion. The same exit rule with $b=4$ applies, using
one four-color construction. In particular, if all four classes are
met after deleting $v$, they are met just once each.

\subsection{Two payer classes}\label{sec:twopay}

Consider $r=4,a=2$ after cleaning, or $r=5,a=3$. The payer graph
is bipartite of maximum degree two. In the former case, a degree
three would force a bad star. In the latter, let $X,Y$ be the full
accessible classes. Make both point directly to $S$. If only $X$
does, move a witness $z$ from $X$ into $S$. The enlarged class
points back via $z$, and $Y$ pointed to $X$ and hence to $X-z$.
If any payer now misses an accessible class, insert it there after
exporting a direct witness when necessary, and balance the remaining
payers. Otherwise keep the new names, writing $S$ for the current
short class.

\subsubsection{A count at a full target}

Choose a full target $X$. Call its members centers and mark those
missing another accessible class. All marks are exportable, directly
or via the other full class. Keep the other accessible classes fixed.
Begin with $q=s$, centers $C=X$ and $|D|=2q+1$. Use edges within
$D$ and from $C$ to $D$ for the local problem. Keep the external
incidences for testing exports. At each step use the following rules.
\begin{enumerate}
\item If a payer misses $C$, export a mark and insert the payer.
For a solo at a mark, export that mark and replace it by the solo.
Balance the remaining payers.
\item At four colors a solo at an unmarked large center gives the
large-center operation below.
\item At any other unmarked center $c$ of payer degree three with
at least two solos, use Lemma~\ref{lem:solos} if the solos are
independent. Place the two chosen ones in the target in place of
$c$ and an exported mark, with $c$ going to the modified payer
side. If two solos are adjacent use the triangle reduction below.
\end{enumerate}
All assignments here are completed by reversing previous reductions.

An unmarked center meets every other accessible class, so its payer
degree is at most three, except for a large one at four colors,
where the bound is four. At five colors a payer has at most three
local incidences since it sees both other classes. At four colors a
payer adjacent to a center in rule~3 also has at most three, since
that center has total degree at least four and the payer meets $S$.
These bounds on original incidences persist under the reductions.
In particular a third nonsolo in rule~3 has internal degree at most
one, as required by Lemma~\ref{lem:solos}.

\paragraph{Triangle reduction.}
We adapt the deletion and lift of~\cite[Lemma~2.1]{PWfive}, keeping
the constraint on the two payer ports even when the center has no port.
Delete $c$ and two adjacent solos at $c$, and decrease $q$ by one.
Each of the three vertices has at most one further local neighbor,
its port, necessarily in $D$. When both payer ports exist require
an edge between them. They are
distinct and in opposite shores by the old three-edge walk. Thus
bipartiteness persists. Each new incidence replaces a lost one,
preserving internal degree at most two and the local bounds.
The deleted payers saw no surviving center, so every such center
retains its old payer degree and mark status. In reverse order use
each of the three local colors once. A missing port or different
colors on the payer ports give full list union, so
Lemma~\ref{lem:dense} applies. Reverse order respects even constraints
introduced by earlier reductions, and the other accessible colors
give no prohibition. Each lift preserves the deviations.

\paragraph{Large center at four colors.}
Replace $c$ by its solo $v$ in the target and balance $D-v$. Put
$c$ into a free payer class if possible. Otherwise at most three
remaining contacts give a class with a unique neighbor $y$. Replace
$y$ by $c$. The unchanged edge $yc$ implies $d(y)\le3$ in the
original graph. Allowing for its other accessible contact leaves at
most two local incidences including $c$. Thus $y$ can enter a payer
class or the target. In the latter event export a mark and finish.
Otherwise the target is full and the other class short. Lift and
check whether any payer now misses an accessible class. Original
marks persist, so such a payer increases access. In the absence of
one, return to cleaning with these sets.

This last restart decreases \eqref{eq:clean}. The new large payer is
$c$. Only nonlarge payers left, since $v$ saw $c$ and every deleted
triangle payer saw a center of degree four. There is at most one new
star. Indeed its center must have total degree five. To complete a
star at an old center one needs a new leaf, since a star already
present would have been saturated. Each restored triangle contributes
two adjacent nonlarge payers, which cannot belong to a star, and
$c$ cannot be a leaf. Thus only $c$ can be a new star center.

\paragraph{Failure of the count.}
Suppose no rule applies. Divide each remaining payer's unit equally
among its center contacts. A mark has no solo and receives at most
half its payer degree. An unmarked large center at four colors has
no solo and receives at most two. All other unmarked centers receive
at most two by rule~3. Consequently
\[
   2q+1\le 2q+\tfrac12|\{z\in C:z\text{ marked},\ d_D(z)=5\}|.
\]
At least two original target members had all five neighbors among
the original payers. Call such members \emph{free}. They miss all
accessible vertices. Moreover no original payer was solo at a mark,
since marks survive and a payer meeting a mark cannot have been a
removed solo at another center.

Return to the sets before the count. At five colors run it also
on $Y$. At both palettes then move one free member of $X$ to $S$
and test the enlarged class. Every payer still meets the shortened
class by absence of solos at that member. At five colors $Y$ has
a free witness pointing to the new short class. These are separate
trials, using any completion or progress as soon as found. If all
fail, each original full class contains at least two free members
and the original short class at least one.

\subsubsection{Reserves and a final count}

Let $W$ contain all free vertices of the accessible classes. Delete
them from these classes to leave cores $C_i$ with demands $p_i$.
They satisfy
\begin{equation}\label{eq:pool}
        p_i=s-|C_i|\ge2,\qquad |W|=\sum_i p_i-1 .
\end{equation}
The pool $W$ is independent and misses all cores. For a payer $u$
missing $C_i$, put it there with $p_i-1$ nonneighbors from $W$ if
possible, distribute the rest and balance $D-u$. On failure,
\[
            d_W(u)\ge 1+\sum_{j\ne i}p_j\ge 2a-1.
\]
At four colors a neighbor of $W$ has degree at most three. At five
colors the bound is five. Both are $2a-1$, so $u$ misses every
core and is isolated in $D$. Applying the same test to each core
forces all demands to be two and $N(u)=W$. Write $I$ for these
payers. The conclusions on the demands are needed only for
$I\ne\varnothing$. Every other payer meets every core.

Run the triangle count on the original $X$ core with demand $p$.
Now $|C|=q-p$ and $|D|=2q+1$. Ignore $I$ in the contact tests.
An edge from a payer to a reserve forbids their using the same
color. Count these prohibitions as local incidences. At four colors
mark centers missing the other core. At five colors mark centers
with more than three payer neighbors. Such a center misses another
core by degree. A mark can be transferred to a missed core, which
has room, and is compatible with every reserve. Every center has
at most four payer contacts, since all free vertices were removed.
The preceding rules still apply with the fill instructions below.
At four colors an unmarked center sees the other core. At five
colors it needs only the bound of three on its payer degree. Every
transferred mark goes to a different core, so the three local
labels used at restoration are still available subject to their
port constraints.

At four colors a deleted triangle payer cannot see $W$, since it
already has two core contacts and a triangle partner, and a neighbor
of $W$ has degree at most three. At five colors a port may
be in $W$. Splice two payer ports in $D$ as before. If all three
ports exist and a payer port is in $W$, require its reserve to differ
in color from the center's payer port by imposing a prohibition
between them. Each new incidence replaces a lost one. No internal
payer edge is added in this latter case and no surviving prohibition
is lost. In the lift either the reserve has a color outside the local
palette or the two ports differ, so the lists still have full union.
No operation changes $I$.

Here are the required fills. A payer outside $I$ meeting $W$ has at
most $a$ local incidences including prohibitions, since it meets the
other $a-1$ cores and has degree at most $2a-1$. At five colors this
also holds for new prohibitions since every payer has at most three
local incidences.
\begin{itemize}
\item A payer missing $C$ excludes at most $a$ reserves. Two solos
replacing a center exclude at most $2(a-1)$ together. Either fill
needs $p-1$ reserves, with $|W|-(p-1)\ge2(a-1)$ to spare. No export
is needed.
\item A solo replacing a transferred mark needs $p$ reserves and
excludes at most $a-1$, while $|W|-p\ge2a-3$.
\item In the large-center operation use $p$ reserves for one incoming
solo if the result is near, leaving one vacancy at the other core.
If a displaced $y$ must enter the target too, it has at most two
local incidences including $c$. Blocking both payer colors leaves
no reserve prohibition or target contact. The two entrants then need
$p-1$ reserves.
\end{itemize}
Distribute all remaining reserves according to the other demands.
In a near result a reserve in the target witnesses access to the
short class even after lifting, since no restored vertex belongs to
that class. The previous progress argument still applies.

On failure every mark now receives at most two, as do all unmarked
centers. Only $D-I$ pays. Hence
\[
       2q+1-|I|\le2(q-p),\qquad |I|\ge2p+1\ge5.
\]
Then $|W|=3$ or $5$, respectively, and every member of $I$ sees
all of $W$. This gives a saturated $K_{3,5}$ or $K_{5,5}$, impossible
by admissibility. The count includes the case of an empty target core.

\paragraph{Cost of the counts.}
For four colors queue the centers initially. After a triangle
deletion check its at most three ports immediately for loss of
the last center contact, and queue their surviving center neighbors.
Only those payers can change a solo test or an adjacency among solos.
All other centers retain their payer neighborhoods. There are $O(N)$
queue operations and at most three final two-color trials per count.
For the first pool test scan $W$ only at a payer missing a core.
Either we succeed or, after testing all its missed cores, the
degree argument gives $|W|\le5$. Fills, lifts and each count take
$O(N)$ time. At five colors full scans after each deletion cost
$O(N^2)$ per count and only a constant number of counts are used.

\subsection{Three payer classes at five colors}\label{sec:threepay}

Here $a=2$. Clean first by Lemma~\ref{lem:epoch}. Now $\Delta(D)\le3$
and $D$ contains neither $K_4$ nor $K_{3,3}$. Thus each deletion
balances. Start with $q=s$, $C=X$ the full target, and $|D|=3q+1$.
Mark the members of $C$ missing $S$. Each payer and unmarked center
meets $S$, leaving at most four local incidences.

A payer missing $C$ or solo at a mark enters after exporting a mark,
the specified one for a solo. Balance the rest. Otherwise some
unmarked center $c$ has at least three solos. Indeed marks receive
at most $5/2$ units each, and an unmarked center with at most two
solos receives at most $2+2/2=3$. This cannot account for $3q+1$.

\paragraph{A nonadjacent pair.}
Prefer two nonadjacent solos $v,w$ with $d_D(w)=3$. Balance $D-v$
and put $v$ in place of $c$. If $c$ sees all three payer colors
it sees each once. Replace $w$ by $c$ and put $w$ in the target
after exporting a mark. If $c$ misses a color, put it there. The
class of $w$ now has a move into the target, which we preserve
through the lifts below.

If a nonadjacent pair exists but none meets the preference, take
any such $v,w$. The graph on $(D-\{v,w\})+c$ has maximum degree
three. A remaining contact of $c$ of old internal degree three
was solo by the local bound and had to see both $v,w$ by the failed
preference. The center has degree at most two after removal. No
saturated exception can contain it or arise elsewhere. Balance the
modified side by the three-color procedure and put both entrants
in place of $c$ and an exported mark.

\paragraph{A clique of solos.}
Otherwise exactly three solos form a triangle since $D$ has no
$K_4$. Delete the four-clique on them and $c$, reducing $q$ by one.
Each deleted vertex has at most one additional local neighbor,
necessarily a payer. If all ports exist, require an edge on two
distinct ports of the three deleted payers, trying at most three
pairs until both $K_4$ and $K_{3,3}$ are absent.

For existence of a successful trial use any proper three-coloring
of the old $D$, available by the core argument of
Section~\ref{sec:test}. The three ports cannot all have the same
color, since their triangle uses all three. Joining differently
colored ports preserves proper colorability. If this creates a
$K_{3,3}$, each end lost just one incidence and no other member of
the biclique lost any. Thus the third port is outside. Join it
instead to an endpoint of different color. The edge is a bridge,
and proper colorability persists. The actual tests need only
component scans. All internal and local degrees are nonincreasing
and no surviving center loses a payer contact. Repeat on the
reduced sets.

\paragraph{Keeping the additional move.}
Use all four local colors once per lift. In a near result demand
one common assignment for the two boundary colorings before and
after moving $w$ into the target. At each earlier step $w$ already
had internal degree three by monotonicity and saw its surviving
center. Thus it could not see the deleted center and could lose
at most one internal incidence, since at most one was replaced.
It occurs as a port at most once per lift. Intersect the two lists
there, leaving at least two colors on that list and at least three
on the others. Full union persists, since a color forbidden everywhere
would be forbidden everywhere in one of the two boundary colorings.
Both are proper on the reduced graph and the port rule precludes
this. Hall's condition follows, so reverse induction preserves the
extra move. Old marks remain and access grows. All reductions and
trials cost $O(N^2)$, including cleaning and at most one three-color
construction, made only at an exit.

\subsection{One payer class at four colors}\label{sec:onefour}

Write $B=L$. A vertex of $B$ is \emph{double} in a full class
if it sees exactly two members there. Arrange as before that both
full classes $X,H$ point directly to $S$. Check access after every
change of the partition. A member of either full class missing the
other or $S$ is exportable.

\paragraph{Testing paths.}
In the test on $X,B$ an immovable $c\in X$ with three payer neighbors
has degree five, one contact in $S$ and one $w$ in $H$. Each of the
three payer neighbors has degree three and sees only $c$ in $X$.
Also $d(w)\le3$.
\begin{itemize}
\item If $w$ misses $S$, send it there, put $c$ in its place and
one of the three payers in place of $c$.
\item If $w$ sees only $c$ in $X$, export a direct witness of $X$
to $S$, interchange $c,w$ and put a payer missing $w$ in $X$.
One of the three misses $w$ by degree.
\item Otherwise $w$ sees $S$ and at least two members of $X$,
so misses $B$. Export the direct witness, put $c$ for $w$, put
two of the three payers in $X$ and send $w$ to $B$.
\end{itemize}
The same tests apply with the full classes reversed. Now each
immovable center has at most two path incidences. Nor can a walk
from a payer end encounter a branch on the payer side. Its preceding
internal immovable center has degree at least four, so the next
payer has degree at most four and sees both other accessible
classes. Lemma~\ref{lem:largepath} applies.

While a large payer sees a full class once, switch the balanced path
it starts there. This path is a single edge, since its neighbor is
immovable of degree at most three. Both direct witnesses remain and
the number of large payers decreases. After at most $N$ repetitions
each remaining large payer is double in both full classes and sees
$S$ once.

\paragraph{Lists from a fixed family of paths.}
In the five-color argument of~\cite[Lemmas~3.2 and~3.3]{PWfive},
the endpoints are chosen in an optimal coloring. Here and in
Section~\ref{sec:onefive} we record how to realize the choices by
switches in the current coloring.
For target $X$ use the paths in $H,B$. Make a list for each payer
$y$ double in $X$.
\begin{itemize}
\item For large $y$ list its two contacts in $X$.
\item Otherwise $d(y)=4$ and it starts a balanced path in $H,B$.
Let $z$ be its opposite end. If $z$ sees $X$ just once, use a
private dummy prescribing the path switch. Otherwise list all four
incidences from $y,z$ to $X$, keeping multiplicities for counting.
\end{itemize}
Indeed, each interior vertex has degree four, two path incidences,
one contact in $X$ and one in $S$. This follows along the path
from the preceding degree-four vertex, by immovability on the helper
side and required contacts on the payer side. The opposite end has
degree at most four and sees both $X,S$. These paths are distinct
components. None contains a large payer or a helper neighbor of one.
Switches preserve the direct witnesses.

Search for distinct representatives. On success switch the paths
whose chosen representative is unavailable at their start. A dummy
removes a double, and otherwise the selected contact represents the
resulting double. Interior vertices do not add doubles. Now all
doubles have distinct representatives. Recheck access and the
target path test. They must finish by the surplus-component observation
after Lemma~\ref{lem:largepath}.

\paragraph{A deficient family.}
A failed alternating search gives a family with at least one more
list than the size of its union $C$. No private dummy occurs there,
since it would be free. Give weight $1/2$ to each incidence on a
large list and $1/4$ to each on a remaining list. No physical edge
is used twice by path disjointness. The total on $C$ is at least
$|C|+1$. A recipient with only degree-four contributors has degree
at most four. With a large contributor its degree is at most three.
Thus a recipient of more than one, called positive, has exactly
three contributing neighbors, at least two large, and misses $S$.
Its excess is $1/4$ or $1/2$. There are at least two positive
vertices. If only two, both see three large payers and all other
members of $C$ receive exactly one. A positive vertex can be made
to miss $H$ too. Its only possible $H$ neighbor is a contributing
opposite endpoint. Switch that path. Its other two neighbors are
large and remain in $B$.

\paragraph{Three applications.}
We apply the lists to $X,H,X$ in order, retesting access and paths
between applications. First seek a large payer $y$ adjacent to a
positive $x$ whose two $X$ neighbors can be assigned one to $S$
and one to $H$. If the other neighbor $x'$ misses $H$, send $x$
to $S$ in this assignment. If $x'$ misses $S$, prepare $x$ to miss
$H$ as above. If every attempt failed, each corresponding $x'$ would
see both $S,H$ and only $y$ in $B$, hence receive at most
$1/2+1/4$. These deficient recipients in $C$ are distinct over
failed incidences, since each sees only one payer and that payer
has just two target neighbors. At least two such losses per positive
vertex cancel all positive excess, a contradiction.

Save one assignment, making its preparation but leaving the pair
in $X$. Apply the lists to $H$. If a positive $w\in H$ misses $y$,
prepare it to miss $X$, remove the assigned pair from $X$, put
$w,y$ there and send the pair to its destinations. This balances
the classes. Preparation uses a path in $X,B$ moving neither
assigned vertex, since each sees a large payer. It changes neither
$S$ nor $H$. Otherwise $y$ sees all positive members of $H$.
There are exactly two, each with a triple of large neighbors.
For every member of either triple its two $H$ neighbors can now
be assigned to $X,S$. One is positive and misses both. The other
belongs to the deficient union and has weight at least one, so
cannot meet both by the preceding $3/4$ bound.

Apply the lists once more to $X$. A positive vertex missing any
assigned large payer gives the same completion with roles reversed.
Otherwise each positive member of $X$ sees the union of the triples.
They must coincide by degree. There are exactly two positive members
of $X$ as each large payer has just two contacts there. Thus a triple
$I\subseteq B$ is complete to a set $W$ of four vertices in the
full classes. Each vertex of $W$ has precisely these three neighbors,
and each member of $I$ has one remaining contact in $S$.

The sets $X-W,H-W,B-I$ have size $s-2$ and miss both shores.
Suppose a contact $v\in S$ of $I$ misses some $y\in I$. By degree
at most three, $v$ misses one of the three residual sets. Add $v,y$
there, put two of $W$ in $S-v$ and complete the other sets with the
remaining pair of $W$ and the remaining pair of $I$. Otherwise all
three payers have the same contact in $S$, giving a forbidden
$K_{3,5}$. This completes the case. The preliminary switches cost
$O(N)$ linear passes. Each matching uses $O(N)$ searches through
$O(N)$ incidences. The three applications and preparations thus fit
$O(N^2)$ time and words.

\subsection{One payer class at five colors}\label{sec:onefive}

Here $\Delta\le5$. Make at least two full classes direct donors to
$S$. If just one is direct, shift its witness to $S$. The enlarged
class points back and another full class pointed to the old donor.
If one full class is still indirect, choose it as target $X$, fix
a direct parent it points to and use the remaining full class as a
helper. Otherwise choose any full target and use both others as
helpers. Write $h=1$ or $2$ for their number.

Test the target and helpers in turn, first checking access from $B=L$.
For each selected class every member missing another accessible class
can be exported. Indeed there is a route from the missed class
avoiding the selected one, via the fixed parent if needed. An
immovable member sees the three other accessible classes and has at
most two path incidences. A payer also has at most two. Thus
Lemma~\ref{lem:largepath} applies. Switching a failed balanced path
at a helper preserves the movable direct witness. The target and
its route remain fixed.

Each payer double in $X$ starts such a path in every helper.
Interior vertices meet $X$ once, since two path edges leave only
three other contacts, all required. The opposite end has one or
two contacts in $X$. If just one, switch and restart the tests.
The number of doubles in $X$ decreases, at most $N$ times.

Make one list per double with the two contacts at the start and
the two at the opposite end in each helper. Each list contributes
$2(h+1)$ incidences. No edge contributes twice, by path disjointness
within each helper. For $h=1$ every member of $X$ sees $S$, since
$X$ was indirect and these classes stay fixed. A member of $X$
therefore receives at most four incidences for $h=1$ and at most
five for $h=2$. Counting incidences of any subfamily gives Hall's
condition. Find distinct representatives.

Use the starting double if possible and otherwise switch the path
providing its representative. Inspect the relevant helper before
each switch. To see that a required path persists, a switch in the
same helper used another component. A switch in another helper cannot
remove an interior payer, which is already double in the first helper
and would have to be double in the other helper or in $X$. Nor can
it remove the still unused start. Each new payer meets the first
helper exactly once, since it doubles in the switched helper or
in $X$. An attachment to the path would create a branch or a
second payer end, excluded or repaired by the path test. This
proves persistence inductively. A newly assigned double cannot
subsequently leave as an interior vertex and is not an unused start.
The final target inspection must therefore succeed by the matching
obstruction. The $O(N)$ inspections and one matching take $O(N^2)$
time.

\subsection{Dispatch and total cost}\label{sec:dispatch}

\begin{table}[htbp]
\centering\small
\caption{Repairs after the path from $L$ fails. Entries give the
sections to use at the current number $a$ of accessible classes.
A dash denotes an impossible case.}\label{tab:repair}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Palette and bound & $a=1$ & $a=2$ & $a=3$ & $a=4$\\
\midrule
$3$, $\Theta\le6$ & \ref{sec:three} & \ref{sec:three} & --- & ---\\
$4$, $\Theta\le8$ & \ref{sec:clean} & \ref{sec:clean}, \ref{sec:twopay} & \ref{sec:onefour} & ---\\
$5$, $\Delta\le5$ & \ref{sec:clean} & \ref{sec:clean}, \ref{sec:threepay} & \ref{sec:twopay} & \ref{sec:onefive}\\
\bottomrule
\end{tabular*}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:construction}]
Use Table~\ref{tab:repair} after testing a path from the long class.
Each new case has strictly greater access, so at most $r$ searches
start cases or finish a repair. Three colors take $O(N)$ per
repair. With four colors \eqref{eq:clean} allows $O(N)$ epochs of
$O(N)$ work each, including a bounded number of linear counts per
epoch. The one-payer case takes quadratic time. At most one
three-color construction is made in the entire repair, at an exit
with $a=1$. Thus each repair costs $O(N^2)$. At five colors local
work is quadratic. The only possible smaller constructions are one
four-color call at $a=1$ and one three-color call at $a=2$, again
at exits. The four-color result just established gives $O(N^3)$
per five-color repair.

There are $O(N)$ insertions at each of these palettes, with quadratic
total work before repairs by Lemma~\ref{lem:support}. Include the
$O(rN^2)$ chain cost. For arbitrary $r$ in case (iv) there is no
residual insertion call. The padded orders of components of order
greater than $r$ sum to at most $2n$, so their $j$th powers sum to
at most $(2n)^j$ for $j\ge1$. Small components use distinct labels.
Alignment by the two class sizes, component maps and transfers in
Proposition~\ref{prop:test} take at most $O(n^2)$, including at most
one use of Theorem~\ref{thm:imbalance}. For $r\ge n$ the direct
branch applies. The initial decision and any component listing are
covered by Section~\ref{sec:test}. On these domains every ordinary
coloring used to justify the decision has now been constructed.

Store current and trial graphs, matching and path tables, and
boundary records for lifting. These require $O(n^2)$ words. A
smaller-palette call may pad its own components, but its input
before padding is no larger than the caller's active graph and
there are at most two such levels. Thus the space remains quadratic.
\end{proof}

\section{Fixed-palette construction under the maximum-degree bound}\label{sec:fixed}

The argument in this section proves Theorem~\ref{thm:fixed}. The
exchange structures come from Peng and Wu~\cite[Sections~2--10]{PWclw}.
Two algorithmic issues arise even with maximum degree $r$. A matching
obstruction can change after switching a path, and a different
departure from the inaccessible side can require an entirely new
coloring. We search for improvements witnessed by finite exchanges
and request the smaller coloring only when the outcome is assured.

First consider an admissible graph with $\Delta\le r$ at order
$N=rs$. We induct on $r$, using the three-color construction of
Section~\ref{sec:reduce} at $r=3$. The empty graph and $s=1$ are
immediate. Insert edges from an equal partition as in
Section~\ref{sec:insert}. Lemmas~\ref{lem:circuit} and~\ref{lem:hole}
apply to every prefix, including prefixes containing $K_r$.
By saturation each prefix is admissible. It suffices to repair a
near coloring. We prove a stronger accounting assertion. For each
$b$ with $3\le b<r$ a repair requests at most one construction on
a divisible instance at palette $b$, of order at most $N$.

\subsection{Choosing a terminal class}\label{sec:terminal}

Use the class digraph of Section~\ref{sec:edits}, starting with the
path test from $L$. Let $\mathcal A$ consist of the accessible
names, $A$ be their union and $B$ the remaining vertices. We use
a class name also for its vertex set. If the path fails then
\[
      |A|=as-1,\qquad |B|=bs+1,\qquad \Delta(G[B])\le b.
\]
Every member of $B$ sees every accessible class. A \emph{phase}
keeps $a,b$ fixed and ends by returning equality or a near coloring
with strictly more accessible names. In the latter case start a new
phase. In particular it suffices to preserve routes for the old
names and create one extra move into them.

Choose a spanning tree of $\mathcal A$ directed toward $S$, using
reverse breadth-first search. A nonroot name is \emph{terminal} if
all others can reach $S$ avoiding it. Equivalently it can be a leaf,
since we may first build the tree on the others and then attach
this vertex. Test this by omitting the name. A member is
\emph{movable} if it misses another accessible class. In a terminal
class every movable member can be exported via a path avoiding that
class, leaving the vacancy there. A path shift reverses its arcs
as shown in Section~\ref{sec:edits}.

\begin{lemma}[Redirecting leaves]\label{lem:leaves}
For $a\ge2$ one can find a tree and a leaf $X$ with just one
out-neighbor $P$ among the nonleaves in the accessible digraph.
At most $a$ changes increasing the number of leaves suffice.
\end{lemma}
\begin{proof}
Take a nonleaf $P$ all of whose children are leaves, for example one
farthest from the root. If some child has no alternate nonleaf target,
use that child. Otherwise redirect each child to such an alternate
target. No other nonleaf used $P$ on its path to the root, so there
is no cycle. All old leaves remain leaves and $P$ becomes one.
When $P$ is the only nonleaf the first alternative holds.
\end{proof}

\subsection{One inaccessible color}\label{sec:fdone}

Here $r\ge4$, $B=L$ and $a=r-1\ge3$. If a tree is a path, move
the witness of the arc entering the root. The reverse arc and the
old tail pointing to the shrunken class give two leaves. Check for
a direct move from $L$ into any accessible class after each change,
using the route to the vacancy to finish. Apply Lemma~\ref{lem:leaves}
and keep $X$ and the nonleaves fixed. Call the other leaves helpers,
$h\ge1$ in number. Keep one tree witness at each leaf.

At every state test each leaf against $L$ by
Lemma~\ref{lem:largepath}. A payer or an immovable leaf member
already meets $r-2$ other classes, so the incidence bound holds.
Each failed path is balanced and contains no movable leaf member.
Switching it at a helper retains the tree witness, and no tree edge
enters that helper.

Let $D=\{v\in L:d_X(v)=2\}$. If we could match $D$ into $X$
along its edges, the path test on $X$ would already have succeeded:
a component with more vertices of $L$ than of $X$ would consist on
its $L$ side entirely of doubles. As in Section~\ref{sec:onefive},
we enlarge the choice of representatives by allowing a double to
switch along a helper path. Once switches that simply remove a double are exhausted,
we can choose every representative before the remaining switches.

\begin{lemma}[One matching for the helper paths]\label{lem:queueone}
With the above choice of $X$ and helpers, one bipartite matching
and at most $|D|$ balanced path switches suffice to finish the phase.
\end{lemma}
\begin{proof}
Each $v\in D$ has exactly one neighbor in each helper, since it
meets all $r-1$ accessible classes. For each helper $H$ the failed
test gives a balanced path starting at $v$ and ending at some
$w_H(v)\in H$. For fixed $H$ these are distinct components for
distinct starts. Every interior vertex has exactly one neighbor
in $X$: its two path edges and required contacts with the other
$r-2$ classes use its whole degree. The end $w_H(v)$ has one or
two neighbors in $X$. After the switch it replaces $v$ in $L$,
so the switch either removes this double or replaces it by the end.

Whenever some end has a single neighbor in $X$, switch this
path, retest for success and, if necessary, recompute the paths.
Each such switch reduces the number of doubles by one. We are
left with a family in which every end is double in $X$.

Give each remaining $v$ a list containing its two neighbors in $X$
and the two neighbors there of each $w_H(v)$. Record a realizing
path for each choice that needs a switch. For any subfamily $U$
with union $C\subseteq X$, the starts and ends send $2(h+1)|U|$
distinct edges to $C$, counting different edges to the same
representative separately. Each $x\in C$ meets all but at most
one of the $r-h-2$ nonleaves by Lemma~\ref{lem:leaves}. Hence
\[
              2(h+1)|U|\le(h+3)|C|\le 2(h+1)|C|,
\]
where the last inequality uses $h\ge1$. This is Hall's condition.

Find distinct representatives and use the recorded switches in
any fixed order. Repeat the path and access tests after each switch,
stopping on success. To verify that a pending path in $H$ persists,
a switch at $H$ uses a disjoint component. A switch at a different
helper cannot remove an interior $L$ vertex of the path: that vertex
already has its extra contact in $H$, whereas the switch removes
only the chosen start or a vertex double in the other helper.
The pending start also stays. Each vertex newly in $L$ meets $H$
exactly once, since it was immovable and had two contacts in the
old $L$ or two in $X$. An attachment to the pending path would
give a branch at an internal vertex or a second $L$ end. In either
case the repeated tests succeed before that path is used.
This proves persistence. A new double cannot leave later as an
interior vertex or as an unused start. The final doubles therefore
have distinct representatives in $X$, forcing success of the target
test. Each preliminary switch removed one double and each subsequent
switch uses a different remaining start.
\end{proof}

\subsection{Delayed coloring and solo exchanges}\label{sec:lazy}

Now $b\ge2$. Write $D$ for the current payer set during an exchange.
Keep its size $bs+1$ and contact with every accessible class, so
$\Delta(D)\le b$. We need only bipartiteness at $b=2$ or absence of
$K_{b+1}$ at $b\ge3$, allowing a temporary obstruction with a
specified legal departure. At $b\ge3$ call both $K_{b+1}$ and
$K_{b,b}$ \emph{special}, for either parity. A side is \emph{clean}
if neither occurs. At $b=2$ we use a bipartite side of maximum degree
two. Initially the color classes certify proper colorability.

\paragraph{The cost of balancing a specified deletion.}
At $b=2$ orient paths and even cycles. At $b\ge3$ use one inductive
call on a divisible admissible graph. For a graph of order $bq+1$
with no clique obstruction, set aside the $K_{b,b}$ components if
$b$ is odd. Delete one vertex of the remaining graph, make one
divisible call and insert the vertex by the hole walk of
Section~\ref{sec:insert}. The remainder before this deletion is
nonempty by congruence. For each biclique give a singleton to the
currently largest class, a triple on the opposite shore to a
different one and pairs to the others. This transfers the extra
unit to another label.

At order $bs+1$ any vertex of a special biclique may depart.
For odd $b$ balance the outside, of order $b(s-2)+1$, by the
preceding procedure. Give the largest class a singleton on the
odd shore of $K_{b-1,b}$ and all others pairs. For even $b$ there
is no biclique obstruction. Thus at most one divisible call is
needed even with many intact bicliques. After inserting a vertex
into a side that balances, deletion of any vertex of a newly
created clique is equivalent to undoing that insertion, by symmetry.
The same holds for a newly created special biclique by vertex
transitivity. These arguments certify deletability without actually
calling the construction. When following several such symmetries
one can save the permutations and undo them after the single call.

\begin{lemma}[Solo exchange]\label{lem:exchange}
Let $H$ be terminal, or the root alone when $a=1$. Suppose $v$ is
deletable and $N_H(v)=\{p\}$. We can finish the phase if $p$ is
movable or if another solo $w$ at $p$ misses $v$. Otherwise exchanging
$v,p$ preserves all required contacts and all movable members of $H$.
\end{lemma}
\begin{proof}
If $p$ is movable, export it, put $v$ in its place and balance
$D-v$. Otherwise $d_D(p)\le b+1$. Given $w$, balance $D-v$ and
put $v$ in place of $p$. If $p$ misses a balanced class, insert
it there. All old accessible names survive by routes avoiding $H$
and its retained witness, and the class of $w$ reaches $H$.
Otherwise $p$ sees each balanced class exactly once. Replace $w$
there by $p$ and put both $v,w$ in $H-p$, first exporting a
retained witness if $H$ was full. This gives equality.

Absent either exit, simply exchange $v,p$. Every payer losing its
sole hit in $H$ sees $v$. The inserted $p$ sees $v$ and every other
accessible class. The only removed member of $H$ was immovable.
Routes of the other names avoiding $H$ persist throughout this
exchange, even if the payer side is temporarily uncolored.
\end{proof}

\begin{lemma}[Exchange chains]\label{lem:chain}
For $b\ge3$ the side can be cleaned by at most $N$ chains of at most
$N$ exchanges unless a phase ends earlier. On a clean side we may
also start at a solo of internal degree $t\le b-1$. A completed
chain then ends clean. After a first insertion making a special
component at least $b-t$ first continuations are available in this
latter case.
\end{lemma}
\begin{proof}
Initially no clique occurs. Start at a biclique, fixing one terminal
$H$ or the root alone. Test Lemma~\ref{lem:exchange} for exits at
all its vertices before choosing a departure. They are deletable
solos by saturation. On a clean start every deletion is admissible.
After each exchange continue only if a special component $Q$ contains
the insertion $p$. Propose a neighbor of $p$ in $Q$ whose sole
current helper neighbor is an unused original member of $H$.
Such a departure is legal by the deletion argument, and every vertex
of $Q$ is solo into every accessible class.

To justify the rule, the damaged initial biclique has a connected
remainder of order $2b-1>b+1$. A first special component touching
it must restore it by joining all $b$ former neighbors of the initial
departure. These were independent deletable solos at the same original
helper vertex, so the preliminary test would have returned. Every
later damaged component retains its insertion with internal degree
$b-1$. Since the original helper was independent, no future insertion
can restore its degree. A first special component meeting that
connected remnant would have to contain and saturate it. Thus none
of the damaged pieces is reused.

Consequently $Q-p$ is connected and consists of untouched original
payers. Previous departures from saturated components missed it.
Only the initial departure of a clean start might see it, and then
at most $t$ of the $b$ proposed neighbors see that departure.
All other candidates have their unique current helper neighbor among
unused original members. Each exchange consumes one such member.
On completion a biclique start reduces the number of bicliques and
a clean start leaves none. No new clique remains.
\end{proof}

\subsection{A local deletion test and its counting certificate}\label{sec:fdlocal}

Fix a terminal $X$ or the short root alone. Initially $C=X$ is
the set of centers and $M$ consists of its movable members.
Use $D=B$, $q=s$. For a second application allow independent
reserves $W$ missing $C$ and an exceptional subset $I$ isolated
in $D$ and missing $C$. Both are empty in the first application.
Retain the edges within $D$ and those joining it to $C\cup W$.
The local bounds are
\begin{equation}\label{eq:local}
\begin{gathered}
 |D|=bq+1,\qquad \Delta(D)\le b,\qquad
 d_D(c)\le b+1\quad(c\in C-M),\\
 d_D(y)+d_C(y)+d_W(y)\le b+1\quad(y\in D-I).
\end{gathered}
\end{equation}
In the first application these follow by subtracting the other
$a-1$ accessible contacts. Use a clean side for $b\ge3$ and a
bipartite one for $b=2$. We first explain the returns with no
reserves. Section~\ref{sec:fdbound} gives the precise fills with
reserves. In either application ignore $I$ in testing contacts.

\paragraph{Entrants.}
A payer missing $C$ enters after exporting any mark, and a solo
at a mark enters after exporting that mark. Omit exports at the
root alone. Balance the side minus this entrant. The target has
current size $q$ if full and $q-1$ if short, so the resulting
sizes are equal. At $b\ge3$ next seek nonadjacent solos $v,w$ at
one unmarked center $c$ with $d_D(w)=b$. Apply the exit in
Lemma~\ref{lem:exchange}, using $w$ for the second entrant or
its move into the target for the access increase. If there is
no such exit, each solo of internal degree $b$ is adjacent to
every other solo at its center.

\paragraph{Deleting a local clique.}
Whenever $b$ solos at an unmarked center $c$ form a clique $T$,
delete $T+c$ and decrease $q$ by one. There are at most $b+1$
choices of $T$ at $c$ by \eqref{eq:local}. Each removed vertex
has at most one remaining local neighbor, its port. No surviving
center is a port. Enforce the following constraints.
\begin{enumerate}
\item For $b=2$ if both pair ports lie in $D$, retain or insert
their edge even if the center has no port. The old three-edge path
puts them on opposite shores.
\item In the other cases do nothing if a port is missing. With all
ports present and a port in $W$, require its color to differ from
that of the center port, which lies in $D$, by joining them.
\item Otherwise $b\ge3$ and all ports lie in $D$. Try distinct ports
of $T$ until requiring their edge leaves both special graphs absent.
A common port would complete a forbidden $K_{b+1}$ in $D$. If a
trial creates a special component, both ends lost exactly one
incidence to $T$ and every other vertex of that component lost none,
by saturation. A third port of $T$ is therefore outside. Join it
instead to one of the first endpoints. The resulting bridge is
impossible in either special graph.
\end{enumerate}
Each enforced incidence replaces a lost one. Internal and total
bounds persist, no member of $I$ is affected, and bipartiteness
persists at two colors. Record the deletion and repeat the tests.
Every surviving center keeps its payer neighbors.

\begin{lemma}[A common lift]\label{lem:common}
Each deletion lifts through a permutation of the $b+1$ local colors.
In the two-solo exit with $d_D(w)=b$ a single permutation can be
used both before and after the extra move of $w$.
\end{lemma}
\begin{proof}
Omit the color of each port from its list if it is local. Each
list has size at least $b$ and the full union has size $b+1$ by
a missing port or two different port colors. Hall's condition
follows. Reverse order respects every enforced edge when its record
is used. External accessible classes use other labels.

At each earlier deletion $w$ had internal degree $b$, by monotonicity.
It saw its surviving center, so by \eqref{eq:local} it could see no
other center or reserve. It could lose at most one internal edge
since at most one was replaced. Hence it is a port at most once at
this deletion. Forbid both its current and prospective colors there.
One list may have size $b-1$, all others have size at least $b$.
A color missing from the full union would already have been forbidden
everywhere in one of the two single boundary assignments. Both are
proper on the smaller graph, so the port rule excludes this. Thus
Hall's condition still holds. Induction in reverse order gives
the common lift. Routes avoiding the target and the retained movable
witnesses of the target preserve old access.
\end{proof}

\paragraph{The last pair test.}
If an unmarked center still has at least $b$ solos, two are
nonadjacent. For $b\ge3$ choose such $v,w$ and use
$D^*=(D-\{v,w\})+c$. Its new vertex has degree at most $b-1$.
A remaining neighbor of internal degree $b$ was solo by
\eqref{eq:local} and lost an edge to $v$ by the failed first
pair test. Thus $\Delta(D^*)\le b$ and no special component is
created. Balance it and place the two entrants at the target,
exporting a mark if full. For $b=2$ the solos are independent
by exhaustion of clique deletions. With two solos a third contact
is nonsolo and has internal degree at most one. With three try
all pairs. Lemma~\ref{lem:solos} balances a modified side in
either case. The same placements and ordinary lifts apply.

\begin{lemma}[Certificate at exhaustion]\label{lem:certificate}
In the notation of the original sets before local deletions, failure
to return implies
\begin{equation}\label{eq:certificate}
 bs+1-|I|\le b(|C|-|M|)+\tfrac12\sum_{x\in M}d_B(x).
\end{equation}
For the unmodified test at a terminal full class this implies
\begin{equation}\label{eq:pressure}
                \sum_{x\in M}(d_B(x)-2b)\ge2.
\end{equation}
\end{lemma}
\begin{proof}
Split a unit from each surviving payer outside $I$ among its center
neighbors. An unmarked center has at most $b-1$ solos and at most
$b+1$ contacts and so receives at most $b$. A mark receives at most
half its original payer degree. Each deletion removed $b$ paying
vertices and one unmarked center, so adding their contributions
back gives \eqref{eq:certificate}. Substituting $|C|=s$ and
$I=\varnothing$ gives \eqref{eq:pressure}.
\end{proof}

For the short root alone $|C|=s-1$ and $M=\varnothing$, a
contradiction. Otherwise apply the test independently to each leaf
of Lemma~\ref{lem:leaves}. By \eqref{eq:pressure} some member at
each tested leaf sees at least $2b+1$ payers, leaving at most
$a-b-1$ neighbors in the other $a-1$ classes. Thus the leaf points
to at least $b$ other accessible names. The selected $X$ has at
most one nonleaf target, so there are at least $b$ leaves and
$a\ge b+1$. All failed tests are discarded except when a deletion
order is explicitly saved below.

\subsection{The boundary with one more accessible class}\label{sec:fdbound}

Let $a=b+1$, so $r=2b+1$ and the tree is a star. Pool as $W$ the
accessible vertices with all $r$ neighbors in $B$. Every full
class has at least two by \eqref{eq:pressure}. If the short class
has none, move one reserve there. Every full name now points to
the shrunken class by a reserve. A lost payer contact gives equality
by putting that payer into the vacancy and balancing its deletion.
Otherwise test the enlarged old short class. It contains just one
reserve, contradicting \eqref{eq:pressure} on failure.

Thus we may remove the reserves to obtain cores $C_i$ with demands
as in \eqref{eq:pool}. For any $y\in B$ missing $C_i$ try inserting
it with $p_i-1$ nonneighbors in $W$, distributing the other reserves
and balancing $B-y$. Let $I$ consist of the vertices missing a core.
On failure, if $y\in I$ misses $m$ cores including $C_i$, then
\[
  2b+1\le 1+\sum_{j\ne i}p_j\le d_W(y)
          \le b+m-d_B(y)\le2b+1 .
\]
The upper bound subtracts the $a-m$ core contacts. Thus $y$ misses
all cores and is isolated in $B$. Using every choice of $i$ gives
all demands two and $N(y)=W$ whenever $I$ is nonempty.

Apply the local test to a core $C_i$, with $|C|=q-p_i$ at each
stage. Mark members of original payer degree at least $b+2$.
Every center has original payer degree at most $2b$. Every payer
outside $I$ meets the other $b$ cores, giving \eqref{eq:local}.
To verify every return including constraints added at reserves,
write $p=p_i$.
\begin{itemize}
\item One entrant missing the core or two replacing a center need
$p-1$ reserves. They exclude at most $b+1$ or $2b$ respectively by
\eqref{eq:local}, since each solo uses a center incidence. There
are at least $2b$ reserves to spare.
\item A solo at a mark allows that mark to enter another core it
misses, since it has at most $b-1$ accessible neighbors. The target
needs $p$ reserves, excluding at most $b$, with $2b-1$ to spare.
\item On an access increase put $p$ reserves in the target avoiding
the incoming solo and leave a vacancy at another core. The moving
degree-$b$ solo sees no reserve by \eqref{eq:local}. Every full
name has a reserve missing the new short class, which consists of
old accessible vertices. Apply Lemma~\ref{lem:common}.
\end{itemize}
In each case the remaining demands use exactly the remaining
reserves. Thus on exhaustion \eqref{eq:certificate} gives
$bs+1-|I|\le b(s-p)$, or $|I|\ge bp+1\ge2b+1$. The equalities
above give a saturated $K_{r,r}$ with $r$ odd, a contradiction.

\subsection{Keeping enough helpers}\label{sec:helpers}

Suppose $a\ge b+2$. We next keep one terminal target $X$ fixed
and use $h\ge b$ other terminal names as helpers. At most one
specified movable witness is excluded from a helper when writing
$H^\circ$ for its usable members. We require
\begin{equation}\label{eq:helpers}
\begin{aligned}
 d_B(x)+\sum_H d_{H^\circ}(x)&\le b+h+2 &&(x\in X),\\
 d_B(x)+\sum_H d_H(x)&\le b+h+1 &&(x\in X\text{ immovable}).
\end{aligned}
\end{equation}
The second bound follows by subtracting one required contact
in each of the $a-h-1$ classes outside the target and helpers. We change
one helper and the side at a time, retaining its movable members.
In particular routes of all other names avoiding that helper remain
available during its exchange chain.

\begin{lemma}\label{lem:helpers}
Unless the phase returns, the target and helpers can be chosen and
maintained with \eqref{eq:helpers} throughout the searches below.
\end{lemma}
\begin{proof}
If the tree of Lemma~\ref{lem:leaves} has at least $b+1$ leaves,
use the selected leaf $X$ and all other leaves as helpers. Keep the
tree witnesses and all nonleaves fixed. Each $x\in X$ meets all
nonleaves except possibly $P$, giving the first bound. No tree arc
enters a helper.

Otherwise there are exactly $b$ leaves $F$. Put
$O=\mathcal A-(F\cup\{P\})$. The parent $P$ is not the root, since
all its children are leaves and $a\ge b+2$. The tree routes from
$O$ stay in $O$, and every member of $X$ sees each name in $O$.

If a leaf points to $O$, retain its exit and the exit of $P$, and
take $(F\cup\{P\})-\{X\}$ as helpers. The two exits have distinct
sources and fixed destinations. Their witnesses cannot be removed
by a nonreturning exchange. Contacts in $O$ give the first bound.
To check terminality after changes, omit a group member
$Z\in F\cup\{P\}$. At most $b-1$ other names can be blocked from
the root, since at least one exit remains. If there are any, build
the tree on names reaching the root without $Z$, attach $Z$ by a
simple path, then attach the blocked names by shortest paths to the
tree. The path from $Z$ cannot pass through a blocked name since
its suffix avoids $Z$. A leaf among the blocked names is terminal
and can point only to $Z$ or to other blocked names. It has at
most $b-1$ targets. Hence the local test there returns by
\eqref{eq:pressure}. Use this check whenever a new legal side is
formed, before relying on terminality of another name.

In the remaining case no leaf points to $O$. By \eqref{eq:pressure}
each points to $P$ and every other leaf. Attach them all to $P$.
An extra branch off the route from $P$ to $S$ now gives an extra
leaf, so apply Lemma~\ref{lem:leaves} again and use the first case.
Otherwise shift the vacancy along that route to $P$. The old leaves
point to the shrunken $P$ and the reversed route reaches it.

Reversing the route preserves reachability. A payer may nevertheless
have lost its only neighbor in an intermediate class, even if it
still meets $P$. Check every payer against every accessible class in
the new partition.

\begin{samepage}
If $v\in B$ misses $J$, move the vacancy to $J$ along a current
route. The class $J$ either loses one member or was already short
and stays unchanged. Insert $v$ there, balance $B-v$ and return.
The graph $B-v$ has order $bs$. For $b=2$ it consists of paths
and even cycles. For $b\ge3$ it is clean by deletion.
\end{samepage}

Only if all contacts remain do we use the enlarged old root as the
extra helper, designating its entrant as the witness omitted in $H^\circ$. No tree edge enters any helper.
Each old internal class on the route lost only its witness, now in
the next fixed class or the designated position. Thus the vertices
of the $a-b-2$ old classes in $O$ other than the old root all
remain outside $B$ and the usable helper sets. Every $x\in X$ saw
each of these classes, which proves the first bound even when the
route has length one.
\end{proof}

\subsection{An integer descent for at least three inaccessible colors}\label{sec:descent}

Let $b\ge3$ and $a\ge b+2$. Reapply the local test to $X$ at
the start of each iteration. Put $d_x=d_B(x)$ and
$F=\{x\in X:d_x\ge b+2\}$. Every member of $F$ is movable, since
meeting all the other accessible classes would leave at most $b+1$
payer contacts. Removing nonpositive terms in \eqref{eq:pressure}
gives
\[
                       \sum_{x\in F}(d_x-2b)\ge2 .
\]
We use the integer potential
\begin{equation}\label{eq:convex}
            \Phi=\sum_{x\in X}\binom{(d_x-b-1)_+}{2}\le N^3 .
\end{equation}
Its backward and forward differences suggest the weights
\[
 \lambda(v)=\sum_{x\in N_X(v)}(d_x-b-2)_+,\qquad
 \mu(z)=\sum_{x\in N_X(z)}(d_x-b-1)_+ .
\]

For every $v\in B$ with $\lambda(v)>0$, the solo test gives at
least two hits in $X$ and hence $t=d_B(v)\le b-1$. Try a chain
of Lemma~\ref{lem:chain} at every helper where $v$ is solo. When
$t=0$, try two distinct first continuations if one is needed,
counting a direct end twice otherwise. In each case subsequent choices
are deterministic. On the clean result check the helper group as
in Lemma~\ref{lem:helpers} and test all final solos at $X$ for exits
by Lemma~\ref{lem:exchange}. Keep the first strict decrease of
$\Phi$ and repeat. No unsuccessful comparison uses a smaller
coloring call.

\begin{lemma}\label{lem:descent}
Each iteration returns or strictly decreases \eqref{eq:convex}.
\end{lemma}
\begin{proof}
Suppose all trials fail. Consider a chain from $v$ ending with
insertion $z$. All intermediate insertions and all departures other
than $v$ lay on saturated components, hence had one contact in $X$.
Every intermediate insertion remains on the final side. Its target
has final degree at most $b+1$ by the final solo test, since otherwise
the target would be movable. Thus its summand ends at zero, saving
at least the backward difference if the initial departure also
affected it. Elsewhere, ignoring additional losses, the only possible
gain comes from $z$. For a simultaneous loss and gain the net change
is zero, at most the forward minus the backward difference by convexity.
Consequently
\[
                          \lambda(v)\le\mu(z).
\]
Moreover $d_X(z)\ge2$, since a sole hit would also have final cost
zero and give a strict decrease.

\paragraph{Multiplicity of an end.}
We show that the final exchange edge $uz$, with $u$ the departure,
determines the history, apart from the explicit doubling. The helper
is determined by $z$. If $d_X(u)\ge2$, $u$ was the start. Otherwise
$u$ left the special component created by the preceding insertion
$p$. Its original helper neighbors were exactly $p,z$. Indeed its
only current helper contact was the unused $z$, and it could not
see a still earlier insertion, which remained in the side outside
this saturated component. It missed the earlier departures too.
Hence $p$ is known and the original $N_B(u)$ consists of its $b-1$
neighbors there other than $p$.

If they form a clique, adjoining $u$ recovers the $b$ neighbors of
$p$ in the component. If they are independent, they form the rest
of the shore of $p$. The original $B$-neighborhood of any one of
them gives the opposite shore, since all its $b$ incidences there
were to original payers still present. The two alternatives differ
even for $b=3$. Subtract this recovered set from $N_B(p)$. The
only remaining member is the preceding departure. Indeed $p$ was
immovable at insertion, with $a-1$ other accessible contacts, and
these fixed classes were unchanged. Hence it had at most $b+1$
original payer neighbors. Repetition recovers the whole history.

A doubled direct end from an isolated start admits no other start
at that insertion. In a competing chain the isolate would remain
in the side, since its two hits in $X$ preclude a later departure.
Its only original helper neighbor is $z$ and it misses all original
payers. It would therefore be a nonadjacent solo at $z$ with the
competing last departure, giving an exit. The final insertion has
at most $b$ original payer neighbors, since it meets all other
accessible classes and $X$ twice. The reconstruction and the direct
case together bound the multiplicity of each $z$ by $b$.

\paragraph{Summing the trials.}
Put $k=h-b+2\ge2$. By its degree budget a charged start is solo in
at least $h-b+1+t$ helpers. Indeed it needs $a$ accessible contacts,
a second in $X$ and $t$ side contacts. With doubling it supplies at
least $k$ trials. A designated movable helper witness is never
inserted. Summing the weight inequality, using the multiplicity
bound and then \eqref{eq:helpers}, yields
\[
 k\sum_{x\in F} d_x(d_x-b-2)
 \le b\sum_{x\in F}(2b+k-d_x)(d_x-b-1).
\]
At $d_x=2b+u$ the left summand minus the right, including coefficients,
is
\[
        bk(b-3)+(2k+b)(b-1)u+(k+b)u^2.
\]
Its sum is positive since $b\ge3$ and $\sum_{x\in F}u\ge2$.
This contradiction proves the lemma.
\end{proof}

\subsection{Two inaccessible colors and a saved deletion order}\label{sec:replay}

It remains to treat $b=2$, $a\ge4$. The constant term in the last
calculation can be negative here. Instead keep the triangles removed
by the local test on $X$. An exchange in a helper may spoil one of
their edges. We specify how to replace the affected pair while
retaining all other deletions, including those made possible by
previous splices.

The choice of a start and the exchanges themselves use different
graphs. In particular a splice cannot certify adjacency for a solo
exchange.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Graph & Edges & Use in a request\\
\midrule
$B$ & Original payer edges at this state & Test the original pair\\
$D$ & Surviving edges and splices & Choose the starting vertex\\
$O$ & Induced edges with one vertex held aside & Test for an odd cycle after insertion\\
\bottomrule
\end{tabular*}
\end{center}

At one state exhaust the local test in any legal order. Save the
ordered pairs and centers of its $m$ deletions. Put $q=s-m$ and
write $C,D$ for the surviving centers and side. Use $B$ for the
original side of this state. On a trial admitting the saved order,
replay it and exhaust further. Adopt the trial if $m$ increases or
if at the same $m$ the following $|Y|$ decreases. This permits only
$O(N^2)$ adoptions, since both coordinates are integers in $[0,N]$.
In the absence of a return put
\[
\begin{aligned}
 Y&=\{y\in D:d_C(y)\ge2\}, & T&=D-Y,\\
 U&=\{c_t:t\in T\}, & Z&=C-U,\qquad z=|Z|,\\
 \sigma&=\sum_{c\in U}(3-d_B(c)),&
 E(V)&=\sum_H e(H^\circ,V).
\end{aligned}
\]
Here $c_t$ is the unique neighbor of $t$ in $C$. These centers
are distinct and originally immovable by the local test. No
deleted payer saw a surviving center, since it was solo when
deleted. Hence $|C|=q$, $|D|=2q+1$, $q\ge1$ (otherwise a payer
misses $C$), $|T|=q-z$ and $|Y|=q+z+1$. Counting contacts gives
\[
       e(B,Z)\ge4q+2-|T|-(3|T|-\sigma)=4z+2+\sigma .
\]
Summing the appropriate bounds in \eqref{eq:helpers} gives
\begin{equation}\label{eq:capacitytwo}
 E(Z)\le hz-2-\sigma,\quad E(U)\le h|T|+\sigma,\quad E(C)\le hq-2 .
\end{equation}
Also each $c\in U$ meets all helpers, so
$\sum_H(d_H(c)-1)\le3-d_B(c)$.

\begin{lemma}[Replay]\label{lem:replay}
Omit some original survivors and allow new vertices. One may replace
a scheduled pair $uv$ by an edge with the same sole original center
at both ends under the following conditions. The edge $uv$ was
original, both ends were originally solo at that center,
$N_B(u)=\{v\}$ and the only possible further old neighbor of $v$
was an omitted survivor. One end may be retained. The new pairs
are disjoint from one another and from the new survivors. Keep all
edges and center incidences among unchanged vertices. If the new
side is bipartite of maximum degree two and the local bounds hold,
the schedule can be replayed or the phase returns.
\end{lemma}
\begin{proof}
The old pendant end could never have acquired a first extra incidence
before its deletion, since a splice at it would require a previous
incident edge to a removed vertex. Thus the old pair enforced no
edge. Induct through the order. An unchanged pair retains its edge
and any two unchanged ports, and so enforces their edge even if
the center port has changed. In particular every old splice needed
for a later unchanged pair is retained. A replacement keeps its own
edge. No center edge is added by splicing. If a scheduled center
has become movable, its solo gives a return at that prefix. Otherwise
the deletions are legal. In the applications the local bounds follow
from the accessible contacts and these mark tests.
\end{proof}

\paragraph{Requests at helpers.}
For each $y\in D$ and helper $H$ with $d_H(y)=1$ make a separate
request, starting afresh from this state. Hold $w=y$ aside, with
ordinary side $O=B-y$ and current helper $H_0=H$. Throughout a
request, $O$ is even, bipartite of maximum degree two and has
disjoint isolated-edge replacements as in Lemma~\ref{lem:replay}.
Departures and held vertices are original side vertices. Each except
$y$ originally saw only its own partner in $B$. The unique current
helper neighbor $p$ of $w$ is unused and original. Apply
Lemma~\ref{lem:exchange} to $O+w$ with departure $w$, legal since
$O$ balances. Absent return,
\[
                 H_1=H_0-p+w,\qquad B_1=O+p
\]
retain all contacts, all original movable helper members and the
degree bound. In particular $p\in H^\circ$.

If $B_1$ is bipartite, check the group and try the saved order with
its replacements. If there is no return or adoption, the survivors
are $D-y+p$. Necessarily
\begin{equation}\label{eq:stop}
       d_C(p)\ge1,\qquad y\in Y\ \Longrightarrow\ d_C(p)\ge2 .
\end{equation}
Indeed a missing contact would return and replacing a member of
$Y$ by a solo would decrease $|Y|$. This ends the request.
Otherwise a unique odd cycle $Q$ passes through $p$ and forms an
entire component. Every member is solo in each accessible class.
If $p$ meets $C$, perform the additional trials below and stop,
calling this an odd stop. If $p$ misses $C$, its sole original
$X$ neighbor $c$ is a scheduled center. We next justify the rule
for continuing in this event.

\subsubsection{Replaying with a prescribed entrant}\label{sec:pin}

On any odd cycle above write $c$ for the unique $X$ neighbor of $p$.
First test whether $c$ misses $H_1$. If so, shift the vacancy to
$H_1$ by a path avoiding $X$, put $c$ there, put $p$ in its place
and balance $O$. Such a path existed since $X$ was terminal and its
first witness in $H$ survives. A path from $X$ avoiding $H$ also
survives for exporting a mark of $X$. Hence on failure $c$ meets
$H_1$, and if originally immovable it has $d_{B_1}(c)\le3$.
This applies to scheduled centers and members of $U$.

Prescribe $p$ the target color. Replay the schedule on $O$ with
$p$ separate, retaining its side edges and the edge $pc$ for the
constraints. The following rules describe precisely the changes
to the usual pair deletion.
\begin{itemize}
\item Two distinct pair ports enforce their edge, even if one is
$p$. For a missing pair port no edge is needed.
\item Coincident pair ports must both be $p$ by bipartiteness on
ordinary vertices. Join $p$ to the center port if present and
different from $p$. Failure occurs precisely when all three ports
coincide at $p$.
\end{itemize}
In all other cases the ordinary list lift works. Edges restricted
to ordinary vertices are exactly those of ordinary replay. The side
degree including edges to $p$ stays at most two. At a double port an
ordinary center port gaining an edge to $p$ had the deleted center
and still has its own scheduled or surviving center, so had at most
one ordinary or $p$ contact by the local bound. The degree of $p$
on the side drops to at most one at a double port and cannot increase.

There is also a degree issue at the scheduled centers. Each earlier
continuing insertion saw only the center of its own replaced pair
in $X$. At that center one old payer left and one entered.
No other scheduled center gained a payer from those exchanges.
Only $c$ can gain one at the current step, and the test against
$H_1$ bounds its payer degree by three if it is scheduled. Thus no
scheduled center needs a second port.

Before the first double port each splice replaces a three-edge path
by an edge. If that edge already exists, keep its previous expansion.
By induction surviving edges expand to paths with disjoint deleted
interiors. Thus the triangle at a double port expands to the unique
odd cycle $Q$. No replacement belongs to this cycle, because it is
isolated in $O$ and its inserted original helper end misses $p$.

Suppose $c$ was scheduled. Successful replay lets us export a mark
along the route avoiding $H$, put $p$ in the surviving target and
balance the even ordinary remainder. The exported original witness
survived, since deleted centers were immovable. All remaining side
edges at $p$ join different colors. Lift to return. Thus on failure
the three coincident ports occur at $c$ and its unreplaced pair
$uv$ on $Q$. The edges $cu,cv$ are original. Both side incidences
of each of $u,v$ are used on $Q$, leaving just one contact in $X$.
Since $X$ has not changed, both were solo at $c$ before the request.

\paragraph{Which edge must be tested?}
Consider just the local effect of two deletions. Suppose $B$ contains
a path component $u i j v$, with $ij$ scheduled before $uv$ at
different centers. Deleting $ij$ splices $u$ to $v$. Deleting
$uv$ then leaves neither endpoint in $D$. Start a request at $y\in D$.
If the entrant $p$ sees $u,v$ and their center $c$, then $O+p$
contains the five-cycle $p u i j v p$. Replaying $ij$ contracts
it to a triangle. At $uv$ all three ports are $p$, although
$uv$ was absent from $B$. This illustrates the splice rule alone,
irrespective of earlier exit tests.

Thus test $uv$ in the original $G[B]$. If the edge is absent, apply
Lemma~\ref{lem:exchange} in the original state to the two nonadjacent
solos. The graph $B-u$ consists of paths and even cycles. Its total order
is even, so it balances and the trial returns.

Now $c$ sees exactly $p,u,v$ in $B_1$. If $pu$ is missing, export
a mark avoiding $H$, put $p,u$ in place of that mark and $c$, and
use $(O-u)+c$. The new $c$ is a leaf at $v$, which lost $u$.
This side balances. Test $pv$ symmetrically. Thus in the absence
of a return $p,u,v,c$ form an original four-clique and $Q$ is
the triangle $puv$.

Choose $u$ missing $y$, possible by bipartiteness of the old $B$.
It misses every subsequent departure already in the helper,
since each had only its own retained partner as an original
payer neighbor. Its only current helper contact
is consequently unused and original. Counting that contact, $p$,
the other accessible contacts and $v$ shows its original side
degree was one. The only possible further old payer neighbor of $v$
was $y$. Hold $u$ aside, use $H_1$ and $B_1-u$ and replace $uv$
in the order by the isolated edge $pv$ with the same sole center.
This verifies all the request invariants inductively. Each
continuation consumes a fresh original helper member, so a request
ends with at least one incidence into $C$.

\subsection{Collisions between requests}\label{sec:collision}

Keep one resulting sequence per request. At an odd stop also try
exchanging either neighbor of $p$ on the cycle with its sole helper
contact if original and still available. Test a bipartite result
by group checking and replay when the departure is a survivor or
lies on an originally isolated scheduled edge, replacing it in that
pair in the latter case. Require the replacement conditions of
Lemma~\ref{lem:replay}. Try the simultaneous assignments below for
requests with a common endpoint. We prove that these tests suffice.

\begin{lemma}\label{lem:collision}
For one helper, distinct requests have disjoint continuing insertions
and replaced pairs. Absent a return or improvement, at most two roots
share an endpoint $p$, and they are adjacent. If two such roots
$y\in Y$ and $t\in D$ both have original side degree one, then
$d_C(p)\ge2$.
\end{lemma}
\begin{proof}
A continuing insertion determines its replaced pair by its sole
neighbor in $X$. Its third original payer neighbor is the incoming
departure, since it sees both members of that pair and had at most
three payer contacts. Two different continuing insertions cannot
use the same pair. Just after one uses it, the other is still in
the helper and is necessarily the next neighbor of the exposed end.
It misses $C$, precluding a bipartite stop by \eqref{eq:stop} and
also an odd stop. A continuation would require its pair unreplaced.
This contradiction proves uniqueness. Tracing back from a common
continuation recovers the same root, since each incoming departure
is a survivor or belongs to a unique previously replaced pair.
Continuing insertions miss $C$ and cannot be endpoints.

Suppose two nonadjacent roots share $p$. Remove both sets of
continuing insertions and $p$ once from the original helper, and
place there all departures from both requests. Each request has
one more departure than continuing insertion, so the result has
size $s+1$. It is independent. Each entrant has lost all original
helper neighbors, and apart from the two nonadjacent roots each
had only its retained partner as original side neighbor. All
original movable helper members persist.

On the complementary side before adding $p$, the replacements
are isolated edges, since the sole possible further neighbor of
a retained partner was its own root. Other pieces are induced
from $B$. The two distinct last departures were neighbors of $p$,
so $p$ has at most one remaining neighbor. If that neighbor had
degree two already, it would be outside the replacements with
both original side neighbors and would miss all departures. Its
sole original helper neighbor was $p$ by degree. It would have
lost all helper contacts even in an individual request, impossible.
Thus the side is bipartite of maximum degree two. Export a retained
witness from the enlarged helper along its original route and
balance this side. This returns. Therefore roots at a common
endpoint form a clique in the bipartite $B$, of size at most two.

Now suppose $y,t$ have side degree one. They form an isolated edge.
Every replacement in both trials was therefore on an originally
isolated edge. If $d_C(p)=1$, the request from $y$ reached an odd
cycle by \eqref{eq:stop}. A direct request from $t$ to $p$ is
impossible. In the trial from $y$, the vertex $t$ would have been
isolated before adding $p$, and could not lie on its cycle. Let
$uv$ be the last replaced pair in the request from $t$, with $u$
the final departure, exposed by the insertion $g$. Thus
$N_H(u)=\{g,p\}$. By disjointness $uv$ was untouched in the trial
from $y$. The cycle there must be $puv$, since $p$ sees $u$ and
the old edge was isolated.

In this state exchange $u$ with $g$, still in the helper by
disjointness. The only remaining helper contact of $u$ is $g$ and
deleting $u$ breaks the cycle. There is now a path $p,v,g$ continuing
to the incoming departure of $g$ in the other request, either the
now isolated $t$ or an end of an untouched isolated edge. The side
is bipartite. Replay with the additional replacement $gv$ for $uv$.
Only the old pair had to be isolated in the original side. The
survivors $D-y+p$ decrease $|Y|$ or a further deletion increases
$m$. This is one of the additional odd-stop trials, proving the
last assertion.
\end{proof}

\subsection{Counting the two-color requests}\label{sec:aggregate}

We now count the contacts obtained at all endpoints, under the
assumption that none of the trials returned or improved the saved
state. Every original side vertex satisfies
\begin{equation}\label{eq:budgettwo}
 d_B(v)+(d_X(v)-1)+\sum_H(d_H(v)-1)\le2
\end{equation}
by subtracting the required accessible contacts. At an unshared
endpoint assign its request $d_C(p)$ units. At a shared endpoint
first give one to each request from $Y$ and divide the remainder
equally among requests from $T$, discarding it if there are none.
Two sharing $Y$ roots have degree one by \eqref{eq:budgettwo}, so
Lemma~\ref{lem:collision} supplies both units. Write $f(t)$ for
the total received at $t\in T$.

A vertex in $Y$ has side degree at most one. With degree one it
requests every helper. If isolated it cannot share and has at most
one extra contact beyond its two target hits and required other
contacts. Thus the set $R$ of $Y$ vertices receiving less than $h$
consists of isolates with exactly two original $X$ contacts and
one doubled helper. Each of their $h-1$ requests receives just one
unit, at an odd stop by \eqref{eq:stop}. All endpoints are usable
helper members. By \eqref{eq:capacitytwo},
\begin{equation}\label{eq:aggregate}
              hq-2\ge E(C)\ge h|Y|-|R|+\sum_{t\in T} f(t).
\end{equation}

\paragraph{At least three helpers.}
Let $n_0$ be the number of isolated members of $Y$. Disregard the
at most $|Y|-n_0$ members of $T$ adjacent to $Y$. Every remaining
isolate has at least $h-2$ unshared requests, and every remaining
nonisolate has at least $h-1$ requests worth at least half each.
For $h\ge3$ each contributes at least one. Since $|R|\le n_0$,
\eqref{eq:aggregate} gives
\[
        hq-2\ge(h-1)|Y|+|T|=hq+(h-2)z+h-1 ,
\]
a contradiction.

\paragraph{Two helpers.}
Now $h=2$. Each $y\in R$ has just one request and its endpoint is
unshared. For $t\in T$ let $k(t)$ count helpers having such an
endpoint incident with $c_t$. At most $2z-2-\sigma$ requests from
$R$ have center in $Z$ by \eqref{eq:capacitytwo}. Repetitions at
a given $c_t$ and helper cost altogether at most
$\sum_{t,H}(d_H(c_t)-1)\le\sigma$. Therefore
\begin{equation}\label{eq:demandtwo}
                    |R|\le2z-2+\sum_{t\in T} k(t).
\end{equation}

\begin{samepage}
A path end can receive only half a unit from a shared request.
We therefore compare the two sums, allowing an internal vertex to
supply the missing half at an end.

\begin{lemma}\label{lem:pay}
At two helpers $\sum_{t\in T} k(t)\le\sum_{t\in T} f(t)$ in the
absence of a return or improvement.
\end{lemma}
\end{samepage}
\begin{proof}
Consider a contributing odd stop from $y\in R$ at $p$, with
center $c_t$. The path $Q-p$ is an untouched even-order path
component of the original $B$. Indeed $y$ was isolated, the
replacements are isolated and cannot form this path, and all
internal path vertices have their two incidences used. An end
cannot have lost an old edge to a departure, since departures
after $y$ saw only their own partners. Every path vertex is
originally solo in $X$ by saturation on $Q$. Each end had one old
side neighbor and two contacts in this helper, $p$ and an unused
original member. Earlier entrants miss the path. Thus either end
identifies the helper uniquely by \eqref{eq:budgettwo}.

\smallskip
\noindent\emph{Vertices with $d_X(t)\ge2$.}
First suppose $N_B(t)\subseteq D$. Use the prescribed replay of
Section~\ref{sec:pin} with surviving center $c_t$. No deleted center
can have port $p$, so failure is impossible. If $pt$ is absent after
replay, export a mark avoiding the helper and put $p,t$ in the
target in place of that mark and $c_t$. Use $c_t$ for $t$ on the
ordinary side. Besides $p,t$ it has at most one remaining neighbor,
necessarily in $Y$ by uniqueness of the surviving solo. The two
surviving center contacts there leave at most one ordinary neighbor.
Thus the substitution creates an isolate or a leaf at degree at most
one. Balance and lift. This is a return, so $pt$ must be present
after replay.

Originally $pt$ was absent, since $t$ is not originally solo and
both neighbors of $p$ on the side lie on the path. Nor can an
ordinary splice create the first contact of $t$ with a scheduled
pair, since $t$ had none and replacements were isolated. The only
origin of $pt$ is therefore a double port $p,p$ at a deleted center
in $N_X(t)-\{c_t\}$ with center port $t$. Its scheduled pair lies
on $Q-p$ by the expansion argument. It determines that original
path, hence the helper. Distinct helpers give distinct centers,
proving $k(t)\le d_X(t)-1$ in this case.

For $(d_X(t),d_B(t))=(2,0),(3,0)$, inequality~\eqref{eq:budgettwo}
gives at least one and two unshared requests, respectively,
sufficient by this bound. At $(2,1)$ there are two requests.
If the neighbor was deleted neither can be shared with another
root, and $k(t)\le2$. Otherwise $k(t)\le1$. Sharing with another
$T$ vertex gives at least half per request, and sharing with a
$Y$ vertex gives at least one by Lemma~\ref{lem:collision}.
This exhausts the cases with $d_X(t)\ge2$.

\smallskip
\noindent\emph{Vertices with $d_X(t)=1$.}
Suppose $k(t)>0$. Then $pt$ must be present even before replay.
Otherwise make the same substitution at that stage. Scheduled
pairs and replacements miss the surviving center, and any remaining
neighbor of it belongs to $Y$ with side degree at most one. This
again gives a return. Thus $t$ is a path end, $k(t)=1$, and it has
one request at the other helper. If the path neighbor was deleted,
that request is unshared. If the neighbor survives, it belongs to
$T$ and the request gives at least half. An internal path neighbor
has $k=0$, two requests and no neighbor in $Y$. Its total of at
least one supplies a missing half at each of at most two ends.

It remains to handle an isolated edge $tu$ with both ends surviving.
Their requests in the other helper give at least one together. If
both demands were positive, distinct endpoints $p,p'$ of the same
helper close triangles on this edge at the distinct centers
$c_t,c_u$. They exhaust the helper contacts of both ends. In the
state ending at $p$, the other endpoint $p'$ is still present
since it meets $C$ and could not be a continuing insertion.
Exchange $t$ for $p'$. Deleting $t$ leaves the isolated edge $pu$.
The new $p'$ sees $u$, misses $p$ and can have at most one further
side neighbor. The resulting side has maximum degree two by the
exchange invariant and is bipartite since this attaches a path.
This is the additional surviving-vertex trial at an odd stop.
Its replay leaves $D-\{y,t\}+\{p,p'\}$, decreasing $|Y|$ or
permitting another deletion. Hence $k(t)+k(u)\le1$.
These path contributions are disjoint from the preceding calculation
for $d_X(t)\ge2$, and each internal contributor is charged at most
twice. This proves the sum inequality.
\end{proof}

Substitution into \eqref{eq:aggregate} and \eqref{eq:demandtwo}
yields $2q-2\ge2(q+z+1)-(2z-2)=2q+4$. Thus some specified trial
returns or improves the saved state. This completes the two-color
search without optimizing over colorings.

\subsection{Recursion, space and disconnected inputs}\label{sec:fdcost}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Each phase now returns. A failed trial never requests a coloring
at a smaller palette. A successful exit calls at most one smaller
divisible construction, including the accounting for a damaged
biclique in Section~\ref{sec:lazy}. A near return strictly increases
$a$ and therefore decreases $b$. This proves the asserted one-call
bound per $b$ per edge repair, and closes the induction on $r$.
The base at three colors can run the reductions on the entire
divisible admissible graph without splitting or padding it again.

Here are uniform upper bounds for the work other than these calls.
Use Boolean rows, indexed lists and deterministic scans on at most
$N$ vertices and names. An access graph and tree, a traversal,
a two-color table with predecessors or a matching by augmentations
cost at most $O(N^4)$ each. A local exhaustion uses at most $N$
deletions. Per deletion scan at most $N$ centers, $N^2$ pairs or
$N+1$ possible clique omissions per center, testing completeness
by row pairs. For the selected deletion try at most $N^2$ port
edges, with a component check for each. This costs at most $O(N^7)$
including restoration, outside the committed call. A group check
uses at most $N^2$ omission traversals and at most one local test
at a deficient terminal.

One chain or request has at most $N$ exchanges. Allow $O(N^8)$
per trial for these, the checks of final solos, prescribed replay,
group checks and local tests. There are at most $N^2$ start and
helper pairs, two first continuations in the descent, and in the
two-color search at most $N$ previous roots at an endpoint and two
extra neighbors to try. Thus $O(N^3)$ trials per iteration suffice.
There are $O(N^3)$ iterations by \eqref{eq:convex}, the two
coordinates of replay, the switch bound of Lemma~\ref{lem:queueone}
and the cleaning bound. Tree choices and the boundary tests fit
these allowances. A phase costs at most $O(N^{14})$. At most $N$
phases per edge and $N^2$ edges, including the circuit searches,
fit $cN^{18}$ nonrecursive work with an absolute $c$.

For fixed top order $N$ let $T_r$ bound the work at palette $r$
on divisible admissible inputs of order at most $N$. The children
above never require further padding. There are at most $rN/2$
insertions and at most one call at each smaller palette per insertion. Thus
\[
 T_r\le cN^{18}+rN\sum_{j=3}^{r-1}T_j
       \le cN^{18}(1+rN)^{r-3}
\]
by induction, bounding $(1+jN)^{j-3}$ by $(1+rN)^{j-3}$
before summing the geometric progression. Store at most $N^2$ path descriptions or endpoint reports
of size $O(N^2)$ each.
Keep just one trial at a time, reusing its workspace. Histories,
tables and an explicit stack of at most $N$ nested calls fit
$O(N^6)$ words. Neither the full recursion tree nor its size
bound need be stored.

For a connected admissible input pad once to $N=r\lceil n/r\rceil$
if $r<n$. At any phase with current class size $s'$ the short
class receives at least $bs'+1$ edges from payers and has capacity
$r(s'-1)$. Hence
\[
                b\le r-(r+1)/s'.
\]
The child class size is at most $s'$ by the deletion and balancing
rules. With initial $s\ge2$, the palette after $d$ descents is at
most $r(1-1/s)^d\le r e^{-d/s}$. Thus $\lceil s\log r\rceil$
descents suffice, and at most $N^3$ children per call give
$n^{O(1+s\log r)}$ time.

Finally use Theorem~\ref{thm:decision} and set aside the exceptional
components. Under the degree bound the only exceptional bicliques
are $K_{r,r}$ with $r$ odd. Pad the entire admissible remainder
once, use the construction just proved, and discard the padding.
Use distinct labels directly on a remainder of order at most $r$.
Proposition~\ref{prop:test} and Theorem~\ref{thm:imbalance} complete
the assembly, including the single-biclique case. These operations
require at most quadratic additional time and words. Equivalently
one may pad each large component separately, since their padded
orders sum to at most $M=2n$. Replacing $N$ by $M$ gives the
stated absolute bound. If $r\ge n$ assign distinct labels directly.
\end{proof}

\clearpage
\subsection{Counting requests for a fixed palette}\label{sec:fixedcost}

The uniform estimate charges every request as though it could traverse
the whole side. At fixed degree we can use more of the collision
argument. The expensive case is $b=2$: the saved order can improve
quadratically many times, but the requests at any one state have
only linearly many exchanges in total.

\begin{proposition}[Fixed-palette time]\label{prop:fixedcost}
For every fixed $r\ge3$, on graphs with $\Delta\le r$ an equitable
$r$-coloring or a correct negative answer can be found deterministically
in $O_r(n^{r-1})$ time, within the space bound of
Theorem~\ref{thm:fixed}.
\end{proposition}
\begin{proof}
Use Theorem~\ref{thm:construction} through five colors. Above five
we bound the work of a single insertion on at most $N$ vertices,
excluding committed recursive calls. Throughout this proof constants
may depend on $r$. Rows, class contacts at one vertex and all possible
ports at one deletion now have bounded size. Rebuilding the access
digraph, testing terminality, scanning for special components or
copying a state takes $O_r(N)$ time.

\paragraph{Cost of a local test.}
For $b\ge3$ even a fresh scan at each deletion gives $O_r(N^2)$
per exhaustion, including the port trials. For $b=2$ we need the
following linear implementation. Keep queues for payers missing
the target, solos at marks, adjacent solo pairs at one unmarked
center, and centers with a final pair to try. Store a membership
bit per item and use the priority of Section~\ref{sec:fdlocal}.
For a fixed center its last two tests use only its payer neighbors,
their center contacts and their mutual adjacencies. After one
triangle deletion refresh the affected payers and their incident
centers, including the ends of a splice or of a reserve prohibition.
All changed tests are in this bounded neighborhood: the deleted
payers were solo, and the only remaining payer that can lose a center
contact is the center port. The other accessible classes and the
marks of surviving centers stay fixed during a local test.
Thus initialization and $O(N)$ deletions cost $O_r(N)$ in total.
A prescribed prefix uses the same updates in its specified order.
The pinned replay also changes only the ports of each deleted
triangle. Record a lift in constant time per triangle. At an exit
the bounded number of pair choices, path and even-cycle orientations,
and all lifts take $O_r(N)$ by Sections~\ref{sec:edits}
and~\ref{sec:fdlocal}. No general subset-sum table is needed here.

\paragraph{Two inaccessible colors.}
Fix the saved state and one helper. Index the reports by endpoint,
keeping a list of roots at each. Stop at the first return or
adoption. Among requests completed unsuccessfully before that point,
no continuing insertion is repeated. Indeed the uniqueness argument in
Lemma~\ref{lem:collision} uses only the two request histories in
question. A continuing insertion identifies a pair. A different
insertion using that pair would be forced next in the first
request. There it could neither stop nor use the pair again. The incoming departures therefore identify a unique root
by backwards tracing. The proof applies to any prefix of completed unsuccessful
requests. There are at most $N$ continuing insertions among them
and one last exchange per request. The possibly unfinished request
adds at most $N$ exchanges.

Each exchange may spend $O_r(N)$ on the odd-cycle test and prescribed
replay. Each endpoint also needs at most two extra neighbor trials.
As soon as two nonadjacent roots share it, perform the simultaneous
assignment of Lemma~\ref{lem:collision}. Before such a return
there are at most two previous roots there, since they form a clique
in a bipartite graph. Thus the endpoint comparisons, the group check
and the ordinary replay with further exhaustion also cost $O_r(N)$
per request. A group check can call a local test only at a terminal
where the test must return. There are at most $r$ helpers, so each
state costs $O_r(N^2)$. The pair $(m,-|Y|)$ increases on adoption
and has at most $(N+1)^2$ values. The phase costs $O_r(N^4)$.

\paragraph{Other phases.}
At $b\ge3$ the potential in \eqref{eq:convex} is $O_r(N)$,
since each summand is bounded in terms of $r$. Each iteration tries
$O_r(N)$ chains, including the two first continuations. A chain
has length at most $N$. Recomputing contacts and special components
at each exchange and doing the group and local tests on the clean
result costs $O_r(N^2)$ per chain. Initial cleaning takes at most
$N$ chains. At the boundary, even trying each payer and core with
a fresh scan fits the same phase bound. At $b=1$ the path tests,
switches and matching of Lemma~\ref{lem:queueone} take $O_r(N^2)$:
a scan finds all components for each helper, and there are $O_r(N)$
list entries. There are at most $r$ phases. Routing a hole, including
a circuit search, fits these bounds.

\paragraph{Recursion.}
Let $T_j(N)$ be the worst cost of a divisible admissible call on
at most $N$ vertices with $j$ colors and maximum degree at most $j$.
The base routines may use the entire divisible input. For $r\ge6$
there are at most $rN/2$ insertions, each with at most one committed
call for each smaller palette. Therefore
\[
 T_r(N)\le O_r(N^5)+\tfrac12 rN\sum_{j=3}^{r-1}T_j(N).
\]
The largest base exponent is four. At $r=6$ both terms are
$O(N^5)$, and induction gives $T_r(N)=O_r(N^{r-1})$. Padding the
ordinary remainder at most doubles its order. Component assembly
and compensation take $O(n^2)$ and the queues and records fit
the storage already allowed in Theorem~\ref{thm:fixed}.
\end{proof}

\section{Few vertices of large degree}\label{sec:tail}

Here we prove Theorem~\ref{thm:tail}. We first prepare two ways
of using a hole, one to reduce the palette and one to make a triple.
In the first, the strict algorithm will
be used only on the vertices of large degree, with $r+1$ colors.
Reducing their palette to $r$ may leave their class sizes unequal.
The rest of the graph will absorb this discrepancy.

\subsection{Starting with one extra color}

\begin{lemma}\label{lem:load}
Let $F$ have order $h>r\ge3$, Ore degree at most $2r$ and no
$K_{r+1}$. In $O(rh^2)$ time and $O(h+|E(F)|)$ words we can find
a proper $r$-coloring in which every class has size at most
\begin{equation}\label{eq:initialload}
   \left\lceil\frac{h}{r+1}\right\rceil+
   \left\lfloor\frac{h}{r+1}\right\rfloor < \frac{3h}{r}.
\end{equation}
\end{lemma}
\begin{proof}
Follow the proof of~\cite[Corollary~2]{KN} with the Ore versions
of both steps. Apply Theorem~\ref{thm:main} with $r+1$ colors.
Delete a smallest class and reinsert its vertices one at a time
by Lemma~\ref{lem:hole}. At most $\lfloor h/(r+1)\rfloor$
increments are made, even if all go to the same class.

For the cost, allow $O(rh)$ per insertion for updating the graph,
finding a component and routing an ordinary hole. A component
requiring a circuit is $r$-regular. All its edges are saturated,
so it cannot acquire another incidence, and it will never be used
again. In such a component of order $t$, the searches of
Lemma~\ref{lem:circuit} cost $O(rt^2)$ with compact indices.
Use one traversal per deleted vertex for the end block and one
per exterior contact for the shortest exterior path.
To find a shortest cycle, for each vertex start a simultaneous
breadth-first search from its neighbors with the vertex deleted.
Minimize the sum of the two tree distances plus one over edges
joining distinct search regions. Indeed a shortest path between
two neighbors crosses two regions, and the two tree distances
plus that crossing edge are no longer than the path.
Triangle tests by row marking and extending a clique fit the same
bound. Generate the repeated walk cyclically, spending $O(r)$ per
step and $O(rt^2)$ altogether. As $\sum t\le h$, this fits the
claimed time. Rows, marks, queues and one stored cycle suffice.
\end{proof}

\subsection{One vertex beyond the pairing range}

At order $2r+1$ the desired classes are pairs except for one triple.
The freedom to choose the triple makes the hole walk particularly short.
A shift copies a unique neighboring color into the hole and leaves
the former holder uncolored.

\begin{lemma}\label{lem:triple}
Suppose $|G|=2r+1$, $r\ge3$, $\Theta(G)\le2r$ and $G$ has no
$K_{r+1}$. Given an equal $r$-coloring of $G-v$ with $d(v)\le r$,
at most three shifts suffice to reach a hole with a free color.
The search takes $O(n+m)$ time and words.
\end{lemma}
\begin{proof}
Try a free color at $v$, then try each single shift, undoing failures.
If none works, $v$ has one neighbor $a_i$ of each color $i$.
Write $b_i$ for the other vertex of color $i$. Each $a_i$ has degree
at most $r$ and after a shift sees all $r$ colors. Thus it has
degree $r$ and, besides $v$, meets exactly one of $a_j,b_j$ for
each $j\ne i$.

If $a_i$ misses two others $a_j,a_k$ in $N(v)$, then $b_i$ sees
both and has degree at most $r$. Try the walk $v,a_j,b_i$.
The last hole misses color $j$ unless it sees $b_j$, since $v$
misses $b_i$. In that event start afresh along $v,a_k,b_i$.
Now $b_i$ sees both $a_j,b_j$ in color $j$, leaving a free color.

Otherwise the missing edges in $N(v)$ form a matching. There is
at least one, say $a_i a_j$, by clique exclusion. Any third $a_k$
sees both ends. Shift along $v,a_i,a_k,a_j$. Each copied color
is unique at the time of the shift, and the last hole sees both
$v$ and $b_i$ in color $i$. Fill it with a free color.

The first trials cost one row scan per neighbor, with touched
marks cleared after use. Only after all fail do we inspect the
$r$ rows against all of $N(v)$. Then $r^2\le2m$ since all these
neighbors have degree $r$. A constant number of further walks suffices.
\end{proof}

Three shifts can be necessary for a given pairing. Take $r=4$,
join $v$ to all four $a_i$, and give the $a_i$ all edges except
$a_1a_2,a_3a_4$. Make the $b_i$ a clique and add $a_i b_{\pi(i)}$
for $\pi=(12)(34)$. This graph is $4$-regular and connected.
Start with $a_i,b_i$ of color $i$. By symmetry the first shift
goes to $a_1$. The hole sees all four colors, as it still does
after moving to any of $v,a_3,a_4,b_2$.

\subsection{Finishing in linear time}

We adapt the displacement in~\cite[Theorem~2B]{WPfast}. There a
degree ordering bounds the number of full scans after direct
placement fails. Here we fix the supply of vertices for
displacements at the first failure. We then fill one destination
at a time, so that its new prohibitions can be recorded as they
arise.

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
Use distinct labels for $r\ge n$. Reject a clique component
$K_{r+1}$. Up to order $2r$ the only other possible exception is
a single odd-shore biclique occupying the graph, which fails by
Proposition~\ref{prop:sharp}. Apply Lemma~\ref{lem:pair} otherwise.

For $n=2r+1$, choose a nonisolated $v$ of degree at most $r$
by taking the lower-degree end of any edge, or any vertex if
there are no edges. An odd-shore biclique component of order
$2r$, if present, contains $v$. By saturation no exceptional
component can appear on deleting $v$. Thus $G-v$ is admissible.
Apply Lemma~\ref{lem:pair} and then Lemma~\ref{lem:triple}.
Each shift preserves the partial counts, so the final step
creates precisely one triple.

Assume now $n>2r+1$. Let $H=\{v:16d_G(v)\ge r\}$, with $h=|H|<n/16$.
Call its vertices heavy and all others light. Put $q=\lfloor n/r\rfloor$.
Assign capacity $q+1$ to $n-rq$ classes and $q$ to the rest.
We first place every heavy vertex. For each class still below capacity
we bound the sum of the original degrees of its heavy members by $D$.

\paragraph{Initialization.}
For $n\ge 11r/4$ give distinct labels on $H$ if $h\le r$, and
otherwise use Lemma~\ref{lem:load} on $G[H]$. The latter load is
less than $3h/r<3(q+1)/16\le q$. Take $D=2r$ in the distinct
case and $D=6h$ otherwise, since all degrees are below $2r$.

For $2r<n<11r/4$ there are $3r-n>r/4>h$ classes of capacity two.
Fill some of them with the independent set $U=\{v:d_G(v)>r\}$ as
follows. If $|U|$ is odd, pair some $x\in U$ with a nonneighbor
outside $U$. Such a pair exists since a complete join would give
degree sum at least $n$ on every crossing edge. The other side is
nonempty since $|U|\le h$. Scanning all vertices against each marked
row in $U$ costs $O(n+m)$ since $n<3r$ and $r|U|\le2m$.
Pair the remaining members of $U$ among themselves. Give each
unplaced heavy vertex a different unused label. We can now take
$D=r$ since every vertex of degree above $r$ is in a full class.

\paragraph{Freezing the supply.}
Place light vertices in any order into unfilled classes that
miss their neighborhoods. Suppose the first failure is at $x_0$.
At most $d(x_0)<r/16$ classes are unfilled. Each already contains
a neighbor of $x_0$, so the number $R$ of unplaced vertices, including $x_0$,
satisfies $R\le qd(x_0)$. Set aside as donors all light vertices
now in full classes. Never add donors. Fill each remaining class
$A$ to capacity before starting the next one.

For the next unplaced $x$, seek an unused donor $y$ missing $A$
whose class has no neighbor of $x$. Move $y$ to $A$ and put $x$
in its place. Only $A$ grows and all heavy vertices stay fixed.
To prove availability, count the excluded vertices in the entire graph.
At the freeze, the initially unfilled classes and all unplaced
vertices together account for at most $(q+1)d(x_0)$ vertices.
At most $h$ further vertices are heavy and at most $R$ donors
have since been used.
Classes meeting $N(x)$ exclude at most $(q+1)d(x)$ vertices.
Finally $A$ has at most $q$ members, whence
\[
   \sum_{v\in A}d(v)\le D+(q-1)r/16 .
\]
Indeed one heavy vertex leaves at most $q-1$ light vertices,
and in its absence $D\ge r$ more than covers the extra light vertex.
The total excluded is therefore less than
\[
                   n/16+(4q+1)r/16+D .
\]
For $q=2$ this is at most $n/16+25r/16$ below $11r/4$ and
$n/16+41r/16$ otherwise, both less than $n$ in their ranges.
For $q\ge3$ we have $D\le 2n/3$ and $(4q+1)r\le13n/3$,
so the bound is at most $n$. The strict inequality leaves a donor.

\paragraph{Implementation.}
In the direct stage mark the colors on $N(x)$ and scan a linked
list of unfilled classes up to the first unmarked one. Clear the
marks by the same row. This takes $O(1+d(x))$ even at failure.
For displacements maintain one doubly linked list of available
donors per color and a list of the nonempty lists. At the start
of $A$ temporarily unlink all available donors adjacent to its
members. After each arrival in $A$ do the same for the new row.
Record only actual removals and restore them when $A$ is full.
A donor used for a displacement is removed permanently before
scanning its row. Each donor left on a list retains its original
color. Scanning the nonempty lists for a color missed by $x$
again costs $O(1+d(x))$. The destination classes are disjoint
and never serve as sources. Thus their row scans and all temporary
removals and restorations cost $O(n+m)$ in total.

At $n=2r+1$ the preceding direct construction already gives
both assertions whenever the hypotheses overlap. This proves
the stated bounds, including when odd-shore components are present. Finally $h\le32m/r$ by summing
degrees, so $m<rn/512$ gives $h<n/16$ and $rh^2=O(m^2/r)$.
For $r<n$, $m\le n+m^2/r$, and the promised direct case handles
$r\ge n$.
\end{proof}

\section{Computational verification}\label{sec:verification}

The standalone program \program{} checks its output colorings.
The routines \alg{strict} and \alg{factor} construct colorings and
clique factors. Of the $40$ factor tests, $32$ have $k<n$ and eight
test the direct case $k=n$. At equality \alg{decision} returns a
Boolean. For Theorems~\ref{thm:construction} and~\ref{thm:fixed},
\alg{exact} returns a coloring or \alg{None} for a negative answer.
On other positive inputs it can raise \alg{OutOfDomain}, even if
the separate routine \alg{sparse} applies. Given an equal coloring,
\alg{compensate} returns a near coloring or \alg{None} for rigidity.
Labels start at zero. Even for palettes of size at least $n$,
\alg{strict}, \alg{decision} and \alg{exact} validate the edge list.
The linear direct branch in the theorems assumes a promised input.

\paragraph{Independent comparisons.}
The small sweep covers every labeled simple graph on one through six
vertices. Strict palettes range from $\lfloor\Theta/2\rfloor+1$ to
$n+1$. Equality palettes range from three to $\max(3,n+1)$ subject
to $\Theta\le2r$. Restricted-growth words enumerate balanced
partitions up to permutation of the labels. A partition is proper
precisely when its within-class pairs avoid the edges. This oracle
agreed with the decisions and the presence or absence of a constructed
coloring in all $144{,}721$ cases, including $60$ negatives.

For a positive divisible case at these orders a near coloring needs
a nonedge at $n=r$, or an independent triple and a disjoint nonedge
at $(n,r)=(6,3)$. These tests compare compensation independently.
The rooted clique comparison enumerates omissions of zero, one or
two neighbors in order on eligible rows, expecting an empty result
outside the degree range. The template
tests compare class-size possibilities and check flexibility after
each single-edge deletion.

The shared and explicit representations of the padding clique
returned identical label vectors on $129{,}343$ inputs, including
$55{,}479$ with nonempty padding. This comparison changes the row
representation while keeping the decision rules fixed. It tests
the implementation of the space saving.

\paragraph{Testing exchanges.}
The implementation accepts prescribed near colorings as well as
graphs. For example, among fourteen tests of the vacancy shift in
Lemma~\ref{lem:helpers}, twelve lose a contact at the new short
class, one loses a contact only at an intermediate class, and one
retains all contacts. Testing just the new short class would miss
the middle case. Six further instances exercise
Lemma~\ref{lem:queueone} with one, two or three helpers. They force
a preliminary switch or a switch chosen by the matching.
The tests start at the specified states. They give no frequency
estimate for reaching them during edge insertion.

The two-color tests reach prescribed replay but do not exercise
a sequence of improvements of the saved order. The companion
files give the input families and reproduction instructions.

\paragraph{Small orders and sparse graphs.}
The routine \alg{sparse} implements Theorem~\ref{thm:tail}, including
the linear pair algorithm. For $3\le r<n\le2r$ through six vertices,
\alg{check\_sparse.py} compares it with an independent matching
recursion. Two examples force the two length-five augmentations.
At $r=3$ the program tests Lemma~\ref{lem:triple} on every eligible
graph with three prescribed pairs and a fixed hole. On the four-color
example it rules out every completion with at most two shifts.
Other cases force a circuit in Lemma~\ref{lem:hole} or displacements
into two successive classes. No proof depends on finite tests.

\clearpage
\paragraph{Scope of the formal verification.}
Lean~4 verifies the output specifications of
Theorem~\ref{thm:main}, Corollaries~\ref{cor:factor}
and~\ref{cor:digraph}, and Theorems~\ref{thm:decision}--\ref{thm:tail}.
Witnesses include the end moves in the directed reduction and a
sequence of at most three shifts in Lemma~\ref{lem:triple}.
The development includes a proof of the ordinary-component existence
result used in Section~\ref{sec:test}. The decision procedure itself
never calls a coloring algorithm.

Lean also bounds work and storage in abstract traces. On the recursive
branch of Theorem~\ref{thm:main} the solver supplies a coloring and a
work estimate. The trace reserves storage, charges the work in one
block and records the output writes. Bounding this charge leaves
the cost of computing the entries to the analysis in Sections~\ref{sec:cut}--\ref{sec:cost}.
The formal solver for Theorem~\ref{thm:fixed} uses an exposure queue
for one inaccessible color. For two such colors Lean proves the
disjointness and endpoint properties of Lemma~\ref{lem:collision}
for pairs of requests. The one-matching proof in
Lemma~\ref{lem:queueone} and the amortized analysis of entire families
in Proposition~\ref{prop:fixedcost} are analytic. The traces do not
verify the Python programs or their running times.

\section{Limits of the constructions}\label{sec:limits}

The strict cut algorithm separates the children before coloring
either of them. At equality, delaying the recursive call prevents
a failed trial from generating a subtree. Successive edge insertions
can still require fresh colorings on overlapping sets. In
Theorem~\ref{thm:tail} we avoid those calls because the large-degree
vertices can be colored with considerable slack. When their number
is unrestricted, the bound on the size of a class in
\eqref{eq:initialload} can exceed its final capacity.

At a fixed palette, the disjointness in
Lemma~\ref{lem:collision} bounds the requests for a single state.
It does not relate the states produced by different edge insertions.
This is where the recurrence in
Proposition~\ref{prop:fixedcost} still pays a factor of order $n$
for a smaller palette. Can one construct an equitable coloring in
polynomial time with an exponent independent of $r$ on all admissible
graphs with $\Theta\le2r$? This question also appears
in~\cite[Section~9]{WPbounded}. Even under $\Delta\le r$ the two
approaches leave a gap when both the palette and the clique number grow.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\end{document}